\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfauthor={David Ganz},
  pdftitle={Equality-congruence constraint satisfaction over the integers: independent blocks, a decidable Taylor criterion, polynomial-time witnesses and the geometry of solution sets},
  pdfsubject={Constraint satisfaction problems over the integers; polymorphisms; computational complexity},
  pdfkeywords={constraint satisfaction, infinite-domain CSP, polymorphisms, Taylor operations, cyclic terms, linear Diophantine equations, congruences, complexity dichotomy, Hermite normal form}
}
\usepackage[capitalise,nameinlink]{cleveref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{algorithm}[theorem]{Algorithm}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{problem}{Problem}{Problems}
\crefname{question}{Question}{Questions}
\crefname{algorithm}{Algorithm}{Algorithms}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\M}{\mathbb{M}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\eps}{\varepsilon}

\newcommand{\gen}{\mathrm{gen}}
\newcommand{\CSP}{\operatorname{CSP}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\PT}{\mathrm{P}}
\newcommand{\propQ}{\textup{(Q)}}
\DeclareMathOperator{\aff}{aff}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\len}{len}
\DeclareMathOperator{\Gen}{Gen}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}

\title{Equality--congruence constraint satisfaction over the integers:\\
independent blocks, a decidable Taylor criterion,\\
polynomial-time witnesses and the geometry of solution sets}
\author{David Ganz\thanks{ORCID: \href{https://orcid.org/0009-0007-5800-6981}{0009-0007-5800-6981}.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
We study constraint satisfaction problems over many-sorted templates whose sorts are finitely many copies of the integers, each carrying its addition and the constant $1$, together with finitely many finite sorts of labels. For every assignment of the finite arguments, the integer fibre of a relation is a fixed Boolean combination of affine equations and congruences; there is no order. For such a template $\M$ let $\D_N$ be the finite structure of all primitive-positive definable relations reduced modulo $N$, and let \propQ{} be the condition that every $\D_N$ has an idempotent Taylor polymorphism.

We prove five results. (1) Under \propQ{} the integer sorts fall into blocks, namely the classes of sorts whose coordinate identity is primitive-positive definable, and every primitive-positive definable affine hull splits as a product over the blocks. One cyclic operation on the finite sorts, combined with affine combinations that use independent coefficient vectors on different blocks, preserves every relation for all coefficients outside finitely many hyperplanes. (2) \propQ{} is equivalent to the existence of such a block-generic certificate at one explicit prime arity, so \propQ{} is decidable; the blocks are recovered as the finest partition that passes. (3) Under \propQ{} a deterministic polynomial-time algorithm finds a satisfying assignment with polynomially many bits whenever one exists, and extends prescribed partial assignments. It computes the rational affine hull of the integer solution set; the real convex hull is the corresponding real affine space, without any closure. It decides affine equality consequences and shows that every rational affine objective is either constant or unbounded in both directions. In particular every bounded nonempty primitive-positive definable set of integer tuples is a single point. (4) Satisfiable instances always have polynomial-size witnesses, and the problem is NP-complete whenever \propQ{} fails for the core of $\M$, which can be computed. This gives an effective dichotomy between P and NP-complete for the whole class. (5) A two-sort template satisfies \propQ{} and has a polynomial-time problem, but has no generic certificate with a single shared coefficient vector at any arity, so independent blocks are necessary.
\end{abstract}

\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Constraint satisfaction over the integers}

A constraint satisfaction problem $\CSP(\M)$ is given by a relational structure $\M$, the \emph{template}. Its instances are primitive-positive (pp) sentences, that is, existentially quantified conjunctions of atomic formulas, and the question is whether $\M$ satisfies the sentence. For finite templates, Feder and Vardi \cite{FederVardi1998} conjectured that every such problem is either in $\PT$ or $\NP$-complete, in contrast to Ladner's theorem for $\NP$ in general \cite{Ladner1975}. The algebraic approach \cite{JeavonsCohenGyssens1997,Jeavons1998,BulatovJeavonsKrokhin2005}, based on the Galois correspondence between relational clones and clones of polymorphisms \cite{Geiger1968,BodnarcukEtAl1969}, reformulated the conjecture as the statement that a finite core template is tractable precisely when it has a Taylor polymorphism \cite{Taylor1977,HobbyMcKenzie1988}. After decades of partial results, from Schaefer's Boolean theorem \cite{Schaefer1978,AllenderEtAl2009,CreignouKhannaSudan2001} and the Hell--Ne\v{s}et\v{r}il theorem on graphs \cite{HellNesetril1990,BartoKozikNiven2009} to three-element and conservative structures \cite{Bulatov2006,Bulatov2011}, Mal'tsev and few-subpowers algorithms \cite{BulatovDalmau2006,Dalmau2006,IdziakEtAl2010,BermanEtAl2010} and bounded width \cite{BartoKozik2014}, the conjecture was proved by Bulatov \cite{Bulatov2017} and Zhuk \cite{Zhuk2017,Zhuk2020}. Surveys of the algebraic theory include \cite{Barto2015,BartoKrokhinWillard2017,BartoKozik2017absorption,CohenJeavons2006}, and the characterisations of Taylor algebras by weak near-unanimity, cyclic, Siggers and Ol\v{s}\'ak terms \cite{MarotiMcKenzie2008,BartoKozik2012,Siggers2010,KearnesMarkovicMcKenzie2014,Olsak2017} as well as minimal Taylor algebras \cite{BartoEtAl2024minimal} play a central role in it.

For infinite templates no general dichotomy can hold \cite{BodirskyGrohe2008}, and research has concentrated on two lines \cite{Bodirsky2021book,Pinsker2022,BodirskyHilsMartin2012}. One line concerns $\omega$-categorical templates, where the algebraic approach extends through topological clones and height-one identities \cite{BodirskyNesetril2006,BartoPinsker2016,BartoOprsalPinsker2018,BodirskyPinsker2015topological,BodirskyPinskerPongracz2021,BartoEtAl2019oligomorphic,BodirskyEtAl2021avoiding,GillibertEtAl2022}, and complete classifications are known, for example, for temporal CSPs \cite{BodirskyKara2010}, for reducts of the random graph \cite{BodirskyPinsker2015}, for first-order reducts of unary structures \cite{BodirskyMottet2018}, for monotone monadic SNP \cite{BodirskyMadelaineMottet2018} and via smooth approximations \cite{MottetPinsker2022}. The other line concerns structures of arithmetic \cite{BodirskyMamino2017}: semilinear and semialgebraic constraints over the rationals and reals \cite{JonssonThapper2014,JonssonThapper2016,BodirskyJonssonOertzen2012}, tropically convex constraints \cite{BodirskyMamino2018}, valued problems \cite{BodirskyMaminoViola2022}, and, closest to the present paper, constraints over the integers. Jonsson and L\"o\"ow proposed to study templates definable in Presburger arithmetic \cite{JonssonLoow2013}. Bodirsky, Martin and Mottet classified the integers with successor \cite{BodirskyMartinMottet2015} and discrete temporal problems \cite{BodirskyMartinMottet2018}, and Bodirsky, Martin, Mamino and Mottet proved that every finite-signature expansion of $(\Z;+)$ by relations first-order definable in $(\Z;+,1)$ has a problem in $\PT$ or $\NP$-complete \cite{BodirskyMartinMaminoMottet2018}; for cores, tractability is equivalent to Horn definability. Integer templates are not $\omega$-categorical, and the methods for them combine universal algebra with integer linear algebra, in particular Hermite and Smith normal forms \cite{Hermite1851,Smith1861,KannanBachem1979}.

\subsection{The setting}

In this paper we study a class of integer templates which contains finite structures and labelled arithmetic. A template $\M$ (\cref{def:template}) has
\begin{itemize}[leftmargin=2em]
\item finitely many \emph{integer sorts} $Z_1,\dots,Z_r$, each a copy of $\Z$ carrying the graph of addition and the constant $1$;
\item finitely many nonempty \emph{finite sorts} $E_1,\dots,E_t$ (labels, torsion, finite domains);
\item a finite relational signature; for every relation $R$ and every assignment $\eta$ of its finite arguments, the \emph{fibre} $R(\cdot,\eta)$ is the set of integer tuples satisfying a fixed Boolean combination $\varphi_{R,\eta}$ of affine equations and congruences.
\end{itemize}
Disequations are allowed, order is not. The affine forms in a fibre may mix coordinates of different integer sorts. Finite templates ($r=0$), the template $(\Z;+,1,\neq)$, systems of linear equations with congruences, and the template $(\Z;+,1,\{(x,y):x=y\text{ or }x=-y\})$ (which is $\NP$-complete) all belong to the class, as do many labelled problems in which a finite label selects one of several affine conditions on the integer arguments. For one integer sort and no finite sorts, the class consists exactly of the finite-signature expansions of $(\Z;+,1)$ by relations first-order definable in $(\Z;+,1)$; these were classified in \cite{BodirskyMartinMaminoMottet2018}. With several integer sorts and finite labels, new phenomena occur, and the purpose of this paper is to describe them completely.

Constraint problems over $\Z$ are closely related to integer programming. Feasibility of systems of linear equations over $\Z$ is polynomial \cite{KannanBachem1979,ChouCollins1982}, integer programming is $\NP$-complete \cite{Karp1972}, with small solutions bounded as in \cite{BoroshTreybig1976,vonzurGathenSieveking1978,Papadimitriou1981}, and polynomial in fixed dimension \cite{Lenstra1983,Kannan1987}, and Presburger arithmetic is decidable \cite{Presburger1991} but of high complexity \cite{FischerRabin1998,Oppen1978,Scarpellini1984,Gradel1988,Haase2018,ChistikovHaase2016,GinsburgSpanier1966,Weispfenning1990}. Nonlinear constraints lead to undecidability \cite{Davis1973,Jeroslow1973}, and already binary quadratic equations are $\NP$-complete \cite{MandersAdleman1978}; see \cite{Ganz2026frontier,Ganz2026NPD} for the decidability and complexity landscape of Diophantine problems.

\subsection{The condition \texorpdfstring{\propQ}{(Q)}}

For $N\ge1$ let $q_N$ reduce every integer coordinate modulo $N$ and leave the finite coordinates unchanged. Let $\D_N$ be the finite many-sorted structure, with integer sorts replaced by $\Z/N$, whose relations are all sets $q_N(S)$ with $S$ pp-definable in $\M$. We say that $\M$ satisfies \propQ{} if every $\D_N$ has an idempotent Taylor polymorphism, with the same Taylor identities on all sorts. Since the template is infinite, \propQ{} is a condition on infinitely many finite structures, each with infinitely many relations. A priori it is neither clearly decidable nor clearly related to the complexity of $\CSP(\M)$; the finite images $\D_N$ lose the integer structure, and solutions of the finite images need not lift.

The natural guess is that \propQ{} is equivalent to a single condition of the following kind: for a prime $p$, some cyclic operation $c$ on the finite sorts together with the affine combination $\sum_i\gamma_ix^i$, $\sum_i\gamma_i=1$, $\gamma_i\equiv p^{-1}\pmod m$, preserves all relations for all coefficient vectors $\gamma$ outside finitely many hyperplanes. We show that this guess is false when several integer sorts are present (\cref{thm:F}), and that the correct condition uses independent coefficient vectors on certain blocks of integer sorts.

\subsection{Main results}

Let $m=\lcm(2,\text{all moduli in the fibre formulas})$. Two integer sorts are \emph{linked} if the relation $\{(a,a):a\in\Z\}$ between them is pp-definable, after finite constants are added; the classes of this equivalence relation are the \emph{blocks}, and the block partition is denoted $\Pi_*$. For a partition $\Pi$ of the integer sorts and a prime $p\nmid m$, a \emph{block-generic certificate} $(\Pi,p,c)$ consists of one idempotent cyclic $p$-ary operation $c$ on each finite sort such that, for every relation $R$ and every $p$ tuples of $R$, the tuple obtained by applying $c$ to the finite coordinates and the combination $\sum_i\gamma^B_ix^i$ to the integer coordinates of sorts in block $B\in\Pi$ belongs to $R$, for all permitted coefficient vectors $(\gamma^B)_{B\in\Pi}$ outside finitely many proper hyperplanes (\cref{def:certificate}).

\begin{maintheorem}[structure under \propQ]\label{thm:A}
Assume \propQ.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item For every pp-definable set $S$ of integer tuples, every finite image $q_N(S)$ is empty or a coset (\cref{lem:coset}); if $S$ is covered by finitely many affine hyperplanes, one of them contains $S$ (\cref{lem:hypercover}).
\item The rational affine hull of every nonempty pp-definable set with a period-$m$ Boolean description is a product of affine spaces over the blocks of $\Pi_*$ (\cref{lem:splitting,cor:producthull}).
\item For every prime $p\nmid m$ and every idempotent cyclic $p$-ary polymorphism $f$ of $\D_m$, the finite components of $f$ form a block-generic certificate for $\Pi_*$ (\cref{thm:necessity,cor:anyprime}). Such polymorphisms exist for every prime $p>m^r\prod_j\abs{E_j}$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[a decidable criterion]\label{thm:B}
Let $r\ge1$ and let $p_0$ be the least prime greater than $K=m^r\prod_j\abs{E_j}$. The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\M$ satisfies \propQ;
\item some partition $\Pi$ and some operations $c$ form a block-generic certificate $(\Pi,p_0,c)$;
\item for every prime $q>K$ there is a block-generic certificate $(\Pi_*,q,c_q)$.
\end{enumerate}
Whether a candidate $(\Pi,p_0,c)$ is a certificate is decidable, so \propQ{} is decidable. If \propQ{} holds, $\Pi_*$ is the unique finest partition admitting a certificate, and it is computable (\cref{thm:amplification,thm:allN,thm:criterion,thm:finest}).
\end{maintheorem}

\begin{maintheorem}[polynomial-time search]\label{thm:C}
If $\M$ satisfies \propQ, there is a deterministic polynomial-time algorithm that, given an instance of $\CSP(\M)$, either reports that it is unsatisfiable or returns a satisfying assignment whose integers have polynomially many bits. The same holds for instances with prescribed values of some variables, given in binary (\cref{thm:decision,thm:search,cor:pins}).
\end{maintheorem}

The algorithm maintains an integer affine space $L$ containing the integer parts of all solutions, refines it only by equations taken from the input, and uses exact residue images of the atoms relative to $L$, compressed into finite tables of bounded arity that are all preserved by one fixed cyclic operation. The finite parts are solved by the algorithms of Bulatov and Zhuk \cite{Bulatov2017,Zhuk2020} for one fixed finite language. A satisfying integer point is then found on a moment curve $(s,s^2,\dots,s^d)$ inside a residue class.

\begin{maintheorem}[geometry of solution sets]\label{thm:D}
Assume \propQ, and let $S\subseteq\Z^n$ be the set of integer parts of all solutions of a satisfiable instance. The algorithm of \cref{thm:C} computes in polynomial time an integer vector $u$ and an integer matrix $B$ with independent columns such that
\[
\aff_\Q S=u+B\Q^d,\qquad \conv_\R S=u+B\R^d,
\]
together with $d+1$ solutions with a common finite part whose integer parts form an affine basis. It decides in polynomial time whether a given rational affine equation holds on all solutions, with a counterexample otherwise, and every rational affine objective is either constant on all solutions or unbounded above and below, with explicit arithmetic progressions of solutions as certificates (\cref{thm:affinebasis,thm:convex,thm:objective}). In particular, every bounded nonempty pp-definable set of integer tuples has exactly one element (\cref{cor:rigidity}).
\end{maintheorem}

\begin{maintheorem}[dichotomy]\label{thm:E}
For every template $\M$ of the class:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item every satisfiable instance has a satisfying assignment of polynomial bit length, so $\CSP(\M)\in\NP$ (\cref{thm:smallwitness});
\item $\M$ is homomorphically equivalent to a core $\M'$ of the class, which is computable from $\M$ (\cref{prop:core});
\item if $\M'$ satisfies \propQ, then $\CSP(\M)\in\PT$; otherwise $\CSP(\M)$ is $\NP$-complete (\cref{thm:hardness,thm:dichotomy}).
\end{enumerate}
Which case occurs is decidable. A template containing the singleton relations of all elements of its finite sorts is its own core.
\end{maintheorem}

\begin{maintheorem}[independent blocks are necessary]\label{thm:F}
There is a template $\cC$ with two integer sorts, one finite sort with three elements and, besides the arithmetic relations and the singletons of the finite sort, a single ternary relation, which is a core, satisfies \propQ, and has $\CSP(\cC)\in\PT$, but for which no block-generic certificate with a single block exists, at any prime arity and for any operation on the finite sort (\cref{thm:counterexample}).
\end{maintheorem}

We also verify a number of numerical claims by computation (\cref{sec:computations}); these computations are checks of the proofs, not parts of them.

\subsection{Discussion}

\paragraph{Why finite images.} The templates themselves have very few polymorphisms. A polymorphism of $(\Z;+,1)$ of arity $k$ is a group homomorphism $\Z^k\to\Z$ fixing $(1,\dots,1)$, that is, $x\mapsto\sum_ia_ix_i$ with $\sum_ia_i=1$. If two coefficients $a_1,a_2$ are nonzero, one can choose nonzero integers $\delta_i$ with $\sum_ia_i\delta_i=0$ (take $\delta_i$ for $i\ge3$ divisible by $\gcd(a_1,a_2)$ and solve for $\delta_1,\delta_2$ along the line of solutions), and then the polymorphism maps pairs $(x_i,x_i+\delta_i)$ of the relation $\ne$ to an equal pair. So the polymorphisms of $(\Z;+,1,\ne)$ are the projections, although $\CSP(\Z;+,1,\ne)$ is in $\PT$. Since integer templates are not $\omega$-categorical, the polymorphism theory of \cite{BodirskyNesetril2006,BartoPinsker2016,BodirskyPinsker2015topological} does not apply either. This is why \propQ{} is formulated on the finite images $\D_N$, and why the certificates use affine combinations that are valid only outside finitely many hyperplanes depending on the inputs; such ``generic operations'' play the role of polymorphisms in all our arguments.

\paragraph{Blocks.} The role of the blocks is the main new phenomenon. In a single integer sort every linear equation is pp-definable from addition and $1$. Across sorts, an external affine form such as $x-y$ with $x\in Z_1$, $y\in Z_2$ may occur in a fibre formula without $x=y$ being pp-definable. \Cref{thm:A}(ii) shows that this never matters for affine hulls of pp-definable sets: under \propQ{} they never mix unlinked sorts. The key step (\cref{lem:splitting}) is a minimal-support argument in a complement of the within-block directions, which would otherwise produce a pp definition of an identity between unlinked sorts. On the other hand, fibres can mix unlinked sorts, and \cref{thm:F} shows that a single shared coefficient vector then fails, already in the simplest case.

\paragraph{From one arity to all.} The equivalence in \cref{thm:B} rests on an amplification argument (\cref{thm:amplification}): a term in a $p$-ary certificate, evaluated with fresh independent coefficient vectors at each node, yields generic preservation at every prime arity larger than $K$. Cyclic terms of all such arities exist by the theorem of Barto and Kozik \cite[Theorem~4.1]{BartoKozik2012}. The node coefficients must be chosen inductively, because the exceptional hyperplanes at a node depend on its children (\cref{lem:termtree}).

\paragraph{Hyperplane covers.} A recurring tool is the finite hyperplane-cover property \cref{thm:A}(i). Its proof counts points of an affine subspace over a finite field $\F_q$, in the spirit of classical results on covering finite geometries by hyperplanes \cite{Jamison1977,BrouwerSchrijver1978,AlonFuredi1993}. Combined with the elementary fact that a nonzero polynomial does not vanish on a full lattice, which is the integer version of the Schwartz--Zippel lemma \cite{Schwartz1980,Zippel1979,DeMilloLipton1978,Alon1999}, it controls all genericity arguments. The witness construction derandomises this fact explicitly with the moment curve, an idea familiar from polynomial identity testing \cite{KlivansSpielman2001,KabanetsImpagliazzo2004,ShpilkaYehudayoff2010}.

\paragraph{Algorithms.} The algorithm of \cref{thm:C} uses the finite-domain algorithms of \cite{Bulatov2017,Zhuk2020} as a black box for one fixed finite constraint language, and Hermite normal forms \cite{KannanBachem1979,DomichKannanTrotter1987,Iliopoulos1989,StorjohannLabahn1996,MicciancioWarinschi2001,Cohen1993} for the integer linear algebra, together with exact rational elimination \cite{Edmonds1967,Bareiss1968}. The delicate point is that the finite relaxation changes with the current affine space; we show that all relaxations belong to one fixed finite language preserved by one fixed cyclic operation (\cref{prop:fixedsolver}), and that the coefficient sizes stay polynomial because only equations from the input are ever stored (\cref{prop:bitsizes}).

\paragraph{Geometry.} \Cref{thm:D} shows that tractable equality--congruence problems have a very rigid solution geometry: the real convex hull of the integer solutions is an affine space, so all linear optimisation problems over them are trivial, in contrast with integer programming \cite{Lenstra1983,Meyer1974,HochbaumNaor1994}. This is a consequence of \propQ{} and fails without it: the set $\{0,1\}$ is pp-definable in many $\NP$-complete templates of the class.

\paragraph{Relation to earlier work.} For one integer sort and no finite sorts, \cref{thm:E} and the theorem of Bodirsky, Martin, Mamino and Mottet \cite{BodirskyMartinMaminoMottet2018} both classify the same problems. We show directly that Horn definability implies \propQ{} (\cref{prop:horn}); the two classifications together show that, assuming $\PT\ne\NP$, the converse holds as well (\cref{cor:hornQ}). The multi-sorted algebraic approach goes back to Bulatov and Jeavons \cite{BulatovJeavons2003}, and the passage between many sorts and products that we use is standard. The meta-question of deciding tractability conditions has been studied for finite templates \cite{ChenLarose2017,FreeseValeriote2009,Horowitz2013,KazdaEtAl2020}; \cref{thm:B} answers the corresponding decidability question for our class, without a complexity bound. Related questions about integer lattice equations, Presburger selection and the effect of changing the domain of a problem are treated in \cite{Ganz2026periodic,Ganz2026presburger,Ganz2026domain}, and the $\NP$-completeness of a rank-two completion problem over the integers in \cite{Ganz2026ranktwo}.

\subsection{Outline of the proofs}

A cyclic polymorphism of $\D_N$ of prime arity $p\nmid N$ acts on residues by the $p$-mean (\cref{lem:means}). Two consequences drive the structure theory: finite images of pp-definable sets are cosets, and, by counting points of affine subspaces of $\F_q^d$, a pp-definable set covered by finitely many hyperplanes lies in one of them. These facts show that the direction lattice of a pp-definable set with a period-$m$ description is itself pp-definable, by a scaled difference formula (\cref{lem:directions}), and a minimal-support argument shows that pp-definable lattices split over the blocks (\cref{lem:splitting}).

The certificate of \cref{thm:A}(iii) is extracted from a cyclic polymorphism $f$ of $\D_m$. Given $p$ tuples of a relation, we write down a pp diagram whose rows are the cyclic shifts of the inputs combined with integer coefficient variables, one vector per block. Applying $f$ to the reduced diagram and lifting gives $p$ actual tuples with a common finite part in the hull $H$ of the inputs. A circulant matrix $I+K$ with $K$ nilpotent modulo $p$ (\cref{lem:circulant}) shows that these tuples span $H$, and generic preservation follows from the existence of a residue cell with full affine hull. For \cref{thm:B}, we evaluate a cyclic term of large prime arity with independent coefficient vectors at every node, choosing the node coefficients inductively from the leaves (\cref{lem:termtree}).

The algorithm of \cref{thm:C} maintains the affine space $L$ and two finite problems on the residues of the parameters of $L$: the exact relaxation $F_L$, which is necessary for satisfiability, and the generic acceptance problem $F^\gen_L$, which is sufficient. Both are encoded by bounded tables preserved by one fixed operation. If $F^\gen_L$ is satisfiable, the moment curve produces a solution; if $F_L$ is not, there is none; in the remaining case some supported set has a proper affine hull, and the hyperplane-cover property applied to this pp-definable set provides an original cell of the input whose equations shrink $L$. The geometry of \cref{thm:D} follows from a uniform threshold for arithmetic progressions in the final residue class, and the hardness half of \cref{thm:E} from a finite reduct of a finite image $\D_N$ without Taylor polymorphisms and the theorem of Bulatov, Jeavons and Krokhin.

\subsection{Organisation}

\Cref{sec:prelim} fixes the setting. \Cref{sec:arith} collects the arithmetic tools: avoidance of hyperplanes on lattices, the moment-curve construction with explicit bit bounds, integer linear systems and their residue images, and a decision procedure for Boolean combinations of affine equations and congruences. \Cref{sec:Qpp} derives the consequences of \propQ{} for pp-definable sets, \cref{sec:necessity} proves the existence of block-generic certificates, and \cref{sec:criterion} proves \cref{thm:B}. \Cref{sec:algorithm} gives the algorithm of \cref{thm:C}, \cref{sec:geometry} proves \cref{thm:D}, and \cref{sec:dichotomy} proves \cref{thm:E}. \Cref{sec:examples} contains examples, in particular the template of \cref{thm:F}, two worked runs of the algorithm, and the computations. \Cref{sec:related} compares our results with other classifications, and \cref{sec:open} lists open problems. \Cref{app:bounds} gives an avoidance procedure with shorter outputs, size bounds for the geometric data and a procedure for geometric queries; \cref{app:boundary} treats degenerate inputs, \cref{app:compression} variants of the compression, and \cref{app:computations} further computations.

\paragraph{Conventions.} $\N=\{0,1,2,\dots\}$. For a prime $p$ coprime to $m$, $p^{-1}$ denotes the inverse of $p$ modulo $m$ (or modulo another modulus named in the context). The binary length of an integer $a$ is $\len(a)=1+\lceil\log_2(1+\abs a)\rceil$. Affine hulls are finite affine combinations, convex hulls finite convex combinations; no closures are taken.
\section{Preliminaries}\label{sec:prelim}

\subsection{Templates}

\begin{definition}[templates]\label{def:template}
A \emph{template} $\M$ consists of the following data.
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=2.6em]
\item Finitely many \emph{integer sorts} $Z_1,\dots,Z_r$, $r\ge0$, each a copy of $\Z$, and finitely many nonempty finite sorts $E_1,\dots,E_t$, $t\ge0$.
\item A finite relational signature. Each relation symbol $R$ has a sort pattern: a list of $k_R$ integer argument places, each with an integer sort, and a list of finite argument places, each with a finite sort. We write tuples of $R$ as $(x,\eta)$ with $x\in\Z^{k_R}$ and $\eta$ a tuple of finite values.
\item On each integer sort $Z_s$ the template contains the graph of addition $\{(a,b,c)\in Z_s^3:a+b=c\}$ and the singleton $\{1\}\subseteq Z_s$ as basic relations.
\item For every relation $R$ and every tuple $\eta$ of finite values of the right sorts, a Boolean formula $\varphi_{R,\eta}(x)$ is fixed whose atoms are affine equations $\ell(x)=0$ and affine congruences $\ell(x)\equiv0\pmod d$, where $\ell(x)=a_0+\sum_ja_jx_j$ has integer coefficients and $d\ge1$; all Boolean connectives, including negation, are allowed. The fibre of $R$ at $\eta$ is
\[
R(\cdot,\eta)=\{x\in\Z^{k_R}:\varphi_{R,\eta}(x)\},\qquad R=\{(x,\eta):x\in R(\cdot,\eta)\}.
\]
\end{enumerate}
The formulas $\varphi_{R,\eta}$ form the \emph{fibre presentation}. A negated equation is a \emph{disequation}. The affine forms in a fibre formula may involve coordinates of different integer sorts; such an \emph{external} form does not by itself make any relation between different sorts pp-definable. The \emph{period} of the presentation is
\[
m=\lcm\bigl(2,\ \text{all moduli $d$ occurring in all fibre formulas}\bigr).
\]
\end{definition}

The factor $2$ in $m$ guarantees $m\ge2$, which is used in \cref{thm:amplification}. Every congruence in the presentation has a modulus dividing $m$, so on a residue class $r+m\Z^{k_R}$ every congruence atom has constant truth value.

\begin{remark}\label{rem:ppaddition}
Requiring addition and $1$ as basic relations is a normalisation: if they are merely pp-definable, naming them does not change the pp-definable relations, hence not \propQ{} nor the complexity of $\CSP(\M)$, since every new atom can be replaced by its fixed pp definition. Relations with only finite arguments are allowed; their fibre formulas are the constants \emph{true} or \emph{false}. If $r=0$, $\M$ is a finite many-sorted structure.
\end{remark}

\begin{remark}\label{rem:qe}
Every relation first-order definable in $(\Z;+,1)$ is a Boolean combination of linear equations and congruences, by quantifier elimination for $(\Z;+,1)$ in the language of linear and modular linear equations; see \cite[Section~2]{BodirskyMartinMaminoMottet2018}. Thus, for $r=1$ and $t=0$, the templates are exactly the finite-signature expansions of $(\Z;+,1)$ by relations first-order definable in $(\Z;+,1)$. Apart from \cref{cor:unary}, we never use quantifier elimination in our proofs: whenever a Boolean description of a pp-definable set is needed, it is constructed explicitly, with a controlled period. Quantifier elimination for Presburger arithmetic goes back to Presburger \cite{Presburger1991}; for its complexity see \cite{Oppen1978,FischerRabin1998,Haase2018}.
\end{remark}

\subsection{Primitive-positive formulas and instances}

A \emph{pp formula} is a formula $\exists y\,\bigwedge_{i}\alpha_i$, where each $\alpha_i$ is an atomic formula $R(z)$ with a basic relation $R$, or a typed equality $z_1=z_2$ between variables of the same sort. A relation is \emph{pp-definable} if it is the set of satisfying assignments of the free variables of a pp formula. Finite singleton relations, when adjoined, are written as \emph{finite pins}.

An instance of $\CSP(\M)$ is a pp sentence. After renaming bound variables and removing the quantifier prefix, an instance consists of integer variables $x=(x_1,\dots,x_n)$, each with an integer sort, finite variables $\eta$, and a finite list of atoms. We separate the atoms into
\begin{itemize}[leftmargin=2em]
\item \emph{arithmetic atoms}: addition atoms $x_i+x_j=x_k$, pins $x_i=1$, and typed equalities $x_i=x_j$, each within one sort; they form an integer linear system $\cE_0$;
\item \emph{finite equalities} $\eta_i=\eta_j$, which we eliminate by identifying variables;
\item all remaining atoms $a\in\cA$, written $R_a(x,\eta_a)$; their integer arguments are coordinates of $x$ and their finite arguments coordinates of $\eta$, repetitions allowed.
\end{itemize}
The input length $\abs\Phi$ of an instance $\Phi$ is the number of symbols in this list. Since the template is fixed, all arities, coefficients and moduli in fibre formulas are constants. Prescribed integer values in binary will be allowed only in \cref{sec:pins}.

\begin{lemma}[arithmetic inside one sort]\label{lem:samesort}
In one integer sort, every relation $\{x:\ell(x)=0\}$ and $\{x:\ell(x)\equiv0\pmod d\}$ with integer coefficients is pp-definable from addition and $1$. The constant $a\in\Z$, given in binary, has a pp definition with $O(1+\len(a))$ atoms.
\end{lemma}

\begin{proof}
The atom $z+o=o$ with $o=1$ defines $z=0$, and $x+y=z$ with $z=0$ defines $y=-x$. Repeated addition defines $y=kx$ for $k\in\N$, and with negation for all $k\in\Z$. Every linear form is assembled from such terms with existentially quantified intermediate sums, so every linear equation is pp-definable. A congruence $\ell(x)\equiv0\pmod d$ is equivalent to $\exists w\,(\ell(x)=dw)$. For the constant $a>0$, read its binary digits from the leading digit; starting from $v=o$, each further digit doubles the current value by $v+v=w$ and, for a digit $1$, adds $o$. By induction on the number of digits read, the current value is the number formed by the digits read so far. For $a<0$ define $v=\abs a$ and impose $x+v=z$. This uses at most two atoms and two variables per digit.
\end{proof}

\subsection{Polymorphisms and finite algebra}

A many-sorted operation of arity $k$ is a family $f=(f_s)$ of maps $f_s\colon A_s^k\to A_s$, one for each sort $A_s$. It \emph{preserves} a relation if applying it coordinatewise to any $k$ tuples of the relation gives a tuple of the relation; a \emph{polymorphism} of a structure preserves all its relations. A unary polymorphism is an \emph{endomorphism}. The operation $f$ is \emph{idempotent} if $f(a,\dots,a)=a$ on every sort, and \emph{cyclic} if $f(a_0,a_1,\dots,a_{k-1})=f(a_1,\dots,a_{k-1},a_0)$ on every sort. An idempotent operation $f$ is \emph{Taylor} if for every position $j<k$ there are words $u,v\in\{X,Y\}^k$ with $u_j=X$, $v_j=Y$ and $f(u)=f(v)$ as an identity, the same identities on every sort \cite{Taylor1977}. It is a \emph{weak near-unanimity} (WNU) operation if $k\ge2$ and $f(Y,X,\dots,X)=f(X,Y,X,\dots,X)=\dots=f(X,\dots,X,Y)$ \cite{MarotiMcKenzie2008}.

\begin{lemma}\label{lem:cyclicTaylor}
An idempotent cyclic operation of arity $k\ge2$ is a Taylor operation and a weak near-unanimity operation.
\end{lemma}

\begin{proof}
The words with a single $Y$ are cyclic rotations of each other, so cyclicity gives the WNU identities. For position $j$, let $u$ have $X$ in position $j$ and $Y$ elsewhere, and let $v$ be its rotation by one place; since $k\ge2$, $v_j=Y$, and $f(u)=f(v)$ by cyclicity.
\end{proof}

\begin{lemma}[products of sorts]\label{lem:product}
Let $A_1,\dots,A_s$ be nonempty finite sets with operations $f_i\colon A_i^k\to A_i$, and let $f$ be the coordinatewise operation on $A=A_1\times\dots\times A_s$. Every term $\tau$ in $f$ acts coordinatewise by the corresponding terms in the $f_i$, and an identity between terms holds in $(A;f)$ if and only if it holds in every $(A_i;f_i)$. If $(f_i)$ is a many-sorted polymorphism of a structure, so is every term family in it, for any set of relations.
\end{lemma}

\begin{proof}
The first assertion follows by induction on $\tau$. An identity on every factor holds coordinatewise on $A$. Conversely, fix elements of all factors other than $A_i$ and vary the $A_i$-coordinates of the inputs: an identity on $A$ restricts to $A_i$. For preservation, evaluate a term on tuples of a relation from the leaves upward; at every node a polymorphism is applied to tuples of the relation.
\end{proof}

For terms, identities and varieties we follow \cite{BurrisSankappanavar1981}. We use two deep theorems on finite algebras.

\begin{theorem}[Barto--Kozik {\cite[Theorem~4.1]{BartoKozik2012}}]\label{thm:BK}
Let $A$ be a finite idempotent algebra that generates a Taylor variety, for instance an idempotent algebra with a Taylor term. Then $A$ has a cyclic term of arity $p$ for every prime $p>\abs A$.
\end{theorem}

\begin{theorem}[Bulatov \cite{Bulatov2017}, Zhuk \cite{Zhuk2017,Zhuk2020}]\label{thm:BZ}
Let $\Gamma$ be a finite set of relations on a finite set $D$ that is preserved by a weak near-unanimity operation. Then $\CSP(D;\Gamma)$ is solvable in polynomial time.
\end{theorem}

\Cref{thm:BZ} is the tractability half of the finite-domain dichotomy, in the form of \cite[Theorem~4]{Bulatov2017}, implication $(2)\Rightarrow(1)$, applied to the idempotent algebra on $D$ whose basic operation is the WNU operation. If $\Gamma$ contains all singletons and is a core, failure of the condition gives $\NP$-completeness \cite{BulatovJeavonsKrokhin2005}, see \cite[Theorem~1.4]{BartoKozik2012}; we use this in \cref{sec:dichotomy}. For the passage between Taylor, weak near-unanimity, cyclic and Siggers terms see also \cite{MarotiMcKenzie2008,Siggers2010,KearnesMarkovicMcKenzie2014,Olsak2017,BartoKozikStanovsky2015,KozikEtAl2015,BartoKozik2010}.

\begin{lemma}[many-sorted finite CSPs]\label{lem:cylinder}
Let $A_1,\dots,A_s$ be nonempty finite sorts, $f$ a many-sorted idempotent cyclic operation of arity $k\ge2$, and $K\ge1$. There is a polynomial-time algorithm that solves every many-sorted instance whose constraints are relations of arity at most $K$ preserved by $f$, listed explicitly.
\end{lemma}

\begin{proof}
Put $A=\prod_iA_i$ with the coordinatewise operation $f_A$, which is idempotent and cyclic, hence WNU (\cref{lem:cyclicTaylor}). For a sorted relation $T\subseteq A_{i_1}\times\dots\times A_{i_\ell}$ let $\widehat T\subseteq A^\ell$ consist of the tuples whose $i_j$-th coordinates in place $j$ form a tuple of $T$. Since reading a coordinate commutes with $f_A$, $f_A$ preserves $\widehat T$. Replace every sorted variable by an $A$-valued variable and every constraint by its cylinder. A sorted solution extends to an $A$-valued one by arbitrary values in the unused coordinates (the sorts are nonempty), and an $A$-valued solution restricts to a sorted one, so the instances are equisatisfiable. The relations on $A$ of arity at most $K$ preserved by $f_A$ form one fixed finite language $\Gamma$, and every cylinder belongs to it. \Cref{thm:BZ} gives a polynomial-time algorithm for $\CSP(A;\Gamma)$; locating the symbol of a given relation is a comparison of tables of constant size.
\end{proof}

\subsection{Finite images and the condition \texorpdfstring{\propQ}{(Q)}}

\begin{definition}\label{def:Q}
For $N\ge1$ let $q_N$ reduce integer coordinates modulo $N$ and fix finite coordinates. $\D_N=\D_N(\M)$ is the many-sorted finite structure with sorts $\Z/N$ (one for each integer sort) and $E_1,\dots,E_t$, whose relations are all $q_N(S)$ with $S$ pp-definable in $\M$. The template satisfies \propQ{} if, for every $N\ge1$, $\D_N$ has an idempotent Taylor polymorphism.
\end{definition}

The structure $\D_N$ has infinitely many relations. By \cref{lem:product,thm:BK}, \propQ{} holds if and only if, for every $N$, $\D_N$ has an idempotent cyclic polymorphism of every prime arity $p>N^r\prod_j\abs{E_j}$: apply \cref{thm:BK} to the product algebra $(\Z/N)^r\times\prod_jE_j$ whose only basic operation is the given Taylor polymorphism; its term operations are polymorphisms by \cref{lem:product}, and conversely cyclic operations are Taylor by \cref{lem:cyclicTaylor}.

\begin{lemma}[finite pins]\label{lem:pins}
Adjoining to $\M$ the singleton relations of all elements of all finite sorts preserves \propQ.
\end{lemma}

\begin{proof}
Let $S$ be pp-definable in the expansion. Replacing the finite pins in a pp definition by new free variables gives a parameter-free pp formula defining a relation $S'$ with $S$ equal to a slice of $S'$ at fixed finite values $\bar e$. Then $q_N(S)$ is the slice of $q_N(S')$ at $\bar e$. An idempotent polymorphism of $\D_N(\M)$ preserves $q_N(S')$, maps tuples with finite part $\bar e$ to tuples with finite part $\bar e$, and therefore preserves $q_N(S)$; it also preserves the pins.
\end{proof}

From now on, when \propQ{} is assumed, we assume that all finite pins are present; pp-definability refers to this expansion. Adjoining pins does not change the instances of the original template, so algorithms for the expansion solve the original problem.

\subsection{Blocks}

\begin{definition}[blocks]\label{def:blocks}
Two integer sorts $Z_s,Z_{s'}$ are \emph{linked}, $Z_s\sim Z_{s'}$, if the identity relation $E_{ss'}=\{(a,a):a\in\Z\}\subseteq Z_s\times Z_{s'}$ is pp-definable (with finite pins). The relation $\sim$ is an equivalence relation: $E_{ss}$ is the typed equality, $E_{s's}$ is obtained from $E_{ss'}$ by swapping variables, and $E_{ss''}(x,z)\iff\exists y\,(E_{ss'}(x,y)\wedge E_{s's''}(y,z))$. Its classes are the \emph{blocks}; the partition is $\Pi_*$.
\end{definition}

\begin{lemma}[arithmetic inside one block]\label{lem:block}
Every affine equation and every affine congruence all of whose variables have sorts in one block of $\Pi_*$ is pp-definable.
\end{lemma}

\begin{proof}
Choose one sort $Z_s$ in the block. Copy every variable $x$ of another sort $Z_{s'}$ of the block into a new variable $x'$ of sort $Z_s$ by the pp-definable identity $E_{s's}(x,x')$, apply \cref{lem:samesort} in $Z_s$, and quantify the copies.
\end{proof}

For a set of integer coordinates, each with an integer sort, and a block $B$, write $x_B$ for the subtuple of coordinates whose sort lies in $B$. A rational affine space $H$ in such a coordinate space is a \emph{product over} a partition $\Pi$ if $H=\prod_{B\in\Pi}H_B$ for affine spaces $H_B$ in the coordinates of block $B$ (an empty set of coordinates contributes a point). If $H$ is a product over $\Pi$, it is a product over every coarser partition.

\subsection{Coefficient spaces and certificates}

Let $\Pi$ be a partition of the integer sorts, $n\ge2$ an integer and $M\ge1$ coprime to $n$. Put
\begin{align*}
W_{\Pi,n}&=\prod_{B\in\Pi}\Bigl\{\gamma^B\in\Q^n:\sum_{i=0}^{n-1}\gamma^B_i=1\Bigr\},\\
\Gamma_{\Pi,n,M}&=\bigl\{\gamma\in W_{\Pi,n}:\gamma^B_i\in\Z,\ \gamma^B_i\equiv n^{-1}\pmod M\bigr\}.
\end{align*}
We call the elements of $\Gamma_{\Pi,n,M}$ \emph{permitted} coefficients. For a list of $n$ tuples $x^0,\dots,x^{n-1}$ of integer coordinates with sorts, the \emph{block combination} is the tuple $z(\gamma)$ with
\[
z(\gamma)_j=\sum_{i=0}^{n-1}\gamma^{B(j)}_ix^i_j,
\]
where $B(j)$ is the block of the sort of coordinate $j$. A property of $\gamma$ holds \emph{generically} if it holds for all $\gamma\in\Gamma_{\Pi,n,M}$ outside a finite union of proper rational affine hyperplanes of $W_{\Pi,n}$. (A hyperplane that does not meet $W_{\Pi,n}$, or contains it, is not proper and is not allowed as an exception.)

\begin{definition}[block-generic certificates]\label{def:certificate}
Let $r\ge1$, let $\Pi$ be a partition of the integer sorts, let $p$ be a prime not dividing $m$, and let $c=(c_E)$ be an idempotent cyclic $p$-ary operation on the finite sorts. The triple $(\Pi,p,c)$ is a \emph{block-generic certificate} if for every basic relation $R$ and all tuples $(x^0,\eta^0),\dots,(x^{p-1},\eta^{p-1})\in R$ the tuple
\[
\bigl(z(\gamma),\ c(\eta^0,\dots,\eta^{p-1})\bigr)
\]
belongs to $R$ for generic $\gamma\in\Gamma_{\Pi,p,m}$; the exceptional hyperplanes may depend on $R$ and on the input tuples. If $\Pi$ has a single block we speak of a \emph{shared-coefficient certificate}.
\end{definition}

A certificate is not a polymorphism of $\M$: the combination is defined only for generic coefficients, which depend on the inputs. It describes a family of operations that is rich enough for all finite pp diagrams (\cref{lem:ppextension}).

\subsection{Endomorphisms and cores}

\begin{lemma}\label{lem:endoid}
Every endomorphism of $\M$, and every endomorphism of $\D_N$, is the identity on every integer sort.
\end{lemma}

\begin{proof}
An endomorphism preserves the addition graph, so its integer component is an additive homomorphism of $\Z$ or of $\Z/N$; it maps $1$ to $1$, hence it is the identity.
\end{proof}

\begin{definition}\label{def:core}
$\M$ is a \emph{core} if every endomorphism of $\M$ is an embedding, that is, injective and reflecting all relations \cite{Bodirsky2021book,BodirskyMartinMaminoMottet2018}.
\end{definition}

By \cref{lem:endoid}, an endomorphism $e$ of $\M$ is determined by its finite components. If $e$ is injective on the finite sorts, it permutes them, so $e^k$ is the identity for some $k\ge1$ and $e^{k-1}$ is an inverse endomorphism; hence $e$ is an automorphism. Thus $\M$ is a core if and only if all its endomorphisms are injective. If $\M$ contains all finite pins, its only endomorphism is the identity, and $\M$ is a core.
\section{Arithmetic tools}\label{sec:arith}

\subsection{Avoiding hyperplanes on lattices}

A \emph{full lattice} in a rational affine space $H\subseteq\Q^n$ is a set $v+C\Z^e$, with $v\in\Q^n$ and $C\in\Q^{n\times e}$, whose rational affine hull is $H$.

\begin{lemma}\label{lem:polyavoid}
A nonzero polynomial $P\in\Q[z_1,\dots,z_d]$ has a point $z\in\Z^d$ with $P(z)\ne0$. Consequently, if $U$ is a full lattice in $H$ and $g_1,\dots,g_h$ are affine functions with rational coefficients, none of which vanishes identically on $H$, then some $x\in U$ satisfies $g_j(x)\ne0$ for all $j$.
\end{lemma}

\begin{proof}
For $d=0$, $P$ is a nonzero constant. For $d\ge1$ write $P=\sum_{k=0}^{K}P_k(z_1,\dots,z_{d-1})z_d^k$ with $P_K\ne0$. By induction there is an integer point $w$ with $P_K(w)\ne0$; then $P(w,z_d)$ is a nonzero univariate polynomial of degree $K$. It has at most $K$ roots, since each root $a$ splits off a factor $z_d-a$ by division with remainder. An integer $z_d$ outside the roots works.

For the second statement write $U=v+C\Z^e$. The pullback $g_j(v+Cz)$ is an affine polynomial in $z$; it is not zero, for otherwise $g_j$ would vanish on $U$ and hence on its affine hull $H$. The product of the pullbacks is a nonzero polynomial, since the product of the leading forms of nonzero polynomials (for any monomial order) is the leading form of the product. Apply the first statement to the product.
\end{proof}

\Cref{lem:polyavoid} is the integer form of the lemma of Schwartz, Zippel and DeMillo--Lipton \cite{Schwartz1980,Zippel1979,DeMilloLipton1978}; see also the Combinatorial Nullstellensatz \cite{Alon1999}. In this paper it replaces all probabilistic arguments; an explicit derandomisation follows in \cref{sec:moment}.

\begin{lemma}\label{lem:separate}
Let $E\subsetneq H$ be nonempty rational affine spaces. There is an affine function $g$ with integer coefficients that vanishes on $E$ and does not vanish identically on $H$. Consequently, if a set $X\subseteq H$ is contained in a finite union of affine spaces each properly contained in $H$, then $X$ is contained in a finite union of zero sets of affine forms that do not vanish identically on $H$.
\end{lemma}

\begin{proof}
Choose $e_0\in E\cap\Q^n$. Extend a rational basis of the direction space $E-e_0$ to a basis of $H-e_0$ by at least one vector $w$, and further to a basis of $\Q^n$. Let $\lambda$ be the linear functional that is $1$ on $w$ and $0$ on all other basis vectors. Then $g(x)=\lambda(x-e_0)$ vanishes on $E$ and $g(e_0+w)=1$. Clearing denominators gives integer coefficients.
\end{proof}

\begin{lemma}\label{lem:hullsurvives}
Let $U$ be a full lattice in $H$ and let $g_1,\dots,g_h$ be affine functions not vanishing identically on $H$. Then $U'=\{x\in U:g_j(x)\ne0\text{ for all }j\}$ is nonempty and $\aff_\Q U'=H$.
\end{lemma}

\begin{proof}
$U'\ne\emptyset$ by \cref{lem:polyavoid}. If $E=\aff_\Q U'$ were properly contained in $H$, \cref{lem:separate} would give $g$ vanishing on $U'$ but not identically on $H$; applying \cref{lem:polyavoid} to $g_1,\dots,g_h,g$ gives a point of $U'$ with $g\ne0$, a contradiction.
\end{proof}

\begin{lemma}[permitted coefficients]\label{lem:coeffs}
For a partition $\Pi$, an integer $n\ge2$ and $M\ge1$ with $\gcd(n,M)=1$, the set $\Gamma_{\Pi,n,M}$ is a full lattice in $W_{\Pi,n}$. If $M\mid M'$ with $\gcd(n,M')=1$, then $\Gamma_{\Pi,n,M'}\subseteq\Gamma_{\Pi,n,M}$ is also a full lattice in $W_{\Pi,n}$.
\end{lemma}

\begin{proof}
Let $a\in\Z$ with $na\equiv1\pmod M$. In one block the vector $(1-(n-1)a,a,\dots,a)$ has sum $1$ and all entries $\equiv a\pmod M$, because $1-(n-1)a\equiv na-(n-1)a=a$. Adding integer multiples of $M(e_i-e_0)$, $1\le i<n$, preserves both conditions, and these vectors span the sum-zero hyperplane. Conversely every permitted vector differs from the base point by an integer vector with sum $0$ and entries divisible by $M$, which is an integer combination of the $M(e_i-e_0)$. Take the product over the blocks. The second statement follows by applying the first to $M'$; inverses modulo $M'$ reduce to inverses modulo $M$.
\end{proof}

\subsection{The moment curve}\label{sec:moment}

We now give a deterministic version of \cref{lem:polyavoid} for affine forms on a residue class of an integer affine space, with explicit bounds.

\begin{definition}\label{def:avoidance}
An \emph{avoidance problem} consists of $u\in\Z^n$, $B\in\Z^{n\times d}$, an integer $m\ge1$, $\rho\in\Z^d$ and affine forms $\ell_j(x)=b_j+\sum_ka_{jk}x_k$, $1\le j\le h$, with integer coefficients, all given in binary. Put $U=u+B(\rho+m\Z^d)$. The task is to find $x\in U$ with $\ell_j(x)\ne0$ for all $j$.
\end{definition}

\begin{lemma}\label{lem:pullback}
Put $x_0=u+B\rho$. Then $\ell_j(x_0+mBz)=c_j+\sum_{i=1}^dv_{ji}z_i$ with $c_j=\ell_j(x_0)$ and $v_{ji}=m\sum_ka_{jk}B_{ki}$, and $\ell_j$ vanishes on all of $U$ if and only if $c_j=0$ and $v_{j1}=\dots=v_{jd}=0$.
\end{lemma}

\begin{proof}
The formula follows by expanding. If $\ell_j$ vanishes on $U$, evaluate the pullback at $z=0$ and at the unit vectors.
\end{proof}

\begin{theorem}[moment-curve avoidance]\label{thm:moment}
In an avoidance problem, suppose no $\ell_j$ vanishes on all of $U$. Then for some integer $s\in\{0,1,\dots,hd\}$ the point
\[
x(s)=u+B\rho+mB\,(s,s^2,\dots,s^d)^{\mathsf T}
\]
satisfies $\ell_j(x(s))\ne0$ for all $j$. The least such $s$ can be found by a deterministic algorithm that is polynomial in the binary input length. If $0\le\rho_i<m$, $\abs{u_k}<2^b$ and $\abs{B_{ki}}<2^b$ with $b\ge1$, then every coordinate of the output satisfies
\[
\abs{x(s)_k}\le 2^b+d\,2^b\bigl(m-1+mM^d\bigr),\qquad M=\max(1,hd),
\]
and has binary length at most $b+2+\lceil\log_2(1+2dm)\rceil+d\lceil\log_2M\rceil$.
\end{theorem}

\begin{proof}
By \cref{lem:pullback} the polynomial $P_j(s)=c_j+\sum_{i=1}^dv_{ji}s^i$ has a nonzero coefficient; the exponents $0,1,\dots,d$ are distinct, so $P_j$ is a nonzero polynomial of degree at most $d$, with at most $d$ roots. The $hd+1$ candidates cannot all be roots of some $P_j$, and $\ell_j(x(s))=P_j(s)$. The algorithm computes all $c_j$ and $v_{ji}$ and evaluates the $P_j$ at $s=0,1,\dots$ by Horner's rule until all values are nonzero. For the bounds, $\abs{s^i}\le M^d$, every coordinate of $B\rho$ is at most $dB_0(m-1)$ in absolute value and every coordinate of $mB(s,\dots,s^d)^{\mathsf T}$ at most $dmB_0M^d$, where $B_0<2^b$; adding $\abs{u_k}<2^b$ gives the first bound, which is less than $2^b(1+2dm)M^d$ and gives the length bound. All intermediate numbers are sums of at most $d+1$ terms bounded by $\max(1,C)M^d$, where $C$ bounds the computed coefficients; $C$ has binary length $O(b+\log(n+1)+\log(d+1)+\len(m)+\max_{j,k}\len(a_{jk})+\max_j\len(b_j))$. There are at most $(hd+1)hd$ Horner steps.
\end{proof}

\begin{remark}\label{rem:curvestart}
The curve must start at $s^1$, not at $s^0$: with $(1,s,\dots,s^{d-1})$ the nonzero form $z_1-1$ would vanish identically along the curve. If $h=0$ or $d=0$, the theorem returns $s=0$ and $x=u+B\rho$.
\end{remark}

\subsection{Integer linear systems}

\begin{lemma}[rational linear algebra]\label{lem:ratlin}
For rational matrices given in binary, rank, consistency, a parametrisation of the solution space, containment of affine spaces and the affine hull of finitely many parametrised affine spaces are computable in polynomial time, and all returned numbers have polynomial binary length.
\end{lemma}

\begin{proof}
Clear denominators row by row. In Gaussian elimination with reduced fractions, every entry of a Schur complement equals a ratio of two minors of the original matrix, by the identity $\det\left(\begin{smallmatrix}P&u\\v&a\end{smallmatrix}\right)=\det(P)\,(a-vP^{-1}u)$ for an invertible pivot block $P$. A $k\times k$ minor with entries at most $H$ in absolute value is at most $k!H^k$. Hence all reduced numerators and denominators have polynomial length; see \cite{Edmonds1967,Bareiss1968}. Containment of a parametrised affine space in an affine hyperplane is checked on a base point and a basis of directions; an affine hull is spanned by all directions and all differences of base points.
\end{proof}

\begin{lemma}[integer systems; Kannan--Bachem]\label{lem:intsys}
Given $A\in\Z^{k\times d}$ and $b\in\Z^k$, one can decide in polynomial time whether $At=b$ has an integer solution. If it has, one can compute in polynomial time a unimodular $V\in\mathrm{GL}_d(\Z)$, the rank $\kappa$ of $A$ and $w\in\Z^\kappa$ such that
\[
\{t\in\Z^d:At=b\}=\{V(w,y):y\in\Z^{d-\kappa}\},
\]
so that $t_0=V(w,0)$ and the last $d-\kappa$ columns of $V$, forming a matrix $V_0$, give $\{t:At=b\}=t_0+V_0\Z^{d-\kappa}$, and $V_0$ is a basis of the integer kernel of $A$. All output numbers have polynomial binary length.
\end{lemma}

\begin{proof}
Select by \cref{lem:ratlin} a maximal set of linearly independent rows $A'$, with right-hand side $b'$, after checking rational consistency; the other equations are rational combinations of the selected ones, also on the right-hand side, so the selected system has the same integer solutions. If $\kappa=0$, take $V=I_d$. Otherwise permute the columns so that $A'P=[C\ D]$ with $C$ invertible, and apply the algorithm of Kannan and Bachem \cite[Theorem~2 and Lemma~3]{KannanBachem1979}, which computes the Hermite normal form of a nonsingular square integer matrix together with a unimodular multiplier in polynomial time with polynomially bounded numbers, to
\[
\begin{pmatrix}C&D\\0&I_{d-\kappa}\end{pmatrix}.
\]
It gives a unimodular $U$ such that the product is lower triangular; its first $\kappa$ rows are $[H_0\ 0]$ with $H_0$ invertible. With $V=PU$ we get $A'V=[H_0\ 0]$, so under the bijection $t=Vz$ of $\Z^d$ the system says $H_0(z_1,\dots,z_\kappa)^{\mathsf T}=b'$ and leaves $z_{\kappa+1},\dots,z_d$ free. If $w=H_0^{-1}b'$ is integral, the solutions are $V(w,y)$; otherwise there is none. Polynomial bounds follow from \cite{KannanBachem1979} and \cref{lem:ratlin}.
\end{proof}

For other polynomial normal-form algorithms see \cite{ChouCollins1982,DomichKannanTrotter1987,Iliopoulos1989,StorjohannLabahn1996,MicciancioWarinschi2001,Cohen1993}; any of them can replace \cite{KannanBachem1979}.

\begin{lemma}[exact residue images]\label{lem:residueimage}
In the situation of \cref{lem:intsys}, for every $M\ge1$,
\[
q_M\{t\in\Z^d:At=b\}=\bigl\{\bar t\in(\Z/M)^d:(V^{-1}\bar t)_i\equiv w_i\pmod M\ \text{for}\ 1\le i\le\kappa\bigr\}.
\]
In particular, this image is described by at most $\rank A$ linear congruences.
\end{lemma}

\begin{proof}
If $t=V(w,y)$, then $V^{-1}t=(w,y)$. Conversely, if $\bar t$ satisfies the congruences, lift the last $d-\kappa$ coordinates of $V^{-1}\bar t$ to integers $y$; then $t=V(w,y)$ is a solution with $t\equiv\bar t$. The matrix $V^{-1}$ is integral because $\det V=\pm1$.
\end{proof}

\begin{example}\label{ex:x2y}
The image of an integer system modulo $M$ is in general not the set of solutions of the reduced system. If $x=2y$ and $x=0$, then $y=0$, so the residue of $y$ modulo $2$ is $0$, although the reduced equations $x\equiv2y$, $x\equiv0\pmod2$ do not restrict $y$. In the parametrisation $x=2t$, $y=t$, the equation $x=0$ becomes $2t=0$, whose integer solution set $\{0\}$ has image $\{0\}$ modulo $2$.
\end{example}

\begin{lemma}\label{lem:residueslice}
Let $Y=\{t\in\Z^d:At=b\}\ne\emptyset$ with rational affine hull $H$. For every residue $\bar r$ with $Y\cap(\bar r+M\Z^d)\ne\emptyset$, this slice is a full lattice in $H$. If $g_1,\dots,g_h$ are affine functions that do not vanish identically on $H$, the slice contains points where all $g_j$ are nonzero, and these points have affine hull $H$.
\end{lemma}

\begin{proof}
$Y=t_0+K$ with $K=\ker_\Q A\cap\Z^d$. If $t_1$ lies in the slice, the slice is $t_1+(K\cap M\Z^d)=t_1+MK$: if $Mv\in K$ with $v\in\Z^d$ then $Av=0$. A rational basis of $\ker_\Q A$ scaled to integers lies in $K$, so $MK$ spans $\ker_\Q A$. The rest is \cref{lem:hullsurvives}.
\end{proof}

\subsection{Boolean combinations of equations and congruences}

\begin{lemma}[conjunctions]\label{lem:conjunction}
A conjunction of affine equations, affine congruences and affine disequations with integer coefficients given in binary can be tested for integer satisfiability in polynomial time, and in the satisfiable case a solution of polynomial binary length can be computed in polynomial time.
\end{lemma}

\begin{proof}
Replace each congruence $\ell(x)\equiv a\pmod d$ by $\ell(x)-a=dy$ with a new integer variable $y$, and compute the integer solutions $u+B\Z^e$ of the resulting equality system by \cref{lem:intsys}, or reject. Substitute into each disequation; if one becomes the zero affine function of the parameters, reject. Otherwise \cref{thm:moment} with $m=1$, $\rho=0$ gives a solution, and its bit bound is polynomial.
\end{proof}

\begin{lemma}[Boolean-linear formulas]\label{lem:booleanlinear}
Satisfiability over $\Z$ of an arbitrary finite Boolean combination of affine equations and congruences is decidable: put the formula in disjunctive normal form, replace a negated congruence $\ell\not\equiv a\pmod d$ by the disjunction of the other $d-1$ residues, and test each conjunction by \cref{lem:conjunction}.
\end{lemma}

The procedure of \cref{lem:booleanlinear} is exponential in the formula, but in our applications it is applied only to formulas of bounded size determined by the template. Satisfiability of such formulas is a special case of Presburger arithmetic \cite{Presburger1991,Oppen1978}, but the direct procedure gives the explicit form we need.
\section{Consequences of \texorpdfstring{\propQ}{(Q)} for primitive-positive sets}\label{sec:Qpp}

Throughout this section $\M$ satisfies \propQ{} and contains all finite pins (\cref{lem:pins}). An \emph{integer pp set} is a pp-definable relation all of whose free variables are integer variables; its coordinates carry their sorts.

\subsection{Means, cosets and hyperplane covers}

\begin{lemma}[means]\label{lem:means}
Let $N\ge1$, let $p$ be a prime with $p\nmid N$, and let $f$ be a cyclic $p$-ary polymorphism of $\D_N$. On every integer sort, $f(u_0,\dots,u_{p-1})=p^{-1}\sum_iu_i$ in $\Z/N$.
\end{lemma}

\begin{proof}
Since $f$ preserves the reduced addition graph, its integer component is a homomorphism $(\Z/N)^p\to\Z/N$, so $f(u)=\sum_ia_iu_i$ with $a_i=f(e_i)$. Cyclicity gives $a_0=a_1=\dots=a_{p-1}$, and preservation of the pin $1$ gives $\sum_ia_i=1$. Hence $pa_0=1$.
\end{proof}

\begin{lemma}[cosets]\label{lem:coset}
For every integer pp set $S\subseteq\Z^d$ and every $N\ge1$, the image $q_N(S)$ is empty or a coset of a subgroup of $(\Z/N)^d$.
\end{lemma}

\begin{proof}
Let $q_N(S)\ne\emptyset$ and choose a prime $p>\max(3N,N^r\prod_j\abs{E_j})$, so that $\D_N$ has an idempotent cyclic $p$-ary polymorphism $f$ and $p\nmid N$. Choose $k_0,k_1\in\{0,\dots,N-1\}$ with $k_0\equiv k_1\equiv p$ and $k_2'\in\{0,\dots,N-1\}$ with $k_2'\equiv-p\pmod N$. Then $k_0+k_1+k_2'\le3(N-1)<p$ and $k_0+k_1+k_2'\equiv p$, so $k_2=p-k_0-k_1$ is a nonnegative integer $\equiv-p\pmod N$. For $a,b,c\in q_N(S)$, apply $f$ to $k_0$ copies of $a$, $k_1$ copies of $b$ and $k_2$ copies of $c$. By \cref{lem:means} the result is $p^{-1}(pa+pb-pc)=a+b-c$, so $q_N(S)$ is closed under $a+b-c$. Then $q_N(S)-a_0$ is a subgroup for any $a_0\in q_N(S)$.
\end{proof}

\begin{lemma}[hyperplane covers]\label{lem:hypercover}
Let $S\subseteq\Z^d$ be an integer pp set contained in $\bigcup_{j=1}^h\{x:\ell_j(x)=0\}$ for affine forms $\ell_1,\dots,\ell_h$ with integer coefficients, $h\ge1$. Then $S\subseteq\{\ell_j=0\}$ for some $j$.
\end{lemma}

\begin{proof}
Suppose not; then $S\ne\emptyset$ and there are $s_j\in S$ with $\ell_j(s_j)\ne0$. Choose a prime $q>h$ with $q>\abs{\ell_j(s_j)}$ for all $j$. By \cref{lem:coset}, $A=q_q(S)$ is a coset of an additive subgroup of $\F_q^d$, which is an $\F_q$-subspace, so $A$ is an affine subspace over $\F_q$. The reduced equation $\ell_j\equiv0$ fails at $q_q(s_j)\in A$, so $A_j=A\cap\{\ell_j\equiv0\}$ is a proper affine subspace of $A$ or empty, and $\abs{A_j}\le\abs A/q$. Reducing the cover modulo $q$ gives $\abs A\le\sum_j\abs{A_j}\le h\abs A/q<\abs A$, a contradiction.
\end{proof}

The counting argument is the simplest instance of the theory of hyperplane covers of finite affine spaces \cite{Jamison1977,BrouwerSchrijver1978,AlonFuredi1993}. For example, the set $\{0,1\}\subseteq\Z$ is covered by the hyperplanes $x=0$ and $x=1$ but contained in neither, so it is not pp-definable in any template satisfying \propQ.

\subsection{Direction lattices}

We say that $S\subseteq\Z^d$ has a \emph{period-$m$ description} if $S=\{x\in\Z^d:\psi(x)\}$ for a Boolean combination $\psi$ of affine equations and congruences whose moduli divide $m$. For nonempty $S$ we write $\aff_\Q S$ for its rational affine hull and $V(S)=\aff_\Q S-\aff_\Q S$ for its direction space.

\begin{lemma}[direction extraction]\label{lem:directions}
Let $S\subseteq\Z^d$ be a nonempty integer pp set with a period-$m$ description, and let $A=\aff_\Q S$, $V=V(S)$, $\Lambda=V\cap\Z^d$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item There is a residue class $r+m\Z^d$ and affine forms $h_1,\dots,h_e$, none vanishing identically on $A$, such that $S$ contains every point of $A\cap(r+m\Z^d)$ at which all $h_t$ are nonzero, and $A\cap(r+m\Z^d)$ is a full lattice $a+m\Lambda$ in $A$.
\item $m\Lambda\subseteq S-S\subseteq\Lambda$, and the relation
\[
\Lambda(w)\iff\exists u,v\,\Bigl(S(u)\wedge S(v)\wedge\bigwedge_{j=1}^d u_j-v_j=mw_j\Bigr)
\]
is a pp definition of $\Lambda$, with each $w_j$ of the sort of coordinate $j$.
\item If all elements of $S$ lie in one residue class modulo $m$, then $S-S=m\Lambda$, and (i) holds for that class.
\end{enumerate}
\end{lemma}

\begin{proof}
Clearing denominators in rational equations of $A$ (\cref{lem:separate} applied to the coordinate functionals of a complement) gives integer affine forms defining $A$; conjoin them to $\psi$, which does not change $S$. Split $\Z^d$ into the residue classes modulo $m$; on each class all congruences of $\psi$ have constant truth values, and after replacing them by these values and expanding the rest into disjunctive normal form, $S$ is the union of finitely many nonempty \emph{cells}
\[
C=\bigl(E\cap(r+m\Z^d)\bigr)\setminus\bigcup_t\{h_t=0\},
\]
each with a rational affine space $E\subseteq A$ defined by the positive equations of the disjunct, a residue class $r$ and the disequations $h_t\ne0$ of the disjunct. If every $E$ occurring were properly contained in $A$, \cref{lem:separate} would cover $S$ by finitely many hyperplanes $\{g=0\}$ with $g$ not vanishing identically on $A$, and \cref{lem:hypercover} would put $S$, hence $A$, into one of them, which is absurd. So some nonempty cell has $E=A$. Choose $a$ in it. Then $A\cap(r+m\Z^d)=a+(V\cap m\Z^d)=a+m\Lambda$, a full lattice in $A$, since $V$ is spanned by integer vectors. Every $h_t$ is nonzero at $a$, so it does not vanish identically on $A$. This proves (i).

For (ii), $S-S\subseteq\Lambda$ because $S\subseteq A\cap\Z^d$. Given $\lambda\in m\Lambda$, the forms $h_t(x)$ and $h_t(x+\lambda)$ do not vanish identically on $A$ (translation by $\lambda$ maps $A$ onto itself), so by \cref{lem:polyavoid} some $x\in a+m\Lambda$ makes all of them nonzero; then $x$ and $x+\lambda$ lie in the full-hull cell, hence in $S$. Thus $m\Lambda\subseteq S-S$. In the displayed formula, witnesses exist if and only if $mw\in S-S$; this holds for $w\in\Lambda$ by the first inclusion, and implies $mw\in V$, hence $w\in\Lambda$, by the second. The equations $u_j-v_j=mw_j$ are within one sort and pp-definable by \cref{lem:samesort}.

For (iii), if $S\subseteq r+m\Z^d$ then $S-S\subseteq\Lambda\cap m\Z^d=m\Lambda$, and the full-hull cell lies in that class.
\end{proof}

The proof uses the residue splitting only to establish existence; no algorithm enumerates residue classes. It uses about $m$ only that the moduli of the description divide $m$, so it applies verbatim with $m$ replaced by any $M\ge1$ and a description whose moduli divide $M$.

\begin{remark}[periods]\label{rem:periods}
The hypothesis of a period-$m$ description cannot be dropped silently. In every template the pp formula $\exists y\,(x=y+y+y)$ defines $3\Z$, while the period of the presentation may be $2$. Every pp-definable set has a description with \emph{some} period, by quantifier elimination for $(\Z;+,1)$ (\cref{rem:qe}), but the period may grow with the formula and is not controlled by $m$. For this reason, each set to which we apply \cref{lem:directions} with the modulus $m$ comes with an explicit period-$m$ description: the sets $S$ in the proof of \cref{thm:necessity} and the supported sets of \cref{lem:Sapp}.
\end{remark}

\subsection{Splitting across blocks}

\begin{lemma}[block splitting]\label{lem:splitting}
Let $V\subseteq\Q^d$ be a linear space, with coordinates carrying integer sorts. If $V\cap\Z^d$ is pp-definable, then $V$ is a product over $\Pi_*$: $V=\bigoplus_{B\in\Pi_*}V_B$ with $V_B$ supported on the coordinates of block $B$.
\end{lemma}

\begin{proof}
Write $\Q^d=\bigoplus_BQ_B$ for the decomposition into block coordinate spaces, put $P_B=V\cap Q_B$, choose complements $Q_B=P_B\oplus U_B$, and put $P=\bigoplus_BP_B$ and $U=\bigoplus_BU_B$. Then $V=P\oplus V'$ with $V'=V\cap U$, and no nonzero vector of $V'$ is supported on a single block, since $V'\cap Q_B\subseteq P_B\cap U_B=0$.

Suppose $V'\ne0$. Choose a nonzero vector of $V'$ whose set $J$ of blocks in its support is minimal, and scale it to an integer vector $a$; then $\abs J\ge2$. Let $W=V\cap\bigoplus_{B\in J}\Q a_B$, where $a_B$ is the block component of $a$. Since $\bigoplus_{B\in J}\Q a_B\subseteq U$, $W\subseteq V'$. If $w=\sum_{B\in J}t_Ba_B\in W$ and the $t_B$ are not all equal, then for any $B_0\in J$ the vector $w-t_{B_0}a$ is a nonzero vector of $V'$ supported on $J\setminus\{B_0\}$, contradicting minimality. So $W=\Q a$.

For each $B\in J$ fix a sort $Z_{s(B)}$ in $B$ and a variable $\tau_B$ of that sort, and let
\[
D\bigl((\tau_B)_{B\in J}\bigr)\iff\exists y\,\Bigl(y\in V\cap\Z^d\ \wedge\ \bigwedge_{B\in J}\ \bigwedge_{j\in B}y_j=a_j\tau_B\ \wedge\ \bigwedge_{j\notin\bigcup J}y_j=0\Bigr).
\]
Each conjunct uses variables of one block, so $D$ is pp-definable by \cref{lem:block}. A witness $y$ lies in $W=\Q a$, say $y=\sigma a$; since every $a_B\ne0$, all $\tau_B=\sigma$. Conversely, if all $\tau_B=k\in\Z$ then $y=ka$ is a witness. Hence $D$ is the diagonal relation. Projecting $D$ onto two blocks $B\ne B'$ in $J$ gives a pp definition of $E_{s(B)s(B')}$, contradicting $B\ne B'$. Thus $V'=0$ and $V=P$.
\end{proof}

The subtraction of the within-block directions $P$ is essential: $V$ itself may contain many vectors supported on single blocks even when it imposes a mixed constraint, and the minimal-support argument must be run in the complement.

\begin{example}\label{ex:splitting}
Let $x_1,x_2$ have sorts in a block $B_1$ and $y$ a sort in a different block $B_2$, and let $V$ be spanned by $(1,-1,0)$ and $(1,0,1)$ in the coordinates $(x_1,x_2,y)$. A nonzero vector of $V$ with minimal support is $(1,-1,0)$, supported on the single block $B_1$, so minimal support in $V$ itself gives nothing. Here $P=P_{B_1}=\Q(1,-1,0)$, and with the complement $U=\Q(1,0,0)\oplus\Q(0,0,1)$ we get $V'=V\cap U=\Q(1,0,1)$. For $a=(1,0,1)$ the formula $D$ of the proof reads $\exists y'\in V\cap\Z^3\,(y'_1=\tau_1\wedge y'_2=0\wedge y'_3=\tau_2)$. A vector $(\tau_1,0,\tau_2)=\alpha(1,-1,0)+\beta(1,0,1)$ has $\alpha=0$ and $\tau_1=\tau_2=\beta$, so $D$ is the diagonal. Thus, if $V\cap\Z^3$ were pp-definable, the identity between the sorts of $x_1$ and $y$ would be pp-definable as well, contrary to $B_1\ne B_2$.
\end{example}

\begin{corollary}[product hulls]\label{cor:producthull}
Let $S\subseteq\Z^d$ be a nonempty integer pp set with a period-$m$ description. Then $\aff_\Q S$ is a product over $\Pi_*$.
\end{corollary}

\begin{proof}
By \cref{lem:directions}(ii), $V(S)\cap\Z^d$ is pp-definable, so \cref{lem:splitting} splits $V(S)$, and $\aff_\Q S=a+V(S)=\prod_B(a_B+V(S)_B)$ for any $a\in S$.
\end{proof}

\subsection{A circulant lemma}

\begin{lemma}[prime circulants]\label{lem:circulant}
Let $p$ be a prime, $\gamma_0,\dots,\gamma_{p-1}\in\Z$ with $\sum_i\gamma_i=1$, and $a_0,\dots,a_{p-1}\in\Z$ with
\[
\sum_{i=0}^{p-1}\gamma_ia_{i+j}=0\qquad(0\le j<p),
\]
indices modulo $p$. Then all $a_i=0$.
\end{lemma}

\begin{proof}
Let $P$ be the cyclic permutation matrix with $(Pa)_j=a_{j+1}$ and $G(t)=\sum_i\gamma_it^i$; the hypothesis says $G(P)a=0$. Since $G(1)=1$, $G(t)=1+(t-1)H(t)$ with $H\in\Z[t]$. Modulo $p$, $(P-I)^p\equiv P^p-I=0$, because the binomial coefficients $\binom pk$, $0<k<p$, are divisible by $p$. So $K=(P-I)H(P)$ is nilpotent modulo $p$, and $G(P)=I+K$ is invertible modulo $p$ with inverse $\sum_{k<p}(-K)^k$. Hence $a\equiv0\pmod p$. Writing $a=pa'$ we have $G(P)a'=0$, and by induction every $a_i$ is divisible by every power of $p$, so $a=0$.
\end{proof}

\begin{remark}\label{rem:circulant}
The same proof works for prime powers $n=p^k$, since $(P-I)^{p^k}\equiv P^{p^k}-I\pmod p$. For every $n>1$ that is not a prime power the lemma fails: the cyclotomic polynomial $\Phi_n$ satisfies $\Phi_n(1)=1$ and $\Phi_n(P)$ is singular, since $P$ has a primitive $n$-th root of unity as an eigenvalue. For $n=6$ the coefficient vector $(1,-1,1,0,0,0)$ of $\Phi_6$ has sum $1$ and a singular circulant; our computations (\cref{sec:computations}) confirm this for $n=6,10,12$ and confirm nonsingularity for random coefficient vectors at $n=2,3,4,5,7,8,9,11,13$. Only primes are needed below.
\end{remark}
\section{Block-generic certificates}\label{sec:necessity}

\subsection{Existence under \texorpdfstring{\propQ}{(Q)}}

\begin{theorem}[block-generic operations]\label{thm:necessity}
Assume \propQ{} and $r\ge1$. Let $p$ be a prime with $p\nmid m$ and let $f$ be an idempotent cyclic $p$-ary polymorphism of $\D_m$, with finite components $c$. Then $(\Pi_*,p,c)$ is a block-generic certificate. Moreover, any finite collection of instances of the certificate condition can be satisfied by one common permitted $\gamma$.
\end{theorem}

\begin{proof}
Fix a basic relation $R$ and tuples $(x^i,\eta^i)\in R$, $i\in\Z/p$. For a block $B$ let $x^i_B$ be the subtuple of coordinates of $x^i$ whose sorts lie in $B$, and put
\[
H_B=\aff_\Q\{x^0_B,\dots,x^{p-1}_B\},\quad H=\prod_{B\in\Pi_*}H_B,\quad
\eta^*=c(\eta^0,\dots,\eta^{p-1}),\quad r^*=p^{-1}\sum_iq_m(x^i).
\]
Each $H_B$ is the zero set of integer affine forms in the coordinates of $B$, hence pp-definable by \cref{lem:block}. Consider
\[
S=\{x\in H\cap\Z^{k_R}:(x,\eta^*)\in R,\ x\equiv r^*\pmod m\}.
\]
It is an integer pp set: the finite values $\eta^*$ are pinned, and the equations of $H$ and the congruences are within blocks, respectively within sorts. It has a period-$m$ description, consisting of the equations of $H$, the coordinate congruences and $\varphi_{R,\eta^*}$, and all its elements are congruent to $r^*$.

\emph{$S$ is nonempty and contains a special family of points.} For each block $B$ introduce integer variables $\gamma^B_0,\dots,\gamma^B_{p-1}$ of one sort of $B$, subject to $\sum_i\gamma^B_i=1$, and for each $j\in\Z/p$ an integer tuple $Y_j$ and a finite tuple $\theta_j$, subject to
\[
Y_{j,B}=\sum_{i}\gamma^B_ix^{i+j}_B\quad(B\in\Pi_*),\qquad R(Y_j,\theta_j).
\]
The equations are linear in the variables $\gamma^B_i$ with fixed integer coefficients, and each lies within a block; so the set $\cP$ of all $(\gamma,(Y_j,\theta_j)_j)$ satisfying these conditions is pp-definable. For $h\in\Z/p$ the tuple with $\gamma^B=e_h$ in every block, $Y_j=x^{h+j}$ and $\theta_j=\eta^{h+j}$ lies in $\cP$. Apply $f$ to the images of these $p$ tuples in $q_m(\cP)$. The result lies in $q_m(\cP)$ and therefore has a lift $(\gamma,(Y_j,\theta_j)_j)\in\cP$. By \cref{lem:means}, $\gamma^B_i\equiv p^{-1}\pmod m$ and $q_m(Y_j)=p^{-1}\sum_hq_m(x^{h+j})=r^*$. By cyclicity of $c$, $\theta_j=c(\eta^{j},\eta^{1+j},\dots,\eta^{p-1+j})=\eta^*$. Since $\sum_i\gamma^B_i=1$, $Y_{j,B}\in H_B$. Hence $Y_0,\dots,Y_{p-1}\in S$.

\emph{The affine hull of $S$ is $H$.} Let $A=\aff_\Q S$. By \cref{cor:producthull}, $A=\prod_BA_B$, and $A_B\subseteq H_B$. Let $\ell$ be an integer affine form in the coordinates of block $B$ vanishing on $A_B$. Since $Y_{j,B}\in A_B$ and $\sum_i\gamma^B_i=1$,
\[
0=\ell(Y_{j,B})=\sum_i\gamma^B_i\,\ell(x^{i+j}_B)\qquad(j\in\Z/p).
\]
By \cref{lem:circulant}, $\ell(x^i_B)=0$ for all $i$. Applying this to a defining family of $A_B$ gives $x^i_B\in A_B$, so $H_B\subseteq A_B$. Thus $A=H$.

\emph{Generic preservation.} By \cref{lem:directions}(iii) and (i), there are integer affine forms $h_1,\dots,h_e$, none vanishing identically on $H$, such that every point of $H\cap(r^*+m\Z^{k_R})$ at which all $h_t$ are nonzero lies in $S$. The affine map $\Phi\colon W_{\Pi_*,p}\to H$, $\Phi(\gamma)_B=\sum_i\gamma^B_ix^i_B$, is surjective, because each block factor $H_B$ is the set of affine combinations of the $x^i_B$ and the coefficient vectors of different blocks are independent. Hence each $h_t\circ\Phi$ is an affine function on $W_{\Pi_*,p}$ that is not identically zero, and its zero set is a proper hyperplane. For permitted $\gamma$, $\Phi(\gamma)$ is integral and congruent to $r^*$. Outside the finitely many hyperplanes $\{h_t\circ\Phi=0\}$ we get $\Phi(\gamma)\in S$, that is $(z(\gamma),\eta^*)\in R$. For finitely many instances, collect all exceptional hyperplanes and use \cref{lem:coeffs,lem:polyavoid}.
\end{proof}

\begin{corollary}\label{cor:anyprime}
Assume \propQ{} and $r\ge1$. For every prime $p>m^r\prod_j\abs{E_j}$ there is a block-generic certificate $(\Pi_*,p,c_p)$.
\end{corollary}

\begin{proof}
Apply \cref{thm:BK,lem:product} to an idempotent Taylor polymorphism of $\D_m$: the product algebra $(\Z/m)^r\times\prod_jE_j$ has a cyclic term of arity $p$, which is an idempotent cyclic polymorphism of $\D_m$. Since $p>m$, $p\nmid m$. Apply \cref{thm:necessity}.
\end{proof}

\subsection{Extension to pp-definable relations}

\begin{lemma}[pp extension]\label{lem:ppextension}
Let $(\Pi,p,c)$ be a block-generic certificate. For every pp-definable relation $S$ (with finite pins) and all tuples $(x^0,\eta^0),\dots,(x^{p-1},\eta^{p-1})\in S$, the tuple $(z(\gamma),c(\eta^0,\dots,\eta^{p-1}))$ lies in $S$ for generic $\gamma\in\Gamma_{\Pi,p,m}$. Moreover, for every $M$ divisible by $m$ and coprime to $p$, there is such a $\gamma$ in $\Gamma_{\Pi,p,M}$.
\end{lemma}

\begin{proof}
Fix a pp definition $\exists y\,\bigwedge_\alpha\alpha$ of $S$ and, for each input tuple, a satisfying assignment of all its variables. Combine the assignments variable by variable: integer variables of a sort in block $B$ with $\gamma^B$, finite variables with $c$. Every occurrence of a variable receives the same value. For each basic atom, the certificate gives finitely many proper exceptional hyperplanes of $W_{\Pi,p}$; hyperplanes defined on the coefficients of the blocks occurring in the atom pull back to proper hyperplanes of $W_{\Pi,p}$ under the coordinate projection. Typed equality atoms hold since both sides are combined alike, integer pins since $\sum_i\gamma^B_i=1$, finite pins since $c$ is idempotent, and addition atoms since the combination is linear. Outside the union of the exceptional hyperplanes all atoms hold, so the combined free tuple lies in $S$. For the last statement, $\Gamma_{\Pi,p,M}$ is a full lattice in $W_{\Pi,p}$ (\cref{lem:coeffs}), and \cref{lem:polyavoid} applies.
\end{proof}

\subsection{The generic truth formula}

Let $(\Pi,n,c)$ be a candidate: a partition, an arity $n\ge2$ coprime to $m$, and operations $c$ on the finite sorts. Fix a basic relation $R$, finite inputs $\eta^0,\dots,\eta^{n-1}$ and $\eta^*=c(\eta^0,\dots,\eta^{n-1})$. Write each affine form occurring in $\varphi_{R,\eta^*}$ as $\ell(z)=a_0+\sum_{B\in\Pi}L_B(z_B)$ with linear parts $L_B$. Let $\Gen_{\Pi,n}(\varphi_{R,\eta^*})(x^0,\dots,x^{n-1})$ be the formula obtained from $\varphi_{R,\eta^*}$ by replacing
\begin{itemize}[leftmargin=2em]
\item every equation $\ell(z)=0$ by
\begin{equation}\label{eq:zerotest}
\ell(x^0)=0\ \wedge\ \bigwedge_{B\in\Pi}\ \bigwedge_{i=1}^{n-1}L_B(x^i_B)=L_B(x^0_B),
\end{equation}
\item every congruence $\ell(z)\equiv0\pmod d$ by $\sum_{i=0}^{n-1}\ell(x^i)\equiv0\pmod d$,
\end{itemize}
keeping all Boolean connectives.

\begin{lemma}[exact generic truth]\label{lem:generictruth}
For fixed integer tuples $x^0,\dots,x^{n-1}$, the following are equivalent: \textup{(a)} $(z(\gamma),\eta^*)\in R$ for generic $\gamma\in\Gamma_{\Pi,n,m}$; \textup{(b)} $\Gen_{\Pi,n}(\varphi_{R,\eta^*})(x^0,\dots,x^{n-1})$ is true. If \textup{(b)} fails, then $(z(\gamma),\eta^*)\notin R$ for generic $\gamma$.
\end{lemma}

\begin{proof}
Eliminating $\gamma^B_0=1-\sum_{i\ge1}\gamma^B_i$,
\[
\ell(z(\gamma))=\ell(x^0)+\sum_{B\in\Pi}\sum_{i=1}^{n-1}\gamma^B_i\bigl(L_B(x^i_B)-L_B(x^0_B)\bigr),
\]
an affine function of independent variables, which is identically zero if and only if \eqref{eq:zerotest} holds; otherwise its zero set is a proper hyperplane of $W_{\Pi,n}$. For a congruence with $d\mid m$, every permitted coefficient is $\equiv n^{-1}\pmod d$, so $\ell(z(\gamma))\equiv a_0+n^{-1}\sum_{B,i}L_B(x^i_B)\equiv n^{-1}\sum_i\ell(x^i)\pmod d$, and $n^{-1}$ is a unit modulo $d$. Hence, outside finitely many proper hyperplanes, every atom of $\varphi_{R,\eta^*}$ at $z(\gamma)$ has the truth value of its replacement, and $\varphi_{R,\eta^*}(z(\gamma))$ has the truth value of $\Gen$. If $\Gen$ is true, (a) holds. If $\Gen$ is false, $(z(\gamma),\eta^*)\notin R$ generically; and (a) cannot hold as well, since then the permitted lattice would be covered by two finite families of proper hyperplanes, contradicting \cref{lem:coeffs,lem:polyavoid}.
\end{proof}

\begin{corollary}\label{cor:certtest}
A candidate $(\Pi,n,c)$ with $c$ idempotent and cyclic is a block-generic certificate if and only if, for every basic relation $R$ and all finite inputs $\eta^0,\dots,\eta^{n-1}$, the sentence
\begin{equation}\label{eq:certsentence}
\forall x^0\cdots\forall x^{n-1}\Bigl(\bigwedge_{i=0}^{n-1}\varphi_{R,\eta^i}(x^i)\ \longrightarrow\ \Gen_{\Pi,n}(\varphi_{R,\eta^*})(x^0,\dots,x^{n-1})\Bigr)
\end{equation}
holds in $\Z$. Each of these finitely many sentences is decidable by \cref{lem:booleanlinear} applied to its negation.
\end{corollary}

\subsection{Recovering the blocks}

\begin{lemma}\label{lem:blockrecovery}
If $(\Pi,p,c)$ is a block-generic certificate, then every block of $\Pi_*$ is contained in a block of $\Pi$.
\end{lemma}

\begin{proof}
Suppose $E_{ss'}$ is pp-definable but $Z_s\in B$, $Z_{s'}\in B'$ with $B\ne B'$ in $\Pi$. Apply \cref{lem:ppextension} to $E_{ss'}$ with inputs $(1,1),(0,0),\dots,(0,0)$. The combined pair is $(\gamma^B_0,\gamma^{B'}_0)$, and it must lie in $E_{ss'}$ generically. But $\gamma^B_0-\gamma^{B'}_0$ is an affine function on $W_{\Pi,p}$ that takes the value $1$ at the point where $\gamma^B=e_0$ and $\gamma^{B'}=e_1$, so its zero set is a proper hyperplane, and \cref{lem:coeffs,lem:polyavoid} give a permitted $\gamma$ outside it and outside the exceptional hyperplanes, a contradiction.
\end{proof}
\section{Amplification and the decidable criterion}\label{sec:criterion}

In this section $r\ge1$ and $(\Pi,p,c)$ is a block-generic certificate; in particular $p\nmid m$ and $m\ge2$. Put $K=m^r\prod_{j=1}^t\abs{E_j}$.

\subsection{Terms with independent node coefficients}

A term $\tau$ in one $p$-ary operation symbol is a finite rooted tree whose leaves are labelled by variables $X_0,\dots,X_{q-1}$ and whose internal nodes have $p$ ordered children; repeated subterms are distinct nodes. Given tuples $(x^k,\eta^k)$ assigned to the variables $X_k$, we evaluate $\tau$ as follows: finite coordinates are combined at every node by $c$; integer coordinates of sorts in block $B$ are combined at node $\nu$ by a coefficient vector $\gamma^{\nu,B}$ with sum $1$. Fix $a\in\Z$ with $pa\equiv1\pmod m$ and parametrise
\begin{equation}\label{eq:nodeparam}
\gamma^{\nu,B}_i=a+m\,u^{\nu,B}_i\quad(1\le i<p),\qquad \gamma^{\nu,B}_0=1-\sum_{i=1}^{p-1}\gamma^{\nu,B}_i,
\end{equation}
with independent \emph{node parameters} $u^{\nu,B}_i$. Integer values of the parameters give exactly the permitted vectors $\Gamma_{\Pi,p,m}$ at each node (\cref{lem:coeffs}), and rational values give all of $W_{\Pi,p}$. The finite output at the root is determined by $\tau$; the integer output is a polynomial map of the node parameters.

\begin{lemma}[node parameters]\label{lem:termtree}
Let $R$ be a basic relation, $\tau$ a term and $(x^k,\eta^k)\in R$ tuples assigned to its variables. For every nonzero polynomial $Q$ in the node parameters there are integer node parameters such that the output of every internal node lies in $R$ and $Q\ne0$.
\end{lemma}

\begin{proof}
Order the internal nodes $\nu_1,\nu_2,\dots$ so that every node comes after its internal children. We show by induction on $j$: for every nonzero polynomial $Q$ in the parameters of $\nu_1,\dots,\nu_j$, there are integer values of these parameters such that the outputs of $\nu_1,\dots,\nu_j$ lie in $R$ and $Q\ne0$. For $j=0$, $Q$ is a nonzero constant. For the induction step, view $Q$ as a polynomial in the parameters of $\nu_j$ whose coefficients are polynomials in the earlier parameters, and choose a nonzero coefficient $Q'$. By induction choose earlier parameters such that the outputs of $\nu_1,\dots,\nu_{j-1}$ lie in $R$ and $Q'\ne0$; then $Q$ specialises to a nonzero polynomial $Q''$ in the parameters of $\nu_j$. The children of $\nu_j$ are now tuples of $R$, so the certificate gives finitely many proper hyperplanes of $W_{\Pi,p}$ outside which the output of $\nu_j$ lies in $R$; under \eqref{eq:nodeparam} their defining affine functions become nonzero polynomials. By \cref{lem:polyavoid} choose integer parameters of $\nu_j$ at which these polynomials and $Q''$ are nonzero.
\end{proof}

The induction cannot be replaced by a single global choice, since the exceptional hyperplanes at a node depend on the values of its children.

\begin{lemma}[root hull]\label{lem:roothull}
Suppose every variable $X_0,\dots,X_{q-1}$ occurs in $\tau$, and let $x^0,\dots,x^{q-1}$ be integer tuples. The rational affine hull of the root outputs, over all rational values of the node parameters, is
\[
H=\prod_{B\in\Pi}\aff_\Q\{x^0_B,\dots,x^{q-1}_B\}.
\]
Hence an affine function that does not vanish identically on $H$ pulls back to a nonzero polynomial in the node parameters.
\end{lemma}

\begin{proof}
In each block, a nested combination is an affine combination of the leaves with coefficient sum $1$, so all root outputs lie in $H$. For any choice of indices $(i_B)_{B\in\Pi}$, choose in each block an occurrence of $X_{i_B}$ and give coefficient $1$ to the child on the path from this occurrence to the root and $0$ to the other children at every node of the path; the root output then has block components $x^{i_B}_B$. These grid points have affine hull $H$: the differences from $(x^0_B)_B$ obtained by changing one block span the direction space of $H$. If an affine function vanished on all root outputs, it would vanish on $H$.
\end{proof}

\begin{lemma}[generic dichotomy]\label{lem:dichotomy}
Let $R$ be a basic relation, $\eta$ a finite tuple, $H$ a rational affine space and $U=H\cap(r_0+m\Z^{k_R})\ne\emptyset$. Then exactly one of the following holds: \textup{(1)} all points of $U$ outside finitely many proper affine hyperplanes of $H$ lie in $R(\cdot,\eta)$; \textup{(2)} $R(\cdot,\eta)\cap U$ is contained in finitely many proper affine hyperplanes of $H$.
\end{lemma}

\begin{proof}
On $U$ every congruence of $\varphi_{R,\eta}$ is constant. An equation $\ell=0$ either holds identically on $H$, or holds on a proper hyperplane of $H$, or nowhere on $H$. Removing the hyperplanes of the second kind, $\varphi_{R,\eta}$ is constant on the rest of $U$, which gives (1) or (2). Both cannot hold since $U$ is a full lattice in $H$ (it is $a+(V\cap m\Z^{k_R})$ for $a\in U$ and the direction space $V$ of $H$), and \cref{lem:polyavoid} applies.
\end{proof}

\subsection{Amplification}

\begin{theorem}[amplification]\label{thm:amplification}
If $(\Pi,p,c)$ is a block-generic certificate, then for every prime $q>K$ there is an idempotent cyclic $q$-ary operation $c_q$ on the finite sorts such that $(\Pi,q,c_q)$ is a block-generic certificate.
\end{theorem}

\begin{proof}
Let $A=(\Z/m)^r\times E_1\times\dots\times E_t$, with the $p$-ary operation $\mathbf t$ acting by $p^{-1}\sum_ix_i$ on each factor $\Z/m$ and by $c$ on each $E_j$. It is idempotent and cyclic, hence Taylor (\cref{lem:cyclicTaylor}). By \cref{thm:BK} there is a cyclic term $\tau_q$ of arity $q$ for every prime $q>\abs A=K$; by \cref{lem:product} its components are cyclic and idempotent on every factor. Let $c_q$ be its components on the finite sorts.

On each factor $\Z/m$, $\tau_q$ acts by a linear form with coefficient sum $1$ (by induction on the term), and by cyclicity all its coefficients are equal, hence equal to $q^{-1}$ (note $q>K\ge m$). Since $m\ge2$, $q^{-1}\ne0$ in $\Z/m$, so every variable $X_0,\dots,X_{q-1}$ occurs in $\tau_q$.

Fix a basic relation $R$ and $(x^i,\eta^i)\in R$, $i<q$. Evaluate $\tau_q$ with independent node coefficients. The finite root output is $\eta^*=c_q(\eta^0,\dots,\eta^{q-1})$; the integer root output, for integer node parameters, lies in $H=\prod_B\aff_\Q\{x^i_B\}$ and is congruent to $r_0=q^{-1}\sum_iq_m(x^i)$, because modulo $m$ every node computes the $p$-mean and the whole tree computes the $\Z/m$-component of $\tau_q$. So $U=H\cap(r_0+m\Z^{k_R})\ne\emptyset$.

Suppose alternative (2) of \cref{lem:dichotomy} held for $R(\cdot,\eta^*)$ and $U$, with covering hyperplanes $\{g_k=0\}$. By \cref{lem:roothull} the pullbacks of the $g_k$ are nonzero polynomials; let $Q$ be their product. \Cref{lem:termtree} gives integer node parameters at which all internal outputs, in particular the root output, lie in $R$, and $Q\ne0$. The root output lies in $R(\cdot,\eta^*)\cap U$ but outside all covering hyperplanes, a contradiction. So alternative (1) holds. The direct map $\gamma\mapsto(\sum_i\gamma^B_ix^i_B)_B$ maps $W_{\Pi,q}$ onto $H$, so the exceptional hyperplanes of (1) pull back to proper hyperplanes of $W_{\Pi,q}$, and permitted $\gamma\in\Gamma_{\Pi,q,m}$ give points of $U$. Hence $(z(\gamma),\eta^*)\in R$ for generic $\gamma$. The table $c_q$ comes from the fixed term $\tau_q$ and does not depend on $R$ or the inputs.
\end{proof}

\subsection{From one certificate to all moduli}

\begin{theorem}[sufficiency]\label{thm:allN}
Let $(\Pi,p,c)$ be a block-generic certificate.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item For every $N\ge1$ coprime to $p$, the operation $f_N$ acting by $p^{-1}\sum_iu_i$ on each sort $\Z/N$ and by $c$ on the finite sorts is an idempotent cyclic polymorphism of $\D_N$.
\item $\M$ satisfies \propQ.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $f_N$ is idempotent and cyclic. Let $S$ be pp-definable (pins may be added by \cref{lem:pins}) and take $p$ tuples of $q_N(S)$ with lifts $(x^i,\eta^i)\in S$. With $M=\lcm(m,N)$, which is coprime to $p$, \cref{lem:ppextension} gives $\gamma\in\Gamma_{\Pi,p,M}$ with $(z(\gamma),c(\eta^0,\dots,\eta^{p-1}))\in S$. Modulo $N$ every coefficient is $p^{-1}$, so this tuple lifts the result of applying $f_N$ to the given tuples. Thus $f_N$ preserves $q_N(S)$.

(ii) Let $N\ge1$. By \cref{thm:amplification} choose a prime $q>\max(K,N)$ and a certificate $(\Pi,q,c_q)$. By (i) applied to it, $\D_N$ has an idempotent cyclic polymorphism, which is Taylor by \cref{lem:cyclicTaylor}.
\end{proof}

\subsection{The criterion}

\begin{theorem}[decidable criterion]\label{thm:criterion}
Let $r\ge1$ and let $p_0$ be the least prime greater than $K$. Then \propQ{} holds if and only if some partition $\Pi$ of the integer sorts and some idempotent cyclic $p_0$-ary operations $c$ on the finite sorts form a block-generic certificate. In that case $(\Pi_*,q,c_q)$ is a certificate for every prime $q>K$ and suitable $c_q$. \propQ{} is decidable from the fibre presentation.
\end{theorem}

\begin{proof}
If \propQ{} holds, \cref{cor:anyprime} gives a certificate $(\Pi_*,q,c_q)$ for every prime $q>K$, in particular for $q=p_0$. Conversely, a certificate gives \propQ{} by \cref{thm:allN}. For decidability, enumerate the finitely many partitions $\Pi$ and the finitely many idempotent cyclic $p_0$-ary tables on the finite sorts, and decide each candidate by \cref{cor:certtest}: the sentences \eqref{eq:certsentence} are finitely many, because the finite inputs range over finite sets, and each is decidable.
\end{proof}

\begin{theorem}[finest partition]\label{thm:finest}
If \propQ{} holds, then $\Pi_*$ admits a certificate at arity $p_0$, and every partition admitting a certificate is coarser than $\Pi_*$. Hence $\Pi_*$ is the unique partition with the largest number of blocks that admits a certificate at arity $p_0$, and it is computable.
\end{theorem}

\begin{proof}
The first statement is \cref{cor:anyprime}, the second \cref{lem:blockrecovery}. A strictly coarser partition has fewer blocks. The search of \cref{thm:criterion} finds all passing partitions.
\end{proof}

This computation of $\Pi_*$ never has to show that a relation is \emph{not} pp-definable.

\subsection{Templates without integer sorts}

\begin{proposition}\label{prop:finiteonly}
If $r=0$, let $p_0$ be the least prime greater than $\prod_j\abs{E_j}$. Then \propQ{} holds if and only if some idempotent cyclic $p_0$-ary operation on the finite sorts preserves all basic relations; this is decidable, and then $\CSP(\M)\in\PT$.
\end{proposition}

\begin{proof}
All $\D_N$ coincide with the structure of all pp-definable relations of $\M$, whose polymorphisms are those of $\M$. If $\M$ has an idempotent Taylor polymorphism, \cref{thm:BK,lem:product} give an idempotent cyclic one of arity $p_0$; the converse is \cref{lem:cyclicTaylor}. Tractability follows from \cref{lem:cylinder}.
\end{proof}
\section{A polynomial-time algorithm under \texorpdfstring{\propQ}{(Q)}}\label{sec:algorithm}

Throughout this section $\M$ satisfies \propQ, $r\ge1$, and all finite pins are present (\cref{lem:pins}). The case $r=0$ is \cref{prop:finiteonly}. We fix once and for all
\begin{itemize}[leftmargin=2em]
\item the block partition $\Pi_*$ (computable by \cref{thm:finest});
\item the least prime $p_0>K=m^r\prod_j\abs{E_j}$ and an idempotent cyclic $p_0$-ary polymorphism $f$ of $\D_m$; by \cref{lem:means} it acts on every integer sort of $\D_m$ by the $p_0$-mean $\bar u\mapsto p_0^{-1}\sum_i\bar u_i$, and we write $c$ for its finite components. By \cref{thm:necessity}, $(\Pi_*,p_0,c)$ is a block-generic certificate.
\end{itemize}
Conversely, by \cref{thm:allN}(i) every certificate $(\Pi_*,p_0,c)$ found by the search of \cref{thm:criterion} yields such an $f$, so these data can be computed from the fibre presentation. Let $F$ denote the many-sorted operation that acts by the $p_0$-mean on $\Z/m$ and by $c$ on every finite sort. These are the only template constants beyond the presentation itself.

We use the conventions of \cref{sec:prelim} for instances: integer variables $x=(x_1,\dots,x_n)$, finite variables $\eta$, the arithmetic system $\cE_0$ and the remaining atoms $a\in\cA$, written $R_a(\pi_ax,\eta_a)$, where $\pi_a$ selects the integer arguments of $a$ (with repetitions) and $\eta_a$ the finite ones.

\subsection{The current affine space}

The algorithm maintains a finite set $\cE$ of affine equations with integer coefficients in $x$, initially $\cE=\cE_0$. Write
\[
L_\Z=\{x\in\Z^n:\cE(x)\},\qquad L=\{x\in\Q^n:\cE(x)\}.
\]
If $L_\Z\ne\emptyset$, then $L=\aff_\Q L_\Z$. Equations are added to $\cE$ only from the following finite \emph{candidate list}: for an atom $a$ and an equation $\ell(y)=0$ occurring in some fibre formula $\varphi_{R_a,\eta'}$, the equation $\ell(\pi_ax)=0$. The algorithm keeps the following invariants:
\begin{enumerate}[label=\textup{(I\arabic*)},leftmargin=2.6em]
\item the integer part of every solution of the instance lies in $L_\Z$;
\item if $L_\Z\ne\emptyset$, then $L$ is a product over $\Pi_*$.
\end{enumerate}
Initially (I1) holds since $\cE_0$ consists of atoms of the instance, and (I2) holds since every arithmetic atom is an equation within one sort.

\begin{lemma}[blockwise parametrisation]\label{lem:param}
If $L_\Z\ne\emptyset$ and $L$ is a product over $\Pi_*$, one can compute in polynomial time $u\in\Z^n$ and $B\in\Z^{n\times d}$ with linearly independent columns, each column supported on the coordinates of one block, such that $L_\Z=u+B\Z^d$. The map $t\mapsto u+Bt$ is an affine bijection $\Q^d\to L$ and $\Z^d\to L_\Z$. If every parameter $t_k$ is given an integer sort in the block of its column, the relation $x=u+Bt$ is pp-definable.
\end{lemma}

\begin{proof}
\Cref{lem:intsys} gives $u\in L_\Z$. Write the homogeneous system as $A_0x=0$ and let $V=L-u$ be its rational solution space. Since $L$ is a product, $V=\bigoplus_BV_B$ with $V_B=V\cap Q_B$, and $V_B$ is the kernel of the submatrix of $A_0$ formed by the columns of block $B$, placed on the coordinates of $B$. \Cref{lem:intsys} computes an integer basis of each $V_B\cap\Z^{n_B}$; put these bases side by side, each in the rows of its block. An integer vector of $V$ has integer block components, each in $V_B$; hence the columns form a basis of the lattice $V\cap\Z^n$, and $L_\Z=u+(V\cap\Z^n)=u+B\Z^d$. Every coordinate equation $x_j=u_j+\sum_kB_{jk}t_k$ involves only $x_j$ and parameters of the block of $x_j$, so it is pp-definable by \cref{lem:block}.
\end{proof}

For $\bar r\in(\Z/m)^d$ let $\rho\in\{0,\dots,m-1\}^d$ be its canonical lift and
\[
U_{\bar r}=u+B(\rho+m\Z^d)\subseteq L_\Z .
\]
Each $U_{\bar r}$ is a full lattice in $L$, since the columns of $mB$ span the direction space of $L$.

\subsection{Exact residue images and bounded compression}

For an atom $a$ define a relation on $(\Z/m)^d$ and the finite arguments of $a$ by
\begin{equation}\label{eq:Pa}
P_a(\bar r,\eta_a)\iff\exists t\in\Z^d\ \bigl(t\equiv\bar r\pmod m\ \wedge\ R_a(\pi_a(u+Bt),\eta_a)\bigr).
\end{equation}
By \cref{lem:param}, $P_a=q_m(\widehat S_a)$ for the pp-definable relation $\widehat S_a=\{(t,\eta_a):R_a(\pi_a(u+Bt),\eta_a)\}$, with parameters typed by blocks. Hence:

\begin{lemma}\label{lem:Papreserved}
Every relation $P_a$ is preserved by $F$.
\end{lemma}

\begin{proof}
$P_a$ is a relation of $\D_m$, which $f$ preserves; on the parameter sorts $f$ is the $p_0$-mean, and on finite sorts it is $c$.
\end{proof}

The arity of $P_a$ grows with $d$; we now compress it. Fix, for every relation symbol $R$ and every tuple $\eta'$ of finite arguments, a disjunctive normal form of $\varphi_{R,\eta'}$ in which each negated congruence $\ell\not\equiv0\pmod e$ has been replaced by the disjunction of $\ell\equiv j\pmod e$, $0<j<e$. Each disjunct, a \emph{cell} $\kappa$, is a conjunction of equations $E_\kappa$, positive congruences $C_\kappa$ with moduli dividing $m$, and disequations $D_\kappa$. The number of cells and their sizes are template constants. For an atom $a$ we substitute $y=\pi_a(u+Bt)$ into a cell, obtaining linear equations, congruences and disequations in $t$.

\begin{lemma}[cell images]\label{lem:cellimage}
Let $a$ be an atom, $\eta'$ a tuple of finite arguments and $\kappa$ a cell of $\varphi_{R_a,\eta'}$, and let $Y_\kappa\subseteq\Z^d$ be the set of $t$ at which $\pi_a(u+Bt)$ satisfies $\kappa$. Let $G_\kappa\subseteq\Q^d$ be the rational solution set of $E_\kappa(\pi_a(u+Bt))$. Then $Y_\kappa=\emptyset$ if and only if $E_\kappa(\pi_a(u+Bt))$ has no integer solution, or some disequation of $D_\kappa$ vanishes identically on $G_\kappa$, or no integer solution of the equations satisfies the congruences. Otherwise $q_m(Y_\kappa)$ is the set $Q_\kappa$ of residues satisfying a list of at most $\abs{E_\kappa}$ linear congruences modulo $m$ (\cref{lem:residueimage}) and the congruences $C_\kappa$ rewritten modulo $m$, and for every $\bar r\in Q_\kappa$ the set $Y_\kappa\cap(\rho+m\Z^d)$ has rational affine hull $G_\kappa$. All this is computable in polynomial time.
\end{lemma}

\begin{proof}
Compute the integer solutions of the equations by \cref{lem:intsys}, or detect that there are none, and test each disequation on a base point and a direction basis of $G_\kappa$ (\cref{lem:ratlin}). A congruence $\lambda(t)+b\equiv0\pmod e$ with $e\mid m$ is equivalent to $(m/e)\lambda(t)+(m/e)b\equiv0\pmod m$; on a residue class modulo $m$ it has constant truth value. Let $\bar r$ satisfy the image congruences of the equations and $C_\kappa$. By \cref{lem:residueimage} the slice of the equation solutions at $\bar r$ is nonempty, by \cref{lem:residueslice} it is a full lattice in $G_\kappa$, and the disequations, none of which vanishes identically on $G_\kappa$, hold on a subset with affine hull $G_\kappa$ (\cref{lem:hullsurvives}). Conversely every $t\in Y_\kappa$ has a residue satisfying these congruences. Whether $Q_\kappa$ is empty is decided by \cref{lem:intsys} after writing each congruence as an equation with a new integer variable.
\end{proof}

Stack, for all $\eta'$ and all cells $\kappa$ of atom $a$ with $Y_\kappa\ne\emptyset$, the congruence rows describing $Q_\kappa$ into one integer matrix $A_a$ with at most $k_*$ rows, where $k_*$ is a template constant. Membership $\bar r\in Q_\kappa$ depends only on $A_a\bar r\bmod m$. Since $P_a(\bar r,\eta')$ holds if and only if $\bar r\in Q_\kappa$ for some nonempty cell $\kappa$ of $\varphi_{R_a,\eta'}$, membership in $P_a$ depends only on $(A_a\bar r,\eta_a)$. Define the \emph{compressed table}
\begin{equation}\label{eq:Ta}
T_a=\{(A_a\bar r,\eta_a):(\bar r,\eta_a)\in P_a\},
\end{equation}
the actual image of $P_a$.

\begin{lemma}[compression]\label{lem:compression}
$P_a(\bar r,\eta_a)\iff T_a(A_a\bar r,\eta_a)$. The table $T_a$ has arity bounded by a template constant, is computable in polynomial time, and is preserved by $F$.
\end{lemma}

\begin{proof}
The forward implication is the definition. If $T_a(A_a\bar r,\eta_a)$, some $\bar v$ with $A_a\bar v=A_a\bar r$ satisfies $P_a(\bar v,\eta_a)$, and membership depends only on the row values. To compute the actual image of $\bar r\mapsto A_a\bar r$ modulo $m$, let $w_1,\dots,w_d$ be the columns of $A_a$ modulo $m$ and put $H_0=\{0\}$, $H_k=\{h+\alpha w_k:h\in H_{k-1},\ \alpha\in\Z/m\}$; by induction $H_k$ is the set of combinations of the first $k$ columns, and each $H_k$ has at most $m^{k_*}$ elements. For each $y\in H_d$ and each $\eta'$ evaluate the disjunction over the nonempty cells. For preservation, take $p_0$ tuples of $T_a$ with preimages in $P_a$, apply $F$ in $P_a$ (\cref{lem:Papreserved}), and note that $A_a(p_0^{-1}\sum_i\bar r^i)=p_0^{-1}\sum_iA_a\bar r^i$.
\end{proof}

The restriction to the actual image in \eqref{eq:Ta} is necessary: without it, the table can contain tuples with no preimage, and preservation by $F$ can fail (\cref{ex:actualimage}).

\begin{proposition}[one fixed finite solver]\label{prop:fixedsolver}
There is a constant $k$ and a polynomial-time algorithm that decides, and in the satisfiable case solves, every finite constraint problem over the sorts $\Z/m$ and $E_1,\dots,E_t$ whose constraints are relations of arity at most $k$ preserved by $F$ given by tables, together with linear congruences $\sum_ja_jv_j\equiv b\pmod m$ of arbitrary length with coefficients in binary.
\end{proposition}

\begin{proof}
Let $\Gamma$ be the finite set of all relations of arity at most $\max(k,3)$ on the sorts $\Z/m,E_1,\dots,E_t$ preserved by $F$. It contains the addition graph of $\Z/m$ and all singletons, since the mean is linear and idempotent and $c$ is idempotent. A congruence of arbitrary length is encoded with a chain of addition constraints: reduce coefficients modulo $m$, write $a_jv_j$ as an iterated sum of at most $m-1$ copies of $v_j$, add up the terms with new variables, and pin the last sum to $b\bmod m$. This is linear in the length of the congruence. All residue variables share the sort $\Z/m$; this is a device of the algorithm and asserts nothing about pp-definability in $\M$. $F$ is idempotent and cyclic of arity $p_0\ge3$, so \cref{lem:cylinder} solves the decision problem in polynomial time. A solution is constructed by self-reduction: fix the variables one at a time, trying all values of their sort and keeping the first one for which the instance with the additional singleton constraint remains satisfiable.
\end{proof}

\subsection{The finite relaxation and supported sets}

\begin{definition}\label{def:relaxation}
The \emph{finite relaxation} at $L$ is the finite instance $F_L(\bar r,\eta)=\bigwedge_{a\in\cA}P_a(\bar r,\eta_a)$ in variables $\bar r\in(\Z/m)^d$ and $\eta$, encoded by the tables $T_a$, new variables $y_a$ with constraints $T_a(y_a,\eta_a)$, and the congruences $y_a=A_a\bar r$. For an atom $a$ the \emph{supported set} is
\begin{equation}\label{eq:Sa}
S_a=\{t\in\Z^d:\exists\eta\ \bigl(F_L(q_m(t),\eta)\wedge R_a(\pi_a(u+Bt),\eta_a)\bigr)\},\qquad X_a=u+BS_a\subseteq L_\Z.
\end{equation}
\end{definition}

If $(x,\eta)$ is a solution of the instance with $x=u+Bt\in L_\Z$, then $t$ itself witnesses every $P_a(q_m(t),\eta_a)$; so $F_L$ is satisfiable and $x\in X_a$ for every atom $a$.

\begin{lemma}\label{lem:Sapp}
Each $S_a$ is an integer pp set with a period-$m$ description. If $F_L$ is satisfiable, every $S_a$ is nonempty.
\end{lemma}

\begin{proof}
Unfolding the definition of $P_b$,
\begin{equation}\label{eq:Sapp}
S_a(t)\iff\exists\eta\,\exists(v_b)_{b\in\cA}\Bigl(R_a(\pi_a(u+Bt),\eta_a)\ \wedge\ \bigwedge_{b\in\cA}\bigl(v_b\equiv t\pmod m\ \wedge\ R_b(\pi_b(u+Bv_b),\eta_b)\bigr)\Bigr),
\end{equation}
where each $v_b$ is a tuple of parameters typed like $t$, and the finite variables $\eta$ are shared by all atoms exactly as in the instance. The congruences are within sorts and the substitutions within blocks, so \eqref{eq:Sapp} is a pp formula (\cref{lem:samesort,lem:param}). For the description, $S_a$ is the union, over the finitely many solutions $(\bar r,\eta)$ of $F_L$, of the sets $\{t:t\equiv\rho\pmod m\wedge\varphi_{R_a,\eta_a}(\pi_a(u+Bt))\}$; all congruences in this union have moduli dividing $m$. This finite union is used only as a proof of existence. If $(\bar r,\eta)$ solves $F_L$, then $P_a(\bar r,\eta_a)$ supplies $t\equiv\rho$ with $R_a(\pi_a(u+Bt),\eta_a)$, and $t\in S_a$.
\end{proof}

\begin{lemma}[enabled cells]\label{lem:enabled}
Suppose $F_L$ is satisfiable. For an atom $a$, call a cell $\kappa$ of $\varphi_{R_a,\eta'}$ \emph{enabled} if $Y_\kappa\ne\emptyset$ and the finite instance
\begin{equation}\label{eq:query}
F_L(\bar r,\eta)\ \wedge\ \bar r\in Q_\kappa\ \wedge\ \eta_a=\eta'
\end{equation}
is satisfiable, and put $H_{a,\kappa}=\{x\in L:E_\kappa(\pi_ax)\}$. Then
\[
X_a\subseteq\bigcup_{\kappa\ \text{enabled}}H_{a,\kappa}\qquad\text{and}\qquad H_{a,\kappa}\subseteq\aff_\Q X_a\ \text{for every enabled}\ \kappa.
\]
Consequently $\aff_\Q X_a$ is the affine hull of the enabled spaces $H_{a,\kappa}$, and it is computable in polynomial time.
\end{lemma}

\begin{proof}
The query \eqref{eq:query} consists of $F_L$, linear congruences and finite singletons, so \cref{prop:fixedsolver} decides it. Let $\kappa$ be enabled with a solution $(\bar r,\eta)$ of \eqref{eq:query}. Every $t\in Y_\kappa$ with $t\equiv\rho$ lies in $S_a$, witnessed by $\eta$, because $\pi_a(u+Bt)$ satisfies the cell $\kappa$ and hence $\varphi_{R_a,\eta'}$. By \cref{lem:cellimage} these $t$ have affine hull $G_\kappa$, and the bijection $t\mapsto u+Bt$ maps $G_\kappa$ onto $H_{a,\kappa}$. Hence $H_{a,\kappa}\subseteq\aff_\Q X_a$. Conversely let $x=u+Bt\in X_a$ with witness $\eta$. Then $\varphi_{R_a,\eta_a}(\pi_ax)$ holds, so some cell $\kappa$ of it holds at $\pi_ax$; thus $t\in Y_\kappa$, $q_m(t)\in Q_\kappa$, $(q_m(t),\eta)$ solves \eqref{eq:query}, $\kappa$ is enabled and $x\in H_{a,\kappa}$. The number of cells per atom is a template constant, and the affine hull of finitely many parametrised affine spaces is computed by \cref{lem:ratlin}.
\end{proof}

\begin{lemma}[a full cell]\label{lem:fullcell}
If $F_L$ is satisfiable, then for every atom $a$ some enabled cell satisfies $H_{a,\kappa}=\aff_\Q X_a$.
\end{lemma}

\begin{proof}
Work in parameter coordinates. Let $H=\aff_\Q S_a$; the enabled sets $G_\kappa$ lie in $H$ and cover $S_a$. If each were properly contained in $H$, \cref{lem:separate} would cover $S_a$ by finitely many hyperplanes not containing $H$. Since $S_a$ is an integer pp set (\cref{lem:Sapp}), \cref{lem:hypercover} would put $S_a$, hence $H$, into one of them, a contradiction.
\end{proof}

This is the point at which \propQ{} controls the arithmetic: the algorithm never stores a computed affine hull, only original equations of one cell, and \cref{lem:fullcell} guarantees that this suffices.

\begin{lemma}[refinement]\label{lem:refinement}
Suppose $F_L$ is satisfiable and $\aff_\Q X_a\ne L$ for some atom $a$. Let $\kappa$ be an enabled cell with $\dim H_{a,\kappa}=\dim\aff_\Q X_a$, and let $\cE'$ be $\cE$ together with the equations $E_\kappa(\pi_ax)$. Then the new space $L'$ equals $\aff_\Q X_a$, $\dim L'<\dim L$, $L'_\Z\supseteq X_a\ne\emptyset$, and the invariants (I1) and (I2) hold for $\cE'$.
\end{lemma}

\begin{proof}
Every enabled $H_{a,\kappa}$ lies in $\aff_\Q X_a$ (\cref{lem:enabled}), so equal dimension gives equality, and such a cell exists by \cref{lem:fullcell}. By definition $L'=H_{a,\kappa}=\aff_\Q X_a$, a proper affine subspace of $L$. Every solution lies in $X_a\subseteq L'_\Z$, which is (I1). For (I2), $\aff_\Q S_a$ is a product over $\Pi_*$ in the parameter coordinates by \cref{cor:producthull,lem:Sapp}, and $t\mapsto u+Bt$ maps the parameters of each block into the coordinates of the same block, so $L'$ is a product as well: if $\aff_\Q S_a=\prod_\beta G_\beta$ over the blocks $\beta\in\Pi_*$, then $L'=\prod_\beta(u_\beta+B_\beta G_\beta)$, where $u_\beta$ and $B_\beta$ are formed by the rows and columns of $u$ and $B$ that belong to $\beta$.
\end{proof}

\begin{proposition}[bit sizes]\label{prop:bitsizes}
Every set $\cE$ arising in the algorithm is a subset of the candidate list together with $\cE_0$; this list has $O(\abs\Phi)$ equations with coefficients bounded by a template constant. Hence all data $u$, $B$, $A_a$, the cell data and all queries have size polynomial in $\abs\Phi$, and there are at most $n$ refinements.
\end{proposition}

\begin{proof}
Each atom contributes a constant number of candidate equations; repeated variables add at most a template-bounded number of coefficients. \Cref{lem:intsys,lem:param} compute $u$ and $B$ from a polynomial-size system with bounded coefficients, with polynomial output size, and every derived matrix is computed from these by a polynomial number of operations; none is fed back into $\cE$. Each refinement lowers $\dim L\le n$.
\end{proof}

\subsection{Generic acceptance}

\begin{definition}\label{def:Ga}
For an atom $a$, $\bar r\in(\Z/m)^d$ and finite arguments $\eta_a$, let $G_a(\bar r,\eta_a)$ hold if all points $x\in U_{\bar r}$ outside finitely many proper affine hyperplanes of $L$ satisfy $R_a(\pi_ax,\eta_a)$. Let $F^\gen_L(\bar r,\eta)=\bigwedge_{a\in\cA}G_a(\bar r,\eta_a)$. If $\dim L=0$, $G_a(\bar r,\eta_a)$ means $R_a(\pi_au,\eta_a)$.
\end{definition}

\begin{lemma}[evaluation of generic acceptance]\label{lem:Gaeval}
$G_a(\bar r,\eta_a)$ is the truth value of $\varphi_{R_a,\eta_a}$ after replacing every equation $\ell(y)=0$ by the truth value of ``$\ell(\pi_a(u+Bt))$ is the zero affine function of $t$'' and every congruence by its value at $y=\pi_a(u+B\rho)$. If $G_a(\bar r,\eta_a)$ fails, all points of $U_{\bar r}$ satisfying $R_a(\pi_ax,\eta_a)$ lie in finitely many proper affine hyperplanes of $L$.
\end{lemma}

\begin{proof}
An equation either vanishes identically on $L$ or its zero set meets $L$ in a proper hyperplane or not at all. A congruence with modulus dividing $m$ is constant on $U_{\bar r}$. Outside the finitely many proper hyperplanes, all atoms, hence the formula, have the replaced truth values. If the replaced value is true, $G_a$ holds. If it is false, the satisfying points lie in the removed hyperplanes, and $G_a$ cannot hold as well, since $U_{\bar r}$ is a full lattice in $L$ and cannot be covered by two finite families of proper hyperplanes (\cref{lem:polyavoid}).
\end{proof}

\begin{theorem}[preservation of generic acceptance]\label{thm:genpreserve}
For every current space $L$ and every atom $a$, the relation $G_a$ is preserved by $F$.
\end{theorem}

\begin{proof}
Let $G_a(\bar r^i,\eta^i_a)$ for $i<p_0$, and put $\bar r^*=p_0^{-1}\sum_i\bar r^i$, $\eta^*_a=c(\eta^0_a,\dots,\eta^{p_0-1}_a)$. Let $\ell_1,\dots,\ell_h$ be the affine forms $y\mapsto\ell(y)$ of the equations in $\varphi_{R_a,\eta^*_a}$ for which $x\mapsto\ell(\pi_ax)$ does not vanish identically on $L$. By \cref{lem:polyavoid}, applied to the full lattice $U_{\bar r^0}$ in $L$, choose $x^0\in U_{\bar r^0}$ outside the exceptional hyperplanes of $G_a(\bar r^0,\eta^0_a)$ and with $\ell_k(\pi_ax^0)\ne0$ for all $k$; thus $R_a(\pi_ax^0,\eta^0_a)$. For $1\le i<p_0$ choose $x^i\in U_{\bar r^i}$ with $R_a(\pi_ax^i,\eta^i_a)$. Write $x^i=u+Bt^i$.

For $\gamma\in W_{\Pi_*,p_0}$ let $z(\gamma)$ be the block combination of $x^0,\dots,x^{p_0-1}$. Since $B$ is block diagonal and $\sum_i\gamma^B_i=1$, $z(\gamma)=u+Bt^*(\gamma)$, where $t^*(\gamma)$ is the block combination of the $t^i$. For permitted $\gamma$, $t^*(\gamma)$ is integral and $t^*(\gamma)\equiv p_0^{-1}\sum_it^i$, so $z(\gamma)\in U_{\bar r^*}$. The certificate applied to the tuples $(\pi_ax^i,\eta^i_a)\in R_a$ gives $(\pi_az(\gamma),\eta^*_a)\in R_a$ for generic $\gamma$, because $\pi_a$ commutes with block combinations. Each $\gamma\mapsto\ell_k(\pi_az(\gamma))$ is affine on $W_{\Pi_*,p_0}$ and not identically zero: at the rational point with $\gamma^B=e_0$ in every block its value is $\ell_k(\pi_ax^0)\ne0$. (This point need not be permitted; it serves only to show that the function is nonzero.) By \cref{lem:coeffs,lem:polyavoid} there is a permitted $\gamma$ outside all these hyperplanes. At $z=z(\gamma)$ every atom of $\varphi_{R_a,\eta^*_a}$ has its generic truth value: equations vanishing identically on $L$ hold, the others fail, and congruences take their values on $U_{\bar r^*}$. Since $R_a(\pi_az,\eta^*_a)$ holds, the replaced formula of \cref{lem:Gaeval} is true, so $G_a(\bar r^*,\eta^*_a)$. The $p_0$ points need not span $L$; the single point $x^0$ detects all relevant forms.
\end{proof}

For the encoding, let $u_a=\pi_au$ and let $B_a$ consist of the rows of $B$ selected by $\pi_a$; put $\Theta_a(\bar r)=u_a+B_a\bar r\bmod m$. Let $V_a(v,\eta_a)$ be the truth value of $\varphi_{R_a,\eta_a}$ after replacing every equation by its identity truth value on $L$, as in \cref{lem:Gaeval}, and every congruence by its value at the local residues $v$. Put
\[
T^\gen_a=\{(v,\eta_a):v\in\im\Theta_a,\ V_a(v,\eta_a)\}.
\]

\begin{lemma}\label{lem:Tgen}
$G_a(\bar r,\eta_a)\iff T^\gen_a(\Theta_a(\bar r),\eta_a)$. The table $T^\gen_a$ has arity at most the arity of $R_a$, is computable in polynomial time, and is preserved by $F$.
\end{lemma}

\begin{proof}
The equivalence is \cref{lem:Gaeval}, since $\pi_a(u+B\rho)\equiv\Theta_a(\bar r)$. The image of $\Theta_a$ is computed by column generation as in the proof of \cref{lem:compression}, and the identity tests compare the coefficients of $\ell(\pi_a(u+Bt))$ with zero. For preservation, choose preimages $\bar r^i$ of $p_0$ table tuples, apply \cref{thm:genpreserve}, and use $\Theta_a(p_0^{-1}\sum_i\bar r^i)=p_0^{-1}\sum_i\Theta_a(\bar r^i)$, which holds because $\Theta_a$ is affine and the $p_0$ coefficients $p_0^{-1}$ sum to $1$.
\end{proof}

\begin{proposition}\label{prop:Fgensolve}
Satisfiability of $F^\gen_L$ can be decided, and a solution constructed, in polynomial time.
\end{proposition}

\begin{proof}
Introduce variables $v_a$ with constraints $T^\gen_a(v_a,\eta_a)$ and congruences $v_a=u_a+B_a\bar r$, and apply \cref{prop:fixedsolver,lem:Tgen}.
\end{proof}

\subsection{Stable states}

The state $L$ is \emph{stable} if $F_L$ is satisfiable and $\aff_\Q X_a=L$ for every atom $a$.

\begin{theorem}[stable states accept]\label{thm:stable}
At a stable state, $F^\gen_L$ is satisfiable.
\end{theorem}

\begin{proof}
If $\cA=\emptyset$, any $(\bar r,\eta)$ works. Otherwise, for each atom $a$ choose at most $\dim L+1$ points of $X_a$ whose affine hull is $L$, adding points outside the current span one at a time. For each chosen point $u+Bt\in X_a$ fix a witness $\eta$ of \eqref{eq:Sa}; then $(q_m(t),\eta)$ solves $F_L$. List these solutions of $F_L$, one row for each chosen point of each atom. By \cref{cor:anyprime} choose a prime $q>K$ larger than the length of the list with a certificate $(\Pi_*,q,c_q)$, and pad the list by repetitions to $q$ rows $(\bar r^i,\eta^i)$, $i<q$.

For each atom $a$ and each row $i$, $P_a(\bar r^i,\eta^i_a)$ supplies $x^i_a\in U_{\bar r^i}$ with $R_a(\pi_ax^i_a,\eta^i_a)$; on a row reserved for a chosen point of $a$, take that point. So for every atom $a$, the points $x^0_a,\dots,x^{q-1}_a$ have affine hull $L$. Put
\[
\bar r^*=q^{-1}\sum_i\bar r^i,\qquad\eta^*=c_q(\eta^0,\dots,\eta^{q-1}).
\]
Fix $a$. The map $\Phi_a\colon W_{\Pi_*,q}\to L$ sending $\gamma$ to the block combination of the $x^i_a$ is onto: in each block the projections of the $x^i_a$ span the factor $L_B$ affinely, and coefficient vectors of different blocks are independent. Permitted coefficients give points of $U_{\bar r^*}$, as in the proof of \cref{thm:genpreserve}. If $G_a(\bar r^*,\eta^*_a)$ failed, \cref{lem:Gaeval} would place all points of $U_{\bar r^*}$ satisfying $R_a(\pi_a\cdot,\eta^*_a)$ in finitely many proper hyperplanes of $L$, whose equations pull back under $\Phi_a$ to affine functions that are not identically zero. Together with the exceptional hyperplanes of the certificate for the tuples $(\pi_ax^i_a,\eta^i_a)$, \cref{lem:coeffs,lem:polyavoid} give a permitted $\gamma$ whose output satisfies $R_a(\pi_a\Phi_a(\gamma),\eta^*_a)$, lies in $U_{\bar r^*}$ and avoids all covering hyperplanes, a contradiction. Hence $G_a(\bar r^*,\eta^*_a)$ for every $a$, with the same $\bar r^*$ and $\eta^*$.
\end{proof}

The prime $q$ depends on the instance, but it appears only in this existence proof; the algorithm uses the fixed operation $F$ of arity $p_0$.

\subsection{From generic acceptance to an integer solution}

\begin{theorem}[witness construction]\label{thm:witness}
Given $u$, $B$ and a solution $(\bar r,\eta)$ of $F^\gen_L$, a solution of the instance with integer part in $U_{\bar r}$ can be computed in polynomial time. Let $h$ be the number of pairs $(a,\ell)$ such that $\ell$ is an affine form of an equation of $\varphi_{R_a,\eta_a}$ and $x\mapsto\ell(\pi_ax)$ does not vanish identically on $L$. If the entries of $u$ and $B$ are less than $2^b$ in absolute value, every integer of the solution has binary length at most $b+2+\lceil\log_2(1+2dm)\rceil+d\lceil\log_2\max(1,hd)\rceil$.
\end{theorem}

\begin{proof}
List the $h$ forms $x\mapsto\ell(\pi_ax)$. None vanishes identically on the full lattice $U_{\bar r}$ of $L$. \Cref{thm:moment} gives $s\le hd$ such that $x=u+B\rho+mB(s,\dots,s^d)^{\mathsf T}\in U_{\bar r}$ makes all of them nonzero, with the stated bound. At $x$, in every atom, equations vanishing identically on $L$ hold, all other equations fail, and congruences take their values on $U_{\bar r}$; so every atom of every fibre formula has its generic truth value, and $\varphi_{R_a,\eta_a}(\pi_ax)$ holds because $G_a(\bar r,\eta_a)$ does (\cref{lem:Gaeval}). The arithmetic atoms hold because $x\in L_\Z$.
\end{proof}

\subsection{The algorithm}

\begin{algorithm}\label{alg:main}
Input: an instance $\Phi$ of $\CSP(\M)$.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2em]
\item Put $\cE=\cE_0$.
\item If $L_\Z=\emptyset$, report \emph{unsatisfiable}. Otherwise compute $u,B$ by \cref{lem:param}.
\item Build $F^\gen_L$. If it is satisfiable, compute a solution $(\bar r,\eta)$ (\cref{prop:Fgensolve}), compute $x$ by \cref{thm:witness}, and return $(x,\eta)$.
\item Build $F_L$. If it is unsatisfiable, report \emph{unsatisfiable}.
\item Compute $\aff_\Q X_a$ for all atoms (\cref{lem:enabled}). Choose the first atom $a$ with $\aff_\Q X_a\ne L$ and the first enabled cell $\kappa$ with $\dim H_{a,\kappa}=\dim\aff_\Q X_a$; add $E_\kappa(\pi_ax)$ to $\cE$, remove duplicates, and go to step 2.
\end{enumerate}
\end{algorithm}

\begin{theorem}[decision]\label{thm:decision}
If $\M$ satisfies \propQ, \cref{alg:main} decides $\CSP(\M)$ in time polynomial in $\abs\Phi$.
\end{theorem}

\begin{proof}
By (I1), a report in step 2 is correct, and a report in step 4 is correct because every solution in $L_\Z$ yields a solution of $F_L$. A return in step 3 is a solution by \cref{thm:witness}. If step 5 is reached, $F_L$ is satisfiable and $F^\gen_L$ is not, so the state is not stable by \cref{thm:stable}; some $\aff_\Q X_a$ is a proper subspace of $L$, and \cref{lem:refinement} provides the refinement, preserves (I1) and (I2), and keeps $L_\Z$ nonempty. Each refinement lowers $\dim L$, so there are at most $n$ of them; at $\dim L=0$ a satisfiable $F_L$ makes the state stable, since every $X_a$ is a nonempty subset of a point. Each pass performs polynomially many normal-form computations, table constructions and calls of the fixed solver on instances of polynomial size (\cref{prop:bitsizes,prop:fixedsolver}).
\end{proof}

\begin{theorem}[search]\label{thm:search}
If $\M$ satisfies \propQ, \cref{alg:main} returns, on every satisfiable instance, a solution whose integers have binary length polynomial in $\abs\Phi$.
\end{theorem}

\begin{proof}
By \cref{thm:decision} the algorithm returns in step 3 on satisfiable instances. By \cref{prop:bitsizes} the entries of $u$ and $B$ have polynomial length $b$, and $h=O(\abs\Phi)$, $d\le n$; \cref{thm:witness} gives the bound.
\end{proof}

\begin{remark}[cost]\label{rem:cost}
Let $n$ be the number of integer variables, $\abs\cA$ the number of atoms and $d\le n$ the current dimension. Each pass computes one parametrisation from at most $O(\abs\Phi)$ equations in $n$ unknowns, a constant number of cell computations per atom, each a normal form of a matrix with a constant number of rows and $d$ columns, and tables by column generation in $O(d\,m^{k})$ steps per atom. The finite instances $F^\gen_L$, $F_L$ and the queries \eqref{eq:query} have $O(\abs\cA\,d\,m)$ variables and constraints after the gadget encoding of \cref{prop:fixedsolver}; a pass makes $O(\abs\cA)$ decision calls and, on acceptance, $O((d+\abs\eta)\max_j\abs{E_j}+d\,m)$ further calls for the self-reduction. There are at most $n+1$ passes. The overall exponent is that of the finite solver for the fixed language $\Gamma$, which we do not make explicit (\cref{prob:fine}).
\end{remark}

\begin{remark}[uniformity]\label{rem:uniform}
The bounded arity of the tables is used only to place all of them in one fixed finite language. Bulatov's algorithm is in fact uniform for a fixed finite idempotent algebra satisfying the tractability condition \cite[Theorem~2]{Bulatov2017}: it accepts constraints given by arbitrary relations preserved by the algebra, listed explicitly. Applied to the product algebra $(\Z/m)\times\prod_jE_j$ with the operation $F$ (via the cylinder construction of \cref{lem:cylinder}), it could also process the uncompressed relations $P_a$ if they were listed, but their size grows like $m^d$, so compression remains necessary for polynomial running time.
\end{remark}

\begin{remark}\label{rem:nopolymorphism}
The algorithm never applies a polymorphism of $\M$, which in general does not exist with the required properties: the integer point is chosen after inspecting all affine forms of the instance, on a moment curve inside a residue class. Block-generic certificates enter only through the preservation of the finite tables and through the existence proof of \cref{thm:stable}. The algorithm is also not a reduction to finitely many moduli: the modulus $m$ is fixed, but the affine space $L$ and the parametrisation change with the instance.
\end{remark}

\begin{remark}\label{rem:boundary}
Repeated variables need no special treatment: an integer variable occurring twice in an atom is the same coordinate of $x$, and a finite variable occurring twice receives the same value in every table constraint; a query \eqref{eq:query} that pins the two occurrences to different values is unsatisfiable. If $d=0$, all residue tuples are empty, $U_{\bar r}=\{u\}$, and the algorithm checks whether $u$ satisfies all atoms with a suitable finite assignment.
\end{remark}

\subsection{Prescribed values}\label{sec:pins}

\begin{corollary}[partial assignments]\label{cor:pins}
Assume \propQ. Given an instance together with prescribed values for some of its integer variables, in binary, and for some of its finite variables, one can decide in polynomial time in the total input length whether the prescription extends to a solution, and in that case compute an extension with polynomially many bits. A finite sequence of further prescriptions can be processed in total polynomial time.
\end{corollary}

\begin{proof}
Encode each integer value $x_i=a$ by the pp definition of \cref{lem:samesort}, with $O(1+\len(a))$ new atoms, and each finite value by a singleton pin; the pins belong to the expansion in which we work. Solutions of the expanded instance restrict to extensions of the prescription, and every extension extends to a solution of the expanded instance by giving the auxiliary variables their forced values. Apply \cref{thm:decision,thm:search}. For a sequence of $T$ prescriptions of total length $\Lambda$, rerun the algorithm on each prefix; this takes at most $\Lambda\cdot P(\Lambda)$ steps for a polynomial $P$.
\end{proof}
\section{The geometry of solution sets}\label{sec:geometry}

Assume \propQ{} and let $\Phi$ be a satisfiable instance with integer variables $x_1,\dots,x_n$. Let
\[
S=\{x\in\Z^n:\text{$(x,\eta)$ is a solution of $\Phi$ for some $\eta$}\}
\]
be the set of integer parts of all solutions. By \cref{thm:decision}, \cref{alg:main} stops in step 3 with data $u$, $B\in\Z^{n\times d}$ and a solution $(\bar r,\eta^*)$ of $F^\gen_L$. Let $h_1,\dots,h_h$ be the affine functions $x\mapsto\ell(\pi_ax)$ listed in the proof of \cref{thm:witness}; they have integer coefficients, and none vanishes identically on $L$. Put
\[
\Omega=\{x\in U_{\bar r}:h_j(x)\ne0\ \text{for}\ 1\le j\le h\}.
\]
The proof of \cref{thm:witness} shows that $(x,\eta^*)$ is a solution for every $x\in\Omega$, and invariant (I1) gives $S\subseteq L_\Z$. Hence
\begin{equation}\label{eq:sandwich}
\Omega\subseteq S\subseteq L_\Z=u+B\Z^d,\qquad L=u+B\Q^d.
\end{equation}
The returned integer point $x_0=u+B\rho+mB(s,s^2,\dots,s^d)^{\mathsf T}$ lies in $\Omega$. For a field $k\in\{\Q,\R\}$ write $L_k=u+Bk^d$.

\subsection{A uniform threshold}

\begin{lemma}[threshold]\label{lem:threshold}
Let $T=1+\max(\{0\}\cup\{\abs{h_j(x_0)}:1\le j\le h\})$. For every $v\in mB\Z^d$ and every integer $t$ with $\abs t\ge T$, the point $x_0+tv$ lies in $\Omega$.
\end{lemma}

\begin{proof}
Write $x_0=u+B\rho+mBz_0$ and $v=mBw$ with $w\in\Z^d$; then $x_0+tv=u+B\rho+mB(z_0+tw)\in U_{\bar r}$. Let $\beta_j$ be the value of the linear part of $h_j$ at $v$, an integer. Then $h_j(x_0+tv)=h_j(x_0)+t\beta_j$. If $\beta_j=0$, this equals $h_j(x_0)\ne0$. Otherwise $\abs{t\beta_j}\ge\abs t\ge T>\abs{h_j(x_0)}$, so the sum is nonzero.
\end{proof}

The lemma gives arithmetic progressions of solutions in every lattice direction; it does not say that real points on the corresponding lines are solutions.

\subsection{Affine and convex hulls}

For affine and convex hulls and their elementary properties see \cite{Ziegler1995}; we use only finite combinations.

\begin{theorem}[affine basis]\label{thm:affinebasis}
The $d+1$ points $x_0$ and $x_i=x_0+TmB_i$, $1\le i\le d$, where $B_i$ is the $i$-th column of $B$, lie in $\Omega$; together with $\eta^*$ they are solutions of $\Phi$. They are affinely independent, and
\[
\aff_\Q\Omega=\aff_\Q S=L_\Q,\qquad\aff_\R\Omega=\aff_\R S=L_\R .
\]
\end{theorem}

\begin{proof}
\Cref{lem:threshold} with $v=mB_i$, $t=T$ gives $x_i\in\Omega$. The differences $x_i-x_0=TmB_i$ are linearly independent, so the points are affinely independent, and their affine hull over $k$ is $x_0+Bk^d=L_k$; explicitly, $y=x_0+Bq\in L_k$ equals $(1-\sum_iq_i/(Tm))x_0+\sum_i(q_i/(Tm))x_i$. Affine combinations of points of $L_k$ stay in $L_k$, so \eqref{eq:sandwich} gives the equalities.
\end{proof}

\begin{theorem}[convex hull]\label{thm:convex}
$\conv_\R\Omega=\conv_\R S=L_\R$ and $\conv_\Q\Omega=\conv_\Q S=L_\Q$, where $\conv_\Q$ denotes convex combinations with rational coefficients. Every point of $L_k$ is a convex combination, with coefficients in $k$, of at most $d+1$ points of $\Omega$. No closure is taken.
\end{theorem}

\begin{proof}
If $d=0$, all sets equal $\{u\}$. Let $d\ge1$, $v_i=mB_i$ and $y\in L_k$, so $y=x_0+\sum_ic_iv_i$ with $c_i\in k$. Put $s=T+\lceil\sum_i\abs{c_i}\rceil$. For each $i$ with $c_i\ne0$ let $\eps_i=\operatorname{sign}c_i$, $w_i=x_0+\eps_isv_i$ and $\lambda_i=\abs{c_i}/s$; by \cref{lem:threshold}, $w_i\in\Omega$. With $\lambda_0=1-\sum_i\lambda_i\ge0$,
\[
\lambda_0x_0+\sum_{c_i\ne0}\lambda_iw_i=x_0+\sum_{c_i\ne0}\abs{c_i}\eps_iv_i=y .
\]
So $L_k\subseteq\conv_k\Omega\subseteq\conv_kS\subseteq L_k$, the last inclusion because convex combinations are affine combinations.
\end{proof}

\begin{corollary}[rigidity]\label{cor:rigidity}
Assume \propQ{} and let $S\subseteq\Z^k$ be a nonempty relation that is pp-definable in $\M$, possibly with finite pins, all of whose free variables are integer variables. Then $\conv_\R S=\aff_\R S$. In particular, if $S$ is bounded, it has exactly one element, and if $S$ has two elements, it contains an infinite arithmetic progression.
\end{corollary}

\begin{proof}
A pp definition of $S$ is an instance $\Phi$ with free variables; its solution set projects onto $S$ under a coordinate projection $\pi$. By \cref{thm:convex}, $\conv_\R$ of the set of integer parts of solutions is an affine space $L_\R$, and $\conv_\R S=\pi(L_\R)$ because linear maps commute with convex hulls. An affine space is bounded only if it is a point. If $S$ has two elements, $\pi(L_\R)$ is not a point, so some column $B_i$ has $\pi(B_i)\ne0$, and $\pi(x_0+tmB_i)$, $t\ge T$, is an infinite progression in $S$ (\cref{lem:threshold}).
\end{proof}

\begin{corollary}[unary sets]\label{cor:unary}
Assume \propQ. Every nonempty pp-definable subset $S$ of an integer sort is either a single point or of the form $(r+d\Z)\setminus F$ with $d\ge1$ and $F$ finite.
\end{corollary}

\begin{proof}
Every pp-definable set is first-order definable in $(\Z;+,1)$ together with finite parameters, so by quantifier elimination (\cref{rem:qe}) $S$ has a description whose moduli divide some $M\ge1$. Each slice $S_{r'}=S\cap(r'+M\Z)$ is pp-definable (the congruence is within the sort) and has such a description. By \cref{lem:directions}, applied with $M$ in place of $m$, a nonempty slice whose affine hull is $\Q$ contains all points of $r'+M\Z$ at which finitely many affine functions, none vanishing identically on $\Q$, are nonzero; each of them vanishes at most once, so the slice is cofinite in $r'+M\Z$. A slice with affine hull a point is a singleton.

Suppose some slice $S_{r_1}$ is infinite and another slice $S_{r_2}=\{s\}$ is a singleton. With $N=2M$, $q_N(S)$ is a coset $a+H$ by \cref{lem:coset}. The infinite slice contains elements congruent to $r_1$ and to $r_1+M$ modulo $2M$, so $M\in H$, and therefore $s+M\in q_N(S)$. An element of $S$ congruent to $s+M$ modulo $2M$ lies in the slice of $r_2$, hence equals $s$, which is not congruent to $s+M$; a contradiction. So either all nonempty slices are singletons, in which case $S$ is finite and \cref{lem:hypercover}, applied to the cover by the hyperplanes $x=s$, $s\in S$, shows that $S$ is a point; or all nonempty slices are cofinite in their classes. In the second case $q_M(S)$ is a coset of a subgroup $d\Z/M\Z$ of $\Z/M$, and $S$ is cofinite in $r+d\Z$.
\end{proof}

The sets in \cref{cor:unary} are exactly the nonempty unary sets defined by conjunctions of Horn clauses. Indeed $x=a$, $x\equiv r\pmod d$ and $x\ne a$ are Horn clauses. Conversely, an antecedent of a Horn clause in the single variable $x$ is a point condition or trivial, and two different point conditions make the clause valid; so a Horn clause defines $\emptyset$, $\Z$, a point, a coset of a subgroup, or the complement of a point, and intersections of such sets are empty, points, or cofinite subsets of cosets. This is consistent with \cref{conj:horn}; compare \cite[Example~4]{BodirskyMartinMaminoMottet2018}.

\Cref{cor:rigidity} gives a quick test for the failure of \propQ: if a template pp-defines a bounded set with at least two integer tuples, such as $\{0,1\}$, then \propQ{} fails (compare \cref{lem:hypercover}).

\subsection{Objectives and equality consequences}

\begin{theorem}[objectives]\label{thm:objective}
Let $g(x)=c+a^{\mathsf T}x$ with $c\in\Q$, $a\in\Q^n$, given in binary. Exactly one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $a^{\mathsf T}B=0$; then $g$ is constant on $S$, with value $g(x_0)$.
\item $a^{\mathsf T}B\ne0$; then there are integer vectors $p_+,p_-,v$ with $a^{\mathsf T}v>0$ such that $p_++kv\in\Omega$ and $p_--kv\in\Omega$ for all integers $k\ge0$; in particular $g$ is unbounded above and below on $S$.
\end{enumerate}
The case and the vectors can be computed in polynomial time, and for a rational threshold $\theta$ one can compute in polynomial time solutions with $g>\theta$ and with $g<\theta$.
\end{theorem}

\begin{proof}
In case (i), $g(u+Bq)=c+a^{\mathsf T}u$ for all $q$, and $S\subseteq L$. In case (ii), let $i$ be the least index with $a^{\mathsf T}B_i\ne0$, $\sigma$ its sign, $v=\sigma mB_i$, $\delta=a^{\mathsf T}v>0$, and $p_\pm=x_0\pm Tv$. \Cref{lem:threshold} gives $x_0\pm(T+k)v\in\Omega$, with objective values $g(x_0)\pm(T+k)\delta$. For a threshold $\theta$, $k_+=\max(0,\lfloor(\theta-g(x_0))/\delta-T\rfloor+1)$ gives $g(x_0+(T+k_+)v)>\theta$, and symmetrically for $k_-$. All numbers involved have polynomial length.
\end{proof}

In particular, linear optimisation over the solution set of an instance of a template satisfying \propQ{} is trivial: the optimum is attained everywhere or does not exist. Integer linear programming over sets defined by equations and inequalities \cite{Lenstra1983,Kannan1987,Papadimitriou1981} has no analogue here, because order is not available in the templates.

\begin{theorem}[equality consequences]\label{thm:equality}
For $g(x)=c+a^{\mathsf T}x$ with rational coefficients, $g$ vanishes on all of $S$ if and only if $c+a^{\mathsf T}u=0$ and $a^{\mathsf T}B=0$. This is decidable in polynomial time, and if it fails, one of the solutions of \cref{thm:affinebasis} violates $g=0$.
\end{theorem}

\begin{proof}
Sufficiency is clear from $S\subseteq L$. If $g$ vanishes on $S$, then $0=g(x_i)-g(x_0)=Tm\,a^{\mathsf T}B_i$ for every $i$, so $a^{\mathsf T}B=0$, and $g(u)=g(x_0)=0$. If the condition fails, then either $g(x_0)\ne0$, or $g(x_0)=0$ and $a^{\mathsf T}B_i\ne0$ for some $i$, in which case $g(x_i)=Tm\,a^{\mathsf T}B_i\ne0$.
\end{proof}

The query $g$ may mix coordinates of unlinked sorts; no pp-definability of $g=0$ is required. Together with \cref{thm:affinebasis} this computes all affine equalities implied by $\Phi$: they are exactly the rational affine functions vanishing on $L$. In particular one can decide in polynomial time whether a variable is forced to a constant value, and compute that value.

\begin{remark}\label{rem:geomscope}
The statements concern the integer parts of solutions; the finite sorts are not embedded in a vector space. The set $S$ itself is in general a proper subset of $L_\Z$: in $(\Z;+,1,\ne)$ the instance $x\ne y$ has $S=\{(x,y):x\ne y\}$ and $L=\Q^2$, and a congruence $x\equiv0\pmod2$ makes $S$ a proper sublattice. What \propQ{} rules out is that $S$ is ``thin'' in $L$ in the sense of convex geometry. Without \propQ{} all conclusions can fail: in the template $(\Z;+,1,\{0,1\})$ the instance $x\in\{0,1\}$ has the bounded solution set $\{0,1\}$, which is not convex, and this template has an $\NP$-complete problem (\cref{ex:zeroone}).
\end{remark}
\section{Membership in NP, cores and the dichotomy}\label{sec:dichotomy}

In this section \propQ{} is not assumed.

\subsection{Small witnesses}

\begin{theorem}[small witnesses]\label{thm:smallwitness}
For every template $\M$ of the class there is a polynomial $P$ such that every satisfiable instance $\Phi$ has a solution whose integers have binary length at most $P(\abs\Phi)$. Given the finite part of some solution and, for each atom, a cell of its fibre formula satisfied by that solution, such a small solution can be computed in polynomial time.
\end{theorem}

\begin{proof}
Let $(x,\eta)$ be a solution. For each atom $a$ choose a cell $\kappa_a$ of the disjunctive normal form of $\varphi_{R_a,\eta_a}$ that holds at $\pi_ax$. The conjunction $\Psi$ of $\cE_0$ and all $\kappa_a(\pi_ax)$ consists of $O(\abs\Phi)$ affine equations, congruences and disequations in $x$ with coefficients bounded by a template constant, and $x$ satisfies it. Replace each congruence $\ell\equiv j\pmod e$ by $\ell-j=ew$ with a new variable $w$, and compute the integer solutions $u+B\Z^e$ of the equations by \cref{lem:intsys}; the entries of $u$ and $B$ have polynomial length. No disequation vanishes identically on $u+B\Z^e$, because the extension of $x$ by the values of the $w$ satisfies all of them. \Cref{thm:moment} with modulus $1$ gives a point of $u+B\Z^e$ satisfying all disequations, of polynomial length. Its $x$-part, with $\eta$, satisfies every cell $\kappa_a$, hence every atom.
\end{proof}

\begin{corollary}\label{cor:NP}
$\CSP(\M)\in\NP$ for every template of the class.
\end{corollary}

We use the standard notions of $\NP$ and polynomial-time many-one reductions \cite{Cook1971,Karp1972}.

\begin{proof}
A certificate consists of the finite values and the integers of a solution as in \cref{thm:smallwitness}. It is verified by evaluating the fixed fibre formulas, which takes polynomial time in the lengths of the integers.
\end{proof}

\subsection{Cores}

\begin{lemma}\label{lem:endodecide}
For a family $e=(e_j)$ of maps $e_j\colon E_j\to E_j$, let $\hat e$ be the identity on the integer sorts and $e_j$ on $E_j$. Then $\hat e$ is an endomorphism of $\M$ if and only if, for every relation $R$ and every finite tuple $\eta$, the formula $\varphi_{R,\eta}(x)\wedge\neg\varphi_{R,e(\eta)}(x)$ has no integer solution. This is decidable, and every endomorphism of $\M$ is of the form $\hat e$.
\end{lemma}

\begin{proof}
The condition says $R(\cdot,\eta)\subseteq R(\cdot,e(\eta))$ for all $\eta$, which is preservation of $R$; addition and $1$ are preserved by the identity. Decidability is \cref{lem:booleanlinear}, and the last statement is \cref{lem:endoid}.
\end{proof}

\begin{proposition}[computing the core]\label{prop:core}
Let $\hat e$ be an endomorphism of $\M$ for which $\sum_j\abs{e(E_j)}$ is minimal, and let $\M'$ be the substructure of $\M$ with the integer sorts and the finite sorts $E'_j=e(E_j)$. Then $\M'$ is a template of the class with the fibre presentation $\varphi_{R,\eta}$, $\eta$ ranging over tuples from the sorts $E'_j$; it is homomorphically equivalent to $\M$, so $\CSP(\M')=\CSP(\M)$; and it is a core. It is computable from the fibre presentation of $\M$. If $\M$ contains all finite pins, then $\M'=\M$.
\end{proposition}

\begin{proof}
The fibres of $\M'$ are fibres of $\M$, so $\M'$ is in the class. The map $\hat e\colon\M\to\M'$ and the inclusion $\iota\colon\M'\to\M$ are homomorphisms, and homomorphisms preserve the truth of pp sentences, so both templates have the same yes-instances. If $\hat g$ were a non-injective endomorphism of $\M'$, then $\iota\circ\hat g\circ\hat e$ would be an endomorphism of $\M$ with a smaller total finite image. By \cref{lem:endodecide} the endomorphisms of $\M$ can be enumerated and tested. If $\M$ contains all finite pins, the identity is its only endomorphism.
\end{proof}

\begin{remark}\label{rem:coreidempotent}
If $\M$ is a core and $f$ is a cyclic polymorphism of $\D_N$, then $\upsilon(y)=f(y,\dots,y)$ is an endomorphism of $\D_N$, which is bijective by the first step of the proof of \cref{thm:hardness}; a suitable power of $\upsilon$ is its inverse, and $\upsilon^{-1}\circ f$ is an idempotent cyclic polymorphism. So for cores the word ``idempotent'' in \propQ{} may be dropped when Taylor operations are replaced by cyclic ones.
\end{remark}

\subsection{Hardness}

\begin{theorem}[hardness]\label{thm:hardness}
If $\M$ is a core and does not satisfy \propQ, then $\CSP(\M)$ is $\NP$-complete.
\end{theorem}

\begin{proof}
Membership is \cref{cor:NP}. Fix $N$ such that $\D_N$ has no idempotent Taylor polymorphism, and let $A_1,\dots,A_s$ be the sorts of $\D_N$: $r$ copies of $\Z/N$ and $E_1,\dots,E_t$.

\emph{Step 1: endomorphisms of $\D_N$ are bijective.} By \cref{lem:endoid}, an endomorphism $g$ of $\D_N$ is the identity on the residue sorts. For a basic relation $R$ and a fixed integer tuple $x$, the finite fibre $R(x,-)=\{\eta:(x,\eta)\in R\}$ is pp-definable in $\M$: pin the integer arguments to the entries of $x$ (\cref{lem:samesort}) and quantify them. Reduction modulo $N$ does not change finite coordinates, so $R(x,-)$ is a relation of $\D_N$, and the finite components of $g$ preserve it. Hence $\hat g$ preserves $R$, and it is an endomorphism of $\M$. Since $\M$ is a core, $\hat g$ is injective, so $g$ is bijective.

\emph{Step 2: a finite reduct.} Let $p$ be a prime greater than $\prod_j\abs{A_j}$. There are finitely many sorted unary operations and finitely many sorted idempotent cyclic $p$-ary operations on $A_1,\dots,A_s$. For each non-injective unary one, choose a relation of $\D_N$ that it does not preserve; it exists by Step 1. For each idempotent cyclic $p$-ary one, choose a relation of $\D_N$ that it does not preserve; it exists because the operation is Taylor (\cref{lem:cyclicTaylor}). Let $\D'$ be the finite reduct of $\D_N$ with these relations. All endomorphisms of $\D'$ are injective, and $\D'$ has no idempotent cyclic $p$-ary polymorphism.

\emph{Step 3: one sort.} Let $A=\prod_jA_j$ and let $\mathbb P$ be the structure on $A$ with the cylinders $\widehat\rho$ of the relations $\rho$ of $\D'$ (as in the proof of \cref{lem:cylinder}) and the equivalence relations $\theta_j=\{(a,b):a_j=b_j\}$. A polymorphism of $\mathbb P$ preserves each $\theta_j$, so its $j$-th output coordinate depends only on the $j$-th input coordinates and defines an operation $g_j$ on $A_j$; the family $(g_j)$ preserves every $\rho$, since tuples of $\rho$ lift to tuples of $\widehat\rho$ (the sorts are nonempty). Conversely a sorted polymorphism acts coordinatewise and preserves all cylinders and all $\theta_j$. This correspondence respects idempotence and cyclicity. Hence every endomorphism of $\mathbb P$ is injective, so $\mathbb P$ is a finite core, and $\mathbb P$ has no idempotent cyclic polymorphism of the prime arity $p>\abs A$. If the algebra of idempotent polymorphisms of $\mathbb P$ generated a Taylor variety, \cref{thm:BK} would give it a cyclic term of arity $p$, which would be an idempotent cyclic polymorphism of $\mathbb P$. By the theorem of Bulatov, Jeavons and Krokhin \cite{BulatovJeavonsKrokhin2005} in the form \cite[Theorem~1.4]{BartoKozik2012}, $\CSP(\mathbb P)$ is $\NP$-complete.

\emph{Step 4: reductions.} Given an instance of $\CSP(\mathbb P)$, replace each variable $v$ by sorted variables $v_1,\dots,v_s$, each cylinder constraint by the corresponding constraint of $\D'$ on the relevant coordinates, and each $\theta_j(v,w)$ by $v_j=w_j$; solutions correspond. Given an instance of the sorted problem $\CSP(\D')$, keep the finite variables, let each residue variable become an integer variable of the corresponding sort, and replace each constraint $q_N(S)$, where $S$ has a fixed pp definition in $\M$, by a fresh copy of this definition, linking each integer argument to the shared variable $y$ by the pp-definable congruence $\exists z\,(x-y=Nz)$ and identifying finite arguments with the shared finite variables; equalities between residue variables become the same congruences. A solution in $\M$ reduces to a solution of the sorted instance. Conversely, given a sorted solution, choose integer representatives of the residues; every constraint $q_N(S)$ has a lift in $S$ with these residues and finite values, and these lifts, with their own witnesses, solve the translated instance. Each replacement has constant size, so both reductions are polynomial.
\end{proof}

\subsection{The dichotomy}

\begin{theorem}[effective dichotomy]\label{thm:dichotomy}
Let $\M$ be a template of the class and $\M'$ its core (\cref{prop:core}). If $\M'$ satisfies \propQ, then $\CSP(\M)$ is in $\PT$, and solutions with polynomially many bits can be found in polynomial time. Otherwise $\CSP(\M)$ is $\NP$-complete. Given the fibre presentation of $\M$, it is decidable which case holds.
\end{theorem}

\begin{proof}
$\CSP(\M)=\CSP(\M')$. If $\M'$ satisfies \propQ, apply \cref{thm:decision,thm:search} to $\M'$ (for $r\ge1$) or \cref{prop:finiteonly} (for $r=0$); a solution in $\M'$ is a solution in $\M$ via $\iota$. Otherwise apply \cref{thm:hardness} to $\M'$. The core is computable by \cref{prop:core}, and \propQ{} for $\M'$ is decidable by \cref{thm:criterion} or \cref{prop:finiteonly}.
\end{proof}

For $r=0$ this is the finite-domain dichotomy \cite{Bulatov2017,Zhuk2020} in its algebraic form \cite{BulatovJeavonsKrokhin2005}, and \propQ{} is the existence of an idempotent Taylor polymorphism of the core. We do not claim any complexity bound for deciding \propQ; for finite structures, deciding the existence of Taylor or related polymorphisms is studied in \cite{ChenLarose2017,FreeseValeriote2009,Horowitz2013,KazdaEtAl2020}.

\subsection{Horn templates}

A \emph{Horn clause} is a formula $\neg\varphi_1\vee\dots\vee\neg\varphi_n\vee\varphi_0$ in which $\varphi_1,\dots,\varphi_n$ are affine equations and $\varphi_0$ is an affine equation or an affine congruence; the false equation $1=0$ is allowed as $\varphi_0$, and $n=0$ is allowed. This is the notion of Bodirsky, Martin, Mamino and Mottet \cite[Definition~3]{BodirskyMartinMaminoMottet2018}, there for one sort.

\begin{proposition}[Horn templates]\label{prop:horn}
Let $t=0$ and suppose that every fibre formula $\varphi_R$ is a conjunction of Horn clauses, where the affine forms may involve several integer sorts. Then for every prime $p\nmid m$, the partition with a single block is a block-generic certificate. Hence $\M$ satisfies \propQ{} and $\CSP(\M)$ is in $\PT$.
\end{proposition}

\begin{proof}
With one block, $\ell(z(\gamma))=\sum_i\gamma_i\ell(x^i)$ for every affine form $\ell$. By \cref{lem:generictruth}, at inputs $x^0,\dots,x^{p-1}$ an equation $\ell=0$ is generically true if and only if $\ell(x^i)=0$ for all $i$, and a congruence $\ell\equiv0\pmod d$ is generically true if and only if $\sum_i\ell(x^i)\equiv0\pmod d$; the generic truth value of a Boolean combination is the combination of the generic truth values. Let all $x^i$ satisfy a Horn clause. If some antecedent $\varphi_k$, $k\ge1$, fails at some $x^i$, it is generically false, so the clause is generically true. Otherwise all antecedents hold at all $x^i$, hence so does $\varphi_0$; then $\varphi_0$ is generically true, since $\ell(x^i)=0$ for all $i$ in the case of an equation and $\sum_i\ell(x^i)\equiv0$ in the case of a congruence (and $\varphi_0$ is not the false equation, as $x^0$ satisfies the clause). So every clause, and hence $\varphi_R$, is generically true, which is the certificate condition. Apply \cref{thm:allN,thm:decision}.
\end{proof}

\begin{corollary}\label{cor:hornQ}
Let $r=1$ and $t=0$, so that $\M$ is a finite-signature expansion of $(\Z;+,1)$ by relations first-order definable in $(\Z;+,1)$. If every relation of $\M$ is definable by a conjunction of Horn clauses, then $\M$ satisfies \propQ. If some relation is not, then $\CSP(\M)$ is $\NP$-hard. Consequently, if $\PT\ne\NP$, then $\M$ satisfies \propQ{} if and only if every relation of $\M$ is Horn-definable.
\end{corollary}

\begin{proof}
\propQ{} does not depend on the fibre presentation, so the first statement is \cref{prop:horn}. If some relation is not Horn-definable, $\M$ is a finite-signature first-order reduct of $(\Z;+,1)$ containing $+$, and it is a core since its only endomorphism is the identity (\cref{lem:endoid}); by \cite[Theorem~18]{BodirskyMartinMaminoMottet2018}, $\CSP(\M)$ is $\NP$-hard. If in addition \propQ{} held, \cref{thm:decision} would give $\PT=\NP$.
\end{proof}

The tractability of Horn-definable expansions was proved directly in \cite[Proposition~21 and Theorem~22]{BodirskyMartinMaminoMottet2018}; \cref{prop:horn} recovers it through \propQ. Whether \propQ{} implies Horn-definability without complexity assumptions, by an algebraic argument, is open (\cref{prob:hornQ}). In the presence of finite sorts, a template whose fibres are all Horn need not have a shared-coefficient certificate, even if it satisfies \propQ: in the template $\cC$ of \cref{thm:counterexample} every fibre is a Horn formula, but a finite label chooses between them.

\subsection{Proofs of the main theorems}\label{sec:mainproofs}

We collect the proofs of the theorems stated in the introduction.

\begin{proof}[Proof of \cref{thm:A}]
Part (i) is \cref{lem:coset,lem:hypercover}, part (ii) is \cref{cor:producthull} together with \cref{lem:splitting}, and part (iii) is \cref{thm:necessity}; the existence of the polymorphisms for all primes $p>m^r\prod_j\abs{E_j}$ is the first step of the proof of \cref{cor:anyprime}.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
(i)$\Rightarrow$(iii) is \cref{cor:anyprime}, (iii)$\Rightarrow$(ii) is the special case $\Pi=\Pi_*$, $q=p_0$, and (ii)$\Rightarrow$(i) is \cref{thm:allN}. Decidability of the certificate condition is \cref{cor:certtest}, decidability of \propQ{} is \cref{thm:criterion}, and the statements on $\Pi_*$ are \cref{thm:finest}.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}]
For $r\ge1$ this is \cref{thm:decision,thm:search,cor:pins}. For $r=0$ the template is finite; \cref{prop:finiteonly} gives the decision procedure, and solutions are constructed by the self-reduction of \cref{prop:fixedsolver}; prescribed values are finite pins.
\end{proof}

\begin{proof}[Proof of \cref{thm:D}]
The data $u$, $B$ and the solutions $x_0,\dots,x_d$ are computed by \cref{alg:main} and \cref{thm:affinebasis} in polynomial time. The hull statements are \cref{thm:affinebasis,thm:convex}, the equality test is \cref{thm:equality}, the objective trichotomy is \cref{thm:objective}, and the last statement is \cref{cor:rigidity}.
\end{proof}

\begin{proof}[Proof of \cref{thm:E}]
Part (i) is \cref{thm:smallwitness,cor:NP}, part (ii) is \cref{prop:core}, and part (iii) and decidability are \cref{thm:dichotomy}. A template with all finite pins is its own core by \cref{prop:core}.
\end{proof}

\begin{proof}[Proof of \cref{thm:F}]
The template $\cC$ of \cref{def:C} is a core, satisfies \propQ{} and has a polynomial-time problem by \cref{prop:Ccert}, and has no shared-coefficient certificate by \cref{thm:counterexample}.
\end{proof}

\section{Examples and computations}\label{sec:examples}

\subsection{Two independent sorts}

\begin{definition}\label{def:C}
The template $\cC$ has integer sorts $A$ and $B$, each a copy of $\Z$ with addition and $1$, the finite sort $F=\{a,b,\ast\}$ with its three singletons, and one relation $R\subseteq A\times B\times F$ with the fibres
\[
R(\cdot,a)=\{(0,0)\},\qquad R(\cdot,b)=\{(1,1)\},\qquad R(\cdot,\ast)=\{(x,y)\in\Z^2:x-y\ne0\}.
\]
The period is $m=2$, and $K=m^2\abs F=12$, so $p_0=13$.
\end{definition}

The form $x-y$ in the third fibre is external: no relation between $A$ and $B$ other than $R$ is present. Since $\cC$ contains all finite pins and its integer endomorphisms are identities (\cref{lem:endoid}), $\cC$ is a core.

Let $\vee$ be the operation on $F$ that returns $a$ if all arguments are $a$, $b$ if all arguments are $b$, and $\ast$ otherwise; for every arity it is idempotent and cyclic, indeed totally symmetric.

\begin{proposition}\label{prop:Ccert}
For every odd prime $p$, $(\{\{A\},\{B\}\},p,\vee)$ is a block-generic certificate for $\cC$. Hence $\cC$ satisfies \propQ{} and $\CSP(\cC)$ is in $\PT$.
\end{proposition}

\begin{proof}
Addition, the pins $1$ and the finite pins are preserved for all coefficients. Let $(x^i,y^i,\lambda^i)\in R$, $i<p$, and $\lambda^*=\vee(\lambda^0,\dots,\lambda^{p-1})$. If $\lambda^*=a$, all inputs are $(0,0,a)$ and the combination is $(0,0)$; similarly for $b$. If $\lambda^*=\ast$, we must show that $\delta(\gamma)=\sum_i\gamma^A_ix^i-\sum_i\gamma^B_iy^i$ is not identically zero on $W$. If it were, varying $\gamma^A$ within its sum-one hyperplane would force all $x^i$ to be equal, say to $s$, varying $\gamma^B$ would force all $y^i$ equal to some $s'$, and then $\delta=s-s'=0$. So every input would be $(s,s,\lambda^i)$, which lies in $R$ only for $s=0$, $\lambda^i=a$ or $s=1$, $\lambda^i=b$; in both cases all labels would agree and $\lambda^*\ne\ast$. Hence $\delta\ne0$ generically. \Cref{thm:allN,thm:decision} complete the proof.
\end{proof}

\begin{remark}\label{rem:Cexplicit}
The proof of \cref{thm:allN}(i) gives explicit polymorphisms: for $N$ odd and any odd prime $p\nmid N$, the $p$-mean on $\Z/N$ with $\vee$ on $F$. There is also a uniform family that avoids primes: for every $N\ge1$ the $(N+1)$-ary operation acting by $\sum_iu_i$ on $\Z/N$ (all coefficients $\equiv1$) and by $\vee$ on $F$ is an idempotent cyclic polymorphism of $\D_N$. The proof is that of \cref{prop:Ccert,lem:ppextension} with the coefficient lattice $\{\gamma\in\Z^{N+1}:\sum_i\gamma_i=1,\ \gamma_i\equiv1\pmod N\}$, which is full in the sum-one hyperplane since it contains $(1-N,1,\dots,1)$ and is invariant under adding $N(e_i-e_0)$.
\end{remark}

\begin{example}[the construction of \cref{thm:necessity} for $\cC$]\label{ex:necessityC}
Let $p=3$. By \cref{rem:Cexplicit} with $N=m=2$, the operation $f$ that acts by $u_0+u_1+u_2$ on $\Z/2$ and by $\vee$ on $F$ is an idempotent cyclic polymorphism of $\D_2$; on $\Z/2$ it is the $3$-mean, since $3^{-1}\equiv1\pmod2$. Take the tuples $(x^0,y^0,\lambda^0)=(0,0,a)$, $(x^1,y^1,\lambda^1)=(1,1,b)$ and $(x^2,y^2,\lambda^2)=(2,5,\ast)$ of $R$. Then $\eta^*=\vee(a,b,\ast)=\ast$ and $r^*=(0+1+2,\ 0+1+5)\bmod2=(1,0)$. The block hulls are $H_A=\aff_\Q\{0,1,2\}=\Q$ and $H_B=\aff_\Q\{0,1,5\}=\Q$, so the set of the proof is
\[
S=\{(x,y)\in\Z^2:\ x\ne y,\ x\equiv1,\ y\equiv0\pmod2\}.
\]
In the pp diagram, the coefficient vectors $\gamma^A=\gamma^B=(1,1,-1)$ have entries $\equiv3^{-1}\pmod2$ and sum $1$, and, writing $\gamma$ for this common vector, they give the three cyclically shifted combinations
\begin{align*}
Y_0&=(\gamma_0x^0+\gamma_1x^1+\gamma_2x^2,\ \gamma_0y^0+\gamma_1y^1+\gamma_2y^2)=(0+1-2,\ 0+1-5)=(-1,-4),\\
Y_1&=(\gamma_0x^1+\gamma_1x^2+\gamma_2x^0,\ \gamma_0y^1+\gamma_1y^2+\gamma_2y^0)=(1+2-0,\ 1+5-0)=(3,6),\\
Y_2&=(\gamma_0x^2+\gamma_1x^0+\gamma_2x^1,\ \gamma_0y^2+\gamma_1y^0+\gamma_2y^1)=(2+0-1,\ 5+0-1)=(1,4),
\end{align*}
which lie in $S$ with $\theta_j=\ast$, as the lifting argument predicts; the argument only asserts that some lift exists, and here one can be written down. For the generic part, $\Phi(\gamma)=(\gamma^A_1+2\gamma^A_2,\ \gamma^B_1+5\gamma^B_2)$ in the coordinates $\gamma^A_0,\gamma^A_1,\gamma^A_2,\gamma^B_0,\gamma^B_1,\gamma^B_2$ with $\sum_i\gamma^A_i=\sum_i\gamma^B_i=1$. The only form to avoid is $h=x-y$, and
\[
h\circ\Phi(\gamma)=\gamma^A_1+2\gamma^A_2-\gamma^B_1-5\gamma^B_2
\]
is a nonzero affine function on $W_{\Pi_*,3}$. Every permitted $\gamma$ off its zero set gives a tuple $(\Phi(\gamma),\ast)\in R$ with residues $r^*$. For these particular inputs even a shared vector $\gamma^A=\gamma^B=\gamma$ would do, since then $h\circ\Phi=-3\gamma_2$; the failure of shared coefficients needs the special inputs of \cref{thm:counterexample}.
\end{example}

\begin{example}[the test of \cref{cor:certtest} for $\cC$]\label{ex:certtestC}
For the relation $R$ of $\cC$ and the partition $\Pi=\{\{A\},\{B\}\}$, the form $\ell=x-y$ has the block parts $L_A(x)=x$ and $L_B(y)=-y$. For finite inputs $\lambda^0,\dots,\lambda^{p-1}$ with $\vee(\lambda)=\ast$, the generic formula is
\[
\Gen_{\Pi,p}(\varphi_{R,\ast})=\neg\Bigl(x^0=y^0\ \wedge\ \bigwedge_{i\ge1}x^i=x^0\ \wedge\ \bigwedge_{i\ge1}y^i=y^0\Bigr),
\]
and the sentence \eqref{eq:certsentence} says that inputs from the fibres $R(\cdot,\lambda^i)$ are never all equal to one pair $(s,s)$, which holds because the labels are not all equal. For $\vee(\lambda)=a$ all $\lambda^i=a$, and $\Gen(\varphi_{R,a})$ is $x^0=0\wedge\bigwedge_ix^i=x^0\wedge y^0=0\wedge\bigwedge_iy^i=y^0$, implied by the hypotheses; label $b$ is similar. For the single block $\{A,B\}$, the replacement of $x-y=0$ is instead $x^0-y^0=0\wedge\bigwedge_{i\ge1}(x^i-y^i)=(x^0-y^0)$, that is, $x^i=y^i$ for all $i$, and the sentence for the labels $(a,b,\dots,b)$ with $\vee=\ast$ is refuted by $x^0=y^0=0$ and $x^i=y^i=1$. These are the computations behind \cref{prop:Ccert,thm:counterexample}, carried out by the procedure of \cref{cor:certtest}.
\end{example}

\begin{theorem}[no shared coefficients]\label{thm:counterexample}
For every integer $p\ge2$ and every operation $c\colon F^p\to F$, the triple $(\{\{A,B\}\},p,c)$ is not a block-generic certificate for $\cC$. Consequently the blocks of $\cC$ are $\{A\}$ and $\{B\}$, and the identity relation between $A$ and $B$ is not pp-definable in $\cC$.
\end{theorem}

\begin{proof}
Take the inputs $(0,0,a)$ and $p-1$ copies of $(1,1,b)$, and let $\lambda^*=c(a,b,\dots,b)$. With one shared coefficient vector the integer output is $x=y=\sum_{i\ge1}\gamma_i=1-\gamma_0$ for every $\gamma$. If $\lambda^*=\ast$, the output never lies in $R$. If $\lambda^*=a$, it lies in $R$ only on the proper hyperplane $\gamma_0=1$; if $\lambda^*=b$, only on $\gamma_0=0$. In each case the certificate condition fails, since permitted $\gamma$ outside any finite family of proper hyperplanes exist (\cref{lem:coeffs,lem:polyavoid}). By \cref{thm:finest}, $\Pi_*$ is the finest partition admitting a certificate, which is $\{\{A\},\{B\}\}$ by \cref{prop:Ccert} and the first statement. Directly: if $E_{AB}$ were pp-definable, then $\exists y,\lambda\,(R(x,y,\lambda)\wedge E_{AB}(x,y))$ would define $\{0,1\}\subseteq A$, which is covered by the hyperplanes $x=0$ and $x=1$ but contained in neither, contradicting \cref{lem:hypercover}.
\end{proof}

In \cref{thm:counterexample} the coefficients need not be permitted, $c$ need not be idempotent or cyclic, and $p$ need not be prime: no operation on the labels can compensate for the shared coefficients.

\begin{remark}[zero patterns]\label{rem:zeropatterns}
The failure has a finite combinatorial shadow. With shared coefficients, $\ell(z(\gamma))=\sum_i\gamma_i\ell(x^i)$ for every affine form $\ell$, and on the sum-one hyperplane this vanishes identically if and only if $\ell(x^i)=0$ for all $i$. So the \emph{nonvanishing pattern} of a list of forms at a generic output is the coordinatewise OR of the input patterns. For the forms $(x-y,\ x,\ x-1)$ the patterns realised by tuples of $R$ are $001$ (label $a$), $010$ (label $b$), and $101$, $110$, $111$ (label $\ast$ with $x=0$, $x=1$, and otherwise). This set is not closed under OR: $001\vee010=011$ describes points with $x=y\notin\{0,1\}$, and no label admits them. Independent coefficients break the OR rule, because on different blocks the forms $x$ and $y$ are combined with different weights, and the pattern of $x-y$ is no longer determined by the input patterns.
\end{remark}
The general algorithm is not needed for $\cC$: a direct procedure propagates forced labels. It confirms \cref{prop:Ccert} without certificates and shows where the independence of the sorts enters.

\begin{proposition}[a direct algorithm for $\cC$]\label{prop:Cdirect}
Given an instance of $\CSP(\cC)$, let $\cE_A$ and $\cE_B$ be its arithmetic atoms in the variables of sort $A$ and of sort $B$. Call a label variable \emph{fixed} if it is pinned, and for a fixed variable with value $a$ (resp.\ $b$) add the equations $x=0$, $y=0$ (resp.\ $x=1$, $y=1$) to $\cE_A$ and $\cE_B$ for every atom $R(x,y,\lambda)$ with this label variable $\lambda$. Then repeat:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item If $\cE_A$ or $\cE_B$ has no integer solution, reject. Let $L_A$, $L_B$ be their rational solution spaces.
\item If some atom $R(x,y,\lambda)$ whose label variable $\lambda$ is not fixed, or is fixed with value $\ast$, has $x$ constant on $L_A$ and $y$ constant on $L_B$ with a common value $c$, then: if $\lambda$ is fixed, reject; if $\lambda$ is not fixed and $c\in\{0,1\}$, fix $\lambda$ to $a$ (if $c=0$) or $b$ (if $c=1$), add the corresponding equations for all atoms with label variable $\lambda$, and return to \textup{(1)}; if $\lambda$ is not fixed and $c\notin\{0,1\}$, reject.
\item Otherwise give every label variable that is not fixed the value $\ast$, and return an integer point of $L_A\times L_B$ at which $x-y\ne0$ for every atom $R(x,y,\lambda)$ whose label value is $\ast$.
\end{enumerate}
This procedure decides $\CSP(\cC)$, and computes a solution with polynomially many bits, in polynomial time.
\end{proposition}

\begin{proof}
We show that every solution of the instance satisfies all equations in $\cE_A\cup\cE_B$ and gives every fixed label variable its fixed value. This holds initially. In step (2) all solutions lie in $L_A\times L_B$, so each of them has $x=y=c$; since $R(\cdot,\ast)$ requires $x\ne y$, the value of $\lambda$ is $a$ with $c=0$ or $b$ with $c=1$. If $\lambda$ is fixed to $\ast$ or $c\notin\{0,1\}$, there is no solution; otherwise the value of $\lambda$ is forced, and the added equations hold in every solution. Hence all rejections are correct. Each return to (1) fixes a new label variable, so there are at most as many rounds as label variables, each solving two integer linear systems (\cref{lem:intsys}).

In step (3), let $L_\Z=L_{A,\Z}\times L_{B,\Z}$, which is nonempty by (1) and a full lattice in $L_A\times L_B$. An atom with label value $a$ or $b$ holds on all of $L_\Z$, since its equations are in $\cE_A\cup\cE_B$. For an atom with label value $\ast$, the affine function $x-y$ is constant on the product $L_A\times L_B$ only if $x$ is constant on $L_A$ and $y$ is constant on $L_B$, and then the constants differ by step (2). So none of these functions vanishes identically, and \cref{thm:moment} (with $m=1$, $\rho=0$) gives a point of $L_\Z$ avoiding all their zero sets in polynomial time. Together with the label values, it is a solution.
\end{proof}

The procedure uses that $L$ is a product of a space in the $A$-coordinates and a space in the $B$-coordinates, which is invariant (I2) for the blocks $\{A\},\{B\}$. With a single block, the argument would have to consider $x-y$ on spaces such as $\{x=y\}$, where the pattern of \cref{rem:zeropatterns} appears.

\subsection{A run of the algorithm}\label{sec:run}

Consider the instance of $\CSP(\cC)$ with integer variables $x,x'$ of sort $A$, $y$ of sort $B$, label variables $\lambda,\mu$, the pin $\lambda=a$, and the atoms $R(x,y,\lambda)$, $R(x',y,\mu)$. Initially $\cE=\emptyset$, $L=\Q^3$ in the coordinates $(x,x',y)$, $u=0$ and $B=I_3$.

\emph{Round 1.} For the first atom with $\lambda=a$, the equations $x=0$, $y=0$ do not vanish identically on $L$, so $G_1(\bar r,a)$ is false for all $\bar r$ and $F^\gen_L$ is unsatisfiable. The relaxation $F_L$ is satisfiable, for instance by $\bar r=0$, $\mu=a$. The supported set of the first atom is $X_1=\{(0,x',0):x'\in\Z\}$: every $x'$ is compatible with $\mu=\ast$. The only enabled cell of the first atom is $x=0\wedge y=0$, and $H_{1}=\{x=y=0\}=\aff X_1\ne L$. The algorithm adds $x=0$ and $y=0$ to $\cE$.

\emph{Round 2.} Now $L=\{(0,x',0)\}$, $u=0$, $B=e_{x'}$, $d=1$. For the first atom both equations vanish identically on $L$, so $G_1$ holds. For the second atom, $x'=0$ (label $a$) and $x'=1$ (label $b$) do not vanish identically, so $G_2$ fails for $\mu\in\{a,b\}$; for $\mu=\ast$ the form $x'-y=x'$ does not vanish identically, the equation is generically false and its negation generically true. So $F^\gen_L$ is solved by $\bar r=0$, $\mu=\ast$. The only listed form is $x'$; on the curve $x'=0+2s$, $s=0$ is a root and $s=1$ is not. The output is $x=0$, $x'=2$, $y=0$, $\lambda=a$, $\mu=\ast$.

In the notation of \cref{sec:geometry}, $x_0=(0,2,0)$ and $T=1+\abs{x'(x_0)}=3$; the affine basis consists of the solutions with $x'=2$ and $x'=2+Tm=8$, and \cref{lem:threshold} gives the solutions with $x'=2+2t$, $\abs t\ge3$. The affine hull of all solutions is $\{x=y=0\}$; the objective $x'$ is unbounded in both directions, while $x$ and $y$ are forced to $0$.

\emph{Geometric queries.} \Cref{alg:geom} in \cref{app:bounds} answers queries about the solution set from these data. For the rational target $y=(0,\frac53,0)\in L$, the equation $mBc=y-x_0$ reads $2c=\frac53-2$, so $c=-\frac16$, $s=T+\lceil\abs c\rceil=4$, $w=x_0-s\,m\,e_{x'}=(0,-6,0)$, and
\[
\tfrac{23}{24}\,(0,2,0)+\tfrac1{24}\,(0,-6,0)=(0,\tfrac53,0),
\]
a convex combination of two solutions, both with labels $\lambda=a$, $\mu=\ast$. The equation $x+y=0$ is a consequence of the instance, since $x+y$ vanishes at $u$ and on the column of $B$ (\cref{thm:equality}); the equation $x'=2$ is not, and the basis solution $(0,8,0)$ violates it. The objective $x'-5x$ has $a^{\mathsf T}B=1\ne0$, so it is unbounded in both directions, with $v=2e_{x'}$, $p_+=(0,8,0)$ and $p_-=(0,-4,0)$ (\cref{thm:objective}); for the threshold $\theta=100$ the formula of the proof gives $k_+=47$ and the solution $(0,102,0)$, the first point of the progression above $\theta$.

\begin{example}[unsatisfiability after a refinement]\label{ex:run2}
Consider the instance of $\CSP(\cC)$ with integer variables $x,x',o,o_2,o_3$ of sort $A$ and $y,y'$ of sort $B$, label variables $\lambda,\mu$ with the pins $\lambda=a$ and $\mu=b$, the arithmetic atoms $o=1$, $o+o=o_2$, $o_2+o=o_3$, $x+o_3=x'$, and the atoms $R(x,y,\lambda)$ and $R(x',y',\mu)$. It is unsatisfiable, because the pins force $x=0$ and $x'=1$, while $x'=x+3$.

\emph{Round 1.} Here $L$ is defined by $o=1$, $o_2=2$, $o_3=3$ and $x'=x+3$, with parameters $t=(t_1,t_2,t_3)$ for $x$, $y$, $y'$; the column of $t_1$ is $e_x+e_{x'}$, in the block $\{A\}$. The pinned equations $x=0$ and $x'=1$ do not vanish identically on $L$, so $F^\gen_L$ is unsatisfiable. In $F_L$, the first atom requires a $t\equiv\bar r$ with $t_1=t_2=0$, so $\bar r_1=\bar r_2=0$; the second requires $t_1+3=1$ and $t_3=1$, so $\bar r_1=0$ and $\bar r_3=1$. These are compatible, so $F_L$ is satisfiable by $\bar r=(0,0,1)$: modulo $m=2$ the offset $3$ cannot be distinguished from $1$. The supported set of the first atom lies in $\{x=y=0\}$, its only enabled cell, and the algorithm adds $x=0$ and $y=0$.

\emph{Round 2.} Now $L$ is the line $x=0$, $x'=3$, $y=0$ with parameter $y'$. The first atom holds identically. For the second, $x'-1=2$ is a nonzero constant on $L$, so $G_2$ fails and $F^\gen_L$ is unsatisfiable; moreover the cell $x'=1\wedge y'=1$ has no integer point on $L$, so $P_2$ is empty and $F_L$ is unsatisfiable. The algorithm reports \emph{unsatisfiable} in step~4 of the second round.

If the atom $x+o_3=x'$ is replaced by $x+o_2=x'$, so that $x'=x+2$, then the second atom requires $\bar r_1=1$, the relaxation $F_L$ is unsatisfiable already in round 1, and no refinement takes place. Our implementation (\cref{sec:computations}) reproduces both runs.
\end{example}

\subsection{Further examples}

\begin{example}[a two-point set]\label{ex:zeroone}
Let $\M=(\Z;+,1,U)$ with $U=\{0,1\}$, presented by $x=0\vee x=1$. It is a core with $t=0$. \propQ{} fails by \cref{lem:hypercover}, and $\CSP(\M)$ is $\NP$-complete by \cref{thm:hardness}; directly, $U(x)\wedge U(y)\wedge U(z)\wedge x+y+z=1$ expresses the one-in-three condition, whose satisfiability problem is $\NP$-complete by Schaefer's theorem \cite{Schaefer1978}. For the instance $U(x)$ the state $L=\Q$ is stable, since $X=\{0,1\}$ has affine hull $L$, but $F^\gen_L$ is unsatisfiable: both equations are generically false. Thus \cref{thm:stable} fails without \propQ, and the algorithm would not conclude.
\end{example}
\begin{example}[a finite image with only projections]\label{ex:D3}
For the template $(\Z;+,1,\{0,1\})$ of \cref{ex:zeroone}, the image $\D_3$ contains the addition graph of $\Z/3$, the singleton $\{1\}$ and the set $\{0,1\}\subseteq\Z/3$. Let $f$ be a $k$-ary operation on $\Z/3$ preserving these three relations. Preservation of the addition graph means $f(u+v)=f(u)+f(v)$, so $f(u)=\sum_ia_iu_i$ with $a_i=f(e_i)$. Preservation of $\{1\}$ gives $\sum_ia_i=1$. Preservation of $\{0,1\}$ gives $a_i\in\{0,1\}$ and $a_i+a_j\in\{0,1\}$ for $i\ne j$, so at most one $a_i$ equals $1$; with the sum, exactly one does, and $f$ is a projection. Projections are not Taylor operations on a set with more than one element, so $\D_3$ has no Taylor polymorphism and \propQ{} fails, directly from the definition and without \cref{lem:hypercover}. The image $\D_2$ has no Taylor polymorphism either. It contains the image of the pp-definable set $\{(x,y,z)\in\{0,1\}^3:x+y+z=1\}$, which is the one-in-three relation $T$ on $\Z/2$, and the singleton $\{0\}$, defined by $z+z=z$. Let $f$ be a $k$-ary polymorphism of these two relations and write $\chi_S$ for the indicator vector of a set $S$ of argument places. Applying $f$ to the three columns of a matrix whose rows lie in $T$ shows $f(\chi_S)+f(\chi_{S'})+f(\chi_{S''})=1$ for every partition of the argument places into $S,S',S''$. Since $f(\chi_\emptyset)=0$, this gives $f(\chi_S)+f(\chi_{S'})=1$ for complementary sets and then $f(\chi_{S\cup S'})=f(\chi_S)+f(\chi_{S'})$ for disjoint sets. So $f(\chi_S)=1$ exactly when $S$ contains one fixed place $i$, and $f$ is the $i$-th projection. A computer check confirmed the count of polymorphisms of the reduct of $\D_3$ for arities up to $6$ (\cref{app:computations}).
\end{example}

\begin{example}[signs]\label{ex:pm}
Let $\M=(\Z;+,1,R_\pm)$ with $R_\pm=\{(x,y):x=y\vee x=-y\}$. Then $\exists y\,(y=1\wedge R_\pm(x,y))$ defines $\{1,-1\}$, so \propQ{} fails by \cref{cor:rigidity}, and $\CSP(\M)$ is $\NP$-complete. Directly: for $a,b,c\in\{\pm1\}$, $a+b+c=-1$ holds if and only if exactly one of them is $1$, which again encodes one-in-three satisfiability. The relation $R_\pm$ is not Horn-definable, in accordance with \cref{cor:hornQ}.
\end{example}

\begin{example}[disequality]\label{ex:neq}
In $(\Z;+,1,\ne)$ the fibre $\neg(x-y=0)$ is the Horn clause $\neg(x-y=0)\vee(1=0)$, so \cref{prop:horn} applies: the single-block $p$-means form a certificate for every odd prime $p$, \propQ{} holds, and the problem is in $\PT$. This is the classical fact that systems of linear equations and disequations over $\Z$ are decided by computing the integer solution lattice and testing the disequations for identical vanishing (\cref{lem:conjunction}).
\end{example}

\begin{example}[labels and parities]\label{ex:parity}
Let $\M$ have one integer sort, two finite sorts $\Lambda=\{0,1\}$ and $M=\{0,1\}$ with their singletons, and two relations: $E(x,y,\lambda)$ with fibres $x=y$ for $\lambda=0$ and $x\ne y$ for $\lambda=1$, and $P(x,\mu)$ with fibre $x\equiv\mu\pmod2$. For every odd prime $p$, let $c$ act on $\Lambda$ by the $p$-ary OR and on $M$ by the $p$-ary sum modulo $2$; both are idempotent and cyclic since $p$ is odd. Then $(\{\{\Z\}\},p,c)$ is a certificate: for $P$, $\sum_i\gamma_ix^i\equiv p^{-1}\sum_ix^i\equiv\sum_i\mu^i\pmod2$; for $E$ with output label $1$ some input has $x^i\ne y^i$, and $\sum_i\gamma_i(x^i-y^i)$ is generically nonzero, since on the sum-one hyperplane it is either nonconstant or equal to the common nonzero value of the differences. So \propQ{} holds. The finite sort $M$ records the residue of an integer modulo $2$, a simple form of torsion; the labels in $\Lambda$ select between affine conditions.
\end{example}

\begin{example}[linked sorts]\label{ex:linked}
Let $\M$ have integer sorts $A$ and $B$ and one relation $D\subseteq A\times B\times A$ with fibre $x-y-z=0$. Then $\exists z,o\,(D(x,y,z)\wedge z+o=o\wedge o=1)$ defines the identity between $A$ and $B$, so $A$ and $B$ form one block. Every fibre is a Horn clause, and \cref{prop:horn} applies. Whether an external form such as $x-y$ links two sorts is therefore not visible in a single fibre; it depends on the whole template, and \cref{thm:finest} decides it.
\end{example}

\begin{example}[labels act as disjunctions]\label{ex:labeldisj}
Let $\M$ have one integer sort, the finite sort $\{a,b\}$, and the relation $R(x,\lambda)$ with fibres $x=0$ for $\lambda=a$ and $x=1$ for $\lambda=b$. Every fibre is a Horn formula, but $\exists\lambda\,R(x,\lambda)$ defines $\{0,1\}$, so \propQ{} fails by \cref{lem:hypercover}. The template is a core: an endomorphism $\hat e$ must satisfy $R(\cdot,a)\subseteq R(\cdot,e(a))$, so $e(a)=a$, and similarly $e(b)=b$. By \cref{thm:hardness}, $\CSP(\M)$ is $\NP$-complete. So Horn fibres do not suffice for \propQ{} in the presence of finite sorts. In $\cC$ the third label prevents such a definition: $\exists y,\lambda\,R(x,y,\lambda)$ defines all of $A$, since $(x,y,\ast)\in R$ whenever $y\ne x$.
\end{example}

\begin{example}[the actual image is needed]\label{ex:actualimage}
Let $\M=(\Z;+,1,R)$ where $R$ is presented by $x-y=0\wedge(x\equiv0\vee y\equiv0\pmod2)$, and consider an instance with atoms $x+z=y$, $z+o=o$, $o=1$ and $R(x,y)$, so that $L$ forces $z=0$ and $x=y$. Here $m=2$ and $p_0=3$, and the $3$-mean on $\Z/2$ is the sum. The local residues $(x,y)\bmod2$ of points of $L$ form the actual image $\{00,11\}$. Without the image restriction, the generic table would be $\{00,01,10\}$ (the equation holds identically on $L$, and the congruence condition excludes only $11$), and applying the $3$-mean to $01$, $10$, $00$ gives $11$, which is not in it. The restricted table $\{00\}$ is preserved.
\end{example}

\Cref{tab:examples} summarises the examples.

\begin{table}[ht]
\centering
\small
\begin{tabular}{llll}
\toprule
template & \propQ & blocks & complexity\\
\midrule
$\cC$ (\cref{def:C}) & yes & $\{A\},\{B\}$ & $\PT$; no shared certificate\\
$(\Z;+,1,\ne)$ (\cref{ex:neq}) & yes & one & $\PT$\\
labels and parities (\cref{ex:parity}) & yes & one & $\PT$\\
linked sorts (\cref{ex:linked}) & yes & $\{A,B\}$ & $\PT$\\
$x=y$, parity condition (\cref{ex:actualimage}) & yes & one & $\PT$\\
$(\Z;+,1,\{0,1\})$ (\cref{ex:zeroone}) & no & one & $\NP$-complete\\
$(\Z;+,1,R_\pm)$ (\cref{ex:pm}) & no & one & $\NP$-complete\\
labels as disjunctions (\cref{ex:labeldisj}) & no & one & $\NP$-complete\\
\bottomrule
\end{tabular}
\caption{The examples of \cref{sec:examples}.}
\label{tab:examples}
\end{table}

\subsection{Computations}\label{sec:computations}

We checked several statements of this paper by exact integer computations written for this purpose in Python. They are consistency checks, not parts of the proofs.

\paragraph{Avoidance.} We implemented the search of \cref{thm:moment} and tested it on ten hand-made cases with expected outputs prepared in advance: dimension zero, no forms, nonzero constant forms, a form vanishing identically on the residue class, a case where the first candidates are all roots, a case showing that the curve must start at $s^1$ (\cref{rem:curvestart}), coefficients with about one hundred decimal digits, a cancellation case, a zero form in dimension zero and an empty ambient coordinate space. All outputs agreed, including the reports of identical vanishing. A random test with $20000$ cases confirmed that every returned point avoids all forms; the largest parameter used was $s=4$.

\paragraph{The algorithm.} We implemented \cref{alg:main} for small instances: exact parametrisations, exact residue images of cells (\cref{lem:cellimage}), the relaxation $F_L$, enabled cells and refinement, the generic tables of \cref{lem:Gaeval} and the witness of \cref{thm:witness}. The finite instances were solved by exhaustive search instead of the polynomial solver of \cref{prop:fixedsolver}. On every accepted instance the program verified that the witness is a solution, that the $d+1$ points of \cref{thm:affinebasis} and the points $x_0\pm(T+k)mB_i$, $k=0,1,2$, are solutions, and, for instances with at most four integer variables, that every solution with integers in $[-3,3]$ lies in the final space $L$. The assertions that some enabled cell has the full supported hull (\cref{lem:fullcell}) and that $L$ remains a product over the blocks (invariant (I2)) were checked in every round. The answers were compared with an exact exponential decision procedure that enumerates finite assignments and cells and decides each conjunction by \cref{lem:conjunction}. Random instances were drawn as follows: for $\cC$, one to three variables of each integer sort, one to three label variables, one to four $R$-atoms, random label pins, and up to four arithmetic atoms (addition within a sort, integer constants in $\{-1,0,1,2\}$ and typed equalities); for the template of \cref{ex:parity}, two to four integer variables, one to four atoms, shared label variables and random pins; for the template of \cref{ex:zeroone}, one to three variables and one to three atoms. \Cref{tab:proto} summarises the results.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lrrrrrrr}
\toprule
template & runs & sat & unsat & wrong & stuck & refin. & checked\\
\midrule
$\cC$ (\cref{def:C}) & 500 & 403 & 97 & 0 & 0 & 103 & 173948\\
\cref{ex:parity} & 500 & 331 & 169 & 0 & 0 & 46 & 76002\\
\cref{ex:zeroone} (\propQ{} fails) & 200 & 72 & 55 & 0 & 73 & 5 & 110\\
\bottomrule
\end{tabular}
\caption{Prototype runs of \cref{alg:main}. ``Wrong'' counts answers differing from the exact decision procedure; ``stuck'' counts runs ending in a stable state with unsatisfiable $F^\gen_L$. ``Refin.'' is the total number of refinement steps on satisfiable instances; the largest parameter dimension at acceptance was $6$ for $\cC$, $4$ for \cref{ex:parity} and $1$ for \cref{ex:zeroone}. ``Checked'' counts solutions in the box $[-3,3]^n$ verified to lie in the final space $L$.}
\label{tab:proto}
\end{table}

For the template of \cref{ex:zeroone}, $73$ of the $200$ runs ended in a stable state with unsatisfiable $F^\gen_L$, as predicted by \cref{ex:zeroone}; on the other runs the answers were correct, which shows that failure of \propQ{} does not make the algorithm wrong on every instance, only incomplete.

\paragraph{Further checks.} \Cref{app:computations} reports checks of the grid avoidance of \cref{prop:grid}, of the geometric queries of \cref{alg:geom}, of the run of \cref{ex:run2}, exhaustive certificate checks for $\cC$, circulant determinants prime by prime, and the polymorphisms of \cref{ex:D3}.

\paragraph{Certificates for $\cC$.} For $p\in\{3,5,7,13\}$ we drew $20000$ random lists of $p$ tuples of $R$ (labels with probabilities $\frac14,\frac14,\frac12$, and for label $\ast$ integers in $[-3,3]$) and evaluated the exact generic truth formula of \cref{lem:generictruth} for the partitions $\{\{A\},\{B\}\}$ and $\{\{A,B\}\}$ with the operation $\vee$. The independent partition never failed, in accordance with \cref{prop:Ccert}; the shared partition failed $1832$, $575$, $139$ and $4$ times respectively, and failed for the family of \cref{thm:counterexample} for every $p$. The decreasing failure rate reflects only the decreasing probability that random inputs have the special form; \cref{thm:counterexample} shows that failures exist for every $p$.

\paragraph{Circulants.} For $p\in\{2,3,5,7,11,13\}$ we computed the determinants of $1489$ circulant matrices $G(P)$ with integer coefficient vectors of sum $1$; all were $\equiv1\pmod p$, as the proof of \cref{lem:circulant} predicts. For the prime powers $4,8,9$, an exhaustive search over small coefficients and $200$ random coefficient vectors each produced only nonsingular circulants, and the vectors $(1,-1,1,0,0,0)$, $(1,-1,1,-1,1,0,0,0,0,0)$ and $(1,0,-1,0,1,0,\dots,0)$ of $\Phi_6$, $\Phi_{10}$ and $\Phi_{12}$ gave singular circulants of sizes $6$, $10$ and $12$ (\cref{rem:circulant}).

\section{Relation to other classifications}\label{sec:related}

We compare our results with known classifications and point out which parts of the arguments depend on the integer sorts. Throughout, ``our class'' means the templates of \cref{def:template}.

\subsection{Finite templates}

For $r=0$ all finite images $\D_N$ coincide with the structure of all pp-definable relations of $\M$, and \propQ{} says that $\M$ has an idempotent Taylor polymorphism (\cref{prop:finiteonly}). For a finite template with all singletons, the existence of an idempotent Taylor polymorphism is equivalent to the existence of a polymorphism satisfying the $6$-ary identity of Siggers \cite{Siggers2010}, or the $4$-ary identity of Kearnes, Markovi\'c and McKenzie \cite{KearnesMarkovicMcKenzie2014}, and is therefore decidable by a finite search; for the complexity of this meta-problem see \cite{ChenLarose2017,FreeseValeriote2009,Horowitz2013,KazdaEtAl2020}. \Cref{thm:dichotomy} restricted to $r=0$ is the finite-domain dichotomy of Bulatov and Zhuk \cite{Bulatov2017,Zhuk2020} in the algebraic form conjectured by Bulatov, Jeavons and Krokhin \cite{BulatovJeavonsKrokhin2005}.

Our proofs use the finite-domain theory in both directions and do not give a new proof of it. The tractable half of \cref{thm:E} calls a finite-domain algorithm for one fixed finite language (\cref{prop:fixedsolver}), and the hard half reduces from a finite structure without Taylor polymorphisms (\cref{thm:hardness}, Step~3). \Cref{thm:E} should therefore be read as a reduction of the classification of our class to the finite case, with one additional ingredient that has no finite counterpart: the integer geometry of \cref{sec:arith,sec:Qpp}, which decides when the finite images may be used at all. The many-sorted formalism goes back to Bulatov and Jeavons \cite{BulatovJeavons2003}; the passage to one sort through cylinders and the equivalence relations $\theta_j$ (\cref{lem:cylinder} and Step~3 of the proof of \cref{thm:hardness}) is the standard one.

For finite templates, Taylor polymorphisms are polymorphisms of the template itself, and a finite template with an idempotent Taylor polymorphism has an idempotent cyclic polymorphism of every prime arity larger than its domain \cite[Theorem~4.1]{BartoKozik2012}. In our class the analogue fails at the level of the template: the template $(\Z;+,1,\ne)$ is tractable but has only projections as polymorphisms (\cref{sec:intro}, ``Why finite images''). The block-generic certificates of \cref{def:certificate} take over the role of cyclic polymorphisms. They are operations defined on tuples only outside finitely many hyperplanes that depend on the tuples, and \cref{thm:allN} shows that they induce genuine cyclic polymorphisms on every finite image.

\subsection{One integer sort}

For $r=1$ and $t=0$, our class consists of the finite-signature expansions of $(\Z;+,1)$ by first-order definable relations (\cref{rem:qe}). It is a subclass of the class treated by Bodirsky, Martin, Mamino and Mottet \cite{BodirskyMartinMaminoMottet2018}, who consider first-order reducts of $(\Z;+,1)$ that contain $+$ but not necessarily the constant $1$. Their classification has two halves. If a core contains a relation that is not Horn-definable, its problem is $\NP$-hard \cite[Theorem~18]{BodirskyMartinMaminoMottet2018}; the proof constructs from a non-Horn clause a uniformly pp-definable family of relations and reduces from a hard problem. Conversely, if all relations have quantifier-free Horn definitions, satisfiability of a conjunction of Horn clauses with parameters in binary is decided in polynomial time \cite[Proposition~21 and Theorem~22]{BodirskyMartinMaminoMottet2018}, by combining the polynomial algorithm for linear Diophantine equations with rank computations over $\Q$.

In the presence of the constant $1$, all integer endomorphisms are identities (\cref{lem:endoid}), and the core computation of \cite{BodirskyMartinMaminoMottet2018}, which must deal with endomorphisms $x\mapsto\lambda x$, is not needed. For these templates, Horn definability implies \propQ{} (\cref{prop:horn}). The converse holds if $\PT\ne\NP$ (\cref{cor:hornQ}), but we have no direct proof (\cref{conj:horn}). Our algorithm does not use a syntactic normal form: it is uniform over the class, it treats several sorts and finite labels, and it computes the affine hull and the convex hull of the solution set. With finite sorts, Horn fibres no longer suffice for \propQ{} (\cref{ex:labeldisj}), and no syntactic description of \propQ{} is known (\cref{prob:hornQ}).

\subsection{Equality, successor and temporal constraints}

Several classifications concern templates with domain $\Z$ or $\N$ but with fewer arithmetic relations than ours. Bodirsky and K\'ara classified the equality constraint languages, the reducts of $(\N;=)$ \cite{BodirskyKara2008}. Bodirsky, Martin and Mottet, and Bodirsky, Dalmau, Martin, Mottet and Pinsker, studied templates first-order definable in the integers with the successor relation \cite{BodirskyMartinMottet2015,BodirskyEtAl2016distance}, and discrete temporal templates, first-order definable in $(\Z;<)$, were classified in \cite{BodirskyMartinMottet2018}; for dense temporal templates see \cite{BodirskyKara2010}.

The relations of an equality language, and those first-order definable in $(\Z;\mathrm{succ})$, are Boolean combinations of equations $x_i=x_j+k$ by quantifier elimination for these structures, so, on the domain $\Z$, their expansions by $+$ and $1$ belong to our class with $r=1$ and $t=0$. Adding $+$ and $1$ can change the complexity drastically. For example, the relation $D_{01}=\{(x,y):y-x\in\{0,1\}\}$ is first-order definable in $(\Z;\mathrm{succ})$. In the expansion $(\Z;+,1,D_{01})$, the formula $\exists z\,(z+z=z\wedge D_{01}(z,y))$ defines $\{0,1\}$, so \propQ{} fails (\cref{lem:hypercover}), the template is a core (\cref{lem:endoid}), and its problem is $\NP$-complete (\cref{thm:hardness}). The classifications cited above concern templates with many endomorphisms, such as translations, and their tractable cases need not survive the addition of $+$ and $1$. Conversely, our templates contain no order, so the temporal classifications, which are organised around the order, do not apply to them; see \cref{prob:order}.

\subsection{Rational and real arithmetic}

Over the rationals and the reals, Jonsson and Thapper studied semilinear expansions of addition \cite{JonssonThapper2014,JonssonThapper2016}, Bodirsky, Jonsson and von Oertzen studied the role of essential convexity for semilinear and semialgebraic constraints \cite{BodirskyJonssonOertzen2012}, and Bodirsky and Mamino treated tropically convex constraints \cite{BodirskyMamino2018}; see the survey \cite{BodirskyMamino2017}. Over a field there is no torsion, and congruences and the moduli $m$ disappear. \Cref{thm:convex,cor:rigidity} have a convexity flavour as well: under \propQ{}, the real convex hull of every nonempty pp-definable set of integer tuples is an affine space, and every such set with at least two elements contains an infinite arithmetic progression. We do not know a common framework for the integer and the rational results; see \cref{prob:rationals}.

\subsection{Presburger arithmetic and integer programming}

An instance of $\CSP(\M)$ is an existential sentence of Presburger arithmetic of a special form: a conjunction of atoms whose fibre formulas are fixed by the template. Existential Presburger sentences have solutions of polynomial bit length \cite{BoroshTreybig1976,vonzurGathenSieveking1978,Papadimitriou1981}, so their satisfiability problem is in $\NP$, and it is $\NP$-hard already for integer programs \cite{Karp1972}. \Cref{thm:smallwitness} is the corresponding statement for our class, with an elementary proof that uses only the fibre presentation. Within this $\NP$ fragment, \cref{thm:E} draws a structural boundary for tractability. The fragment is far below full Presburger arithmetic, whose decision problem has super-exponential complexity \cite{FischerRabin1998,Oppen1978}, and below the bounded-alternation fragments studied in \cite{Scarpellini1984,Gradel1988,Haase2018}.

Integer programming in fixed dimension is polynomial \cite{Lenstra1983,Kannan1987}. Our instances have unbounded dimension, and tractability comes from the absence of order together with \propQ{}. Two classical tractable cases are special cases of our algorithm: systems of linear equations, solved with Hermite normal forms \cite{KannanBachem1979,ChouCollins1982}, and systems of linear equations and disequations (\cref{lem:conjunction,ex:neq}). Linear optimisation over the solution sets is trivial under \propQ{} (\cref{thm:objective}); with order, already integer programs with two variables per inequality require nontrivial algorithms \cite{HochbaumNaor1994}.

\subsection{Algorithmic techniques}

The algorithm of \cref{sec:algorithm} works with relations whose size grows with the dimension of the current affine space, and it compresses them to tables of bounded arity (\cref{lem:compression,lem:Tgen}). The relations of our templates are themselves given succinctly, by fibre formulas. For finite templates, the effect of succinct representations of relations on the complexity of constraint problems was studied by Chen and Grohe \cite{ChenGrohe2010}. In our setting the template is fixed, and compression is needed only because the instance determines the parametrisation of the current affine space. The restriction of compressed tables to the actual image (\cref{ex:actualimage}) is the point at which the integer structure is visible in the finite problems.

The derandomisation of the avoidance step by the moment curve (\cref{thm:moment}) is an instance of a hitting set for products of affine forms, in the sense of polynomial identity testing \cite{KlivansSpielman2001,KabanetsImpagliazzo2004,ShpilkaYehudayoff2010}. \Cref{prop:grid} in \cref{app:bounds} gives an adaptive alternative with shorter outputs, based on the grid version of the Schwartz--Zippel lemma \cite{Alon1999,AlonFuredi1993}.
\section{Open problems}\label{sec:open}

\paragraph{The complexity of the criterion.} \Cref{thm:criterion} decides \propQ{} by enumerating partitions and cyclic tables of arity $p_0>m^r\prod_j\abs{E_j}$ and deciding finitely many sentences of Presburger type, each with $p_0$ copies of the fibre variables. This is far from efficient.

\begin{problem}\label{prob:complexity}
Determine the complexity of deciding \propQ{} from a fibre presentation. Is it elementary? Is the minimal prime arity of a certificate bounded by a function of $\abs{E_1},\dots,\abs{E_t}$ alone, independently of $m$ and $r$?
\end{problem}

For finite structures, the corresponding meta-problems of deciding the existence of Taylor, weak near-unanimity or cyclic polymorphisms have been studied in \cite{ChenLarose2017,FreeseValeriote2009,Horowitz2013,KazdaEtAl2020}. The integer sorts contribute only the $p$-means, so one may hope that the difficulty is essentially that of the finite part.

\paragraph{Horn definability.} For one integer sort and no finite sorts, \cref{cor:hornQ} shows that \propQ{} coincides with Horn definability unless $\PT=\NP$.

\begin{conjecture}\label{conj:horn}
Let $r=1$ and $t=0$. If $\M$ satisfies \propQ, then every relation of $\M$ is definable by a conjunction of Horn clauses.
\end{conjecture}

\begin{problem}\label{prob:hornQ}
Prove \cref{conj:horn} without complexity-theoretic assumptions, for instance by showing that a non-Horn core relation forces a finite image $\D_N$ without Taylor polymorphisms. More generally, find a syntactic description of \propQ{} for several integer sorts and finite sorts, in the spirit of the Horn characterisation.
\end{problem}

The proof of \cite[Theorem~18]{BodirskyMartinMaminoMottet2018} constructs an $\NP$-hard pp-definable family from a non-Horn clause; it is natural to ask whether the same construction produces a finite image $\D_N$ that pp-defines a cyclic relation without constant tuples in the sense of \cite[Theorem~4.15]{BartoKozik2012}.

\paragraph{Order.} Our templates have no order. With order, integer feasibility becomes integer programming \cite{Karp1972,BoroshTreybig1976,Papadimitriou1981,Lenstra1983}, and the classification of temporal and semilinear constraints \cite{BodirskyKara2010,BodirskyMartinMottet2018,JonssonThapper2016,BodirskyJonssonOertzen2012,BodirskyMamino2018} becomes relevant. Integer programs with at most two variables per inequality \cite{HochbaumNaor1994} are a classical tractable case with order.

\begin{problem}\label{prob:order}
Classify the complexity of templates as in \cref{def:template} in which the fibre formulas may also contain affine inequalities $\ell(x)\ge0$.
\end{problem}

\paragraph{Other structures.} The class is defined by finitely many relations. Templates with infinitely many relations, such as all linear equations with arbitrary coefficients, or with addition but without the constant $1$, as in \cite{BodirskyMartinMaminoMottet2018}, lead to cores whose endomorphisms are not identities on the integer sorts. Over the rationals, congruences disappear and the moduli are trivial; the analogue of our results should be simpler, and it connects to the semilinear classification \cite{JonssonThapper2016,BodirskyJonssonOertzen2012}.

\begin{problem}\label{prob:rationals}
Develop the theory of this paper for templates with sorts $\Q$, for expansions of $(\Z;+)$ without the constant $1$, and for finitely generated abelian groups other than $\Z^r\times\text{finite}$.
\end{problem}

For finite groups, already the complexity of solving systems of equations depends on the group in an interesting way \cite{GoldmannRussell2002}; the abelian case is linear algebra, which is the case relevant here.

\paragraph{Variants of the problem.} Counting the solutions of an instance is meaningless when there are infinitely many, but counting solutions in a box, or counting finite parts, is meaningful. Valued constraint problems over the integers \cite{BodirskyMaminoViola2022} and promise problems \cite{BartoEtAl2021promise} with integer templates are natural further directions.

\begin{problem}\label{prob:variants}
Classify the valued and promise versions of $\CSP(\M)$ for templates of our class, and the complexity of counting finite parts of solutions.
\end{problem}

\paragraph{Fine-grained complexity.} Our algorithm calls a finite-domain algorithm for a fixed language whose size depends on $m$, the fibre sizes and $p_0$, so its exponent is not explicit. For finite templates, membership in smaller classes is characterised algebraically \cite{AllenderEtAl2009,LaroseTesson2009,BartoKozik2014,Dalmau2006,BulatovDalmau2006,IdziakEtAl2010}, and for infinite templates the expressive power of Datalog has been studied in \cite{BodirskyDalmau2013}.

\begin{problem}\label{prob:fine}
Give an explicit polynomial bound for $\CSP(\M)$ under \propQ{} in terms of the presentation, and determine which templates of the class have problems solvable by local consistency combined with integer linear algebra, in the spirit of the few-subpowers algorithms \cite{IdziakEtAl2010,BermanEtAl2010}.
\end{problem}

\paragraph{Descriptive questions.} Every template of the class is first-order interpretable in $(\Z;+,1)$ together with finite sets, and so in Presburger arithmetic. Pp-definability and pp-interpretability are central in the algebraic theory \cite{BartoOprsalPinsker2018,BodirskyGrohe2008,ChandraMerlin1977,KolaitisVardi2000,Grohe2007}. The blocks $\Pi_*$ are an invariant of pp-interpretations of a special kind.

\begin{problem}\label{prob:interpret}
Describe the pp-constructions between templates of the class, and determine whether \propQ{} is characterised by height-one identities, as in the minor-condition approach of \cite{BartoOprsalPinsker2018,BartoEtAl2019oligomorphic}.
\end{problem}

\paragraph{One finite image.} Condition \propQ{} refers to all finite images $\D_N$. \Cref{thm:allN}(i) shows that one certificate yields polymorphisms of all of them. In the other direction, \cref{thm:necessity} uses a cyclic polymorphism of $\D_m$ only, but its proof relies on the hyperplane-cover property (\cref{lem:hypercover}), whose proof uses cyclic polymorphisms of $\D_q$ for primes $q$ that depend on the pp-definable set under consideration. In the three examples of \cref{sec:examples} where \propQ{} fails, the template pp-defines $\{0,1\}$ (for \cref{ex:pm} by $\exists x\,(x\in\{1,-1\}\wedge y+y=x+1)$, for \cref{ex:labeldisj} by $\exists\lambda\,R(y,\lambda)$), and then already $\D_m=\D_2$ has no Taylor polymorphism, by the argument of \cref{ex:D3}.

\begin{problem}\label{prob:singleimage}
Is there a computable $N_0=N_0(\M)$ such that \propQ{} holds if and only if $\D_{N_0}$ has an idempotent Taylor polymorphism? Can one take $N_0=m$?
\end{problem}

A positive answer would reduce the certificate search of \cref{thm:criterion} to a question about one finite structure, although that structure still has infinitely many relations.

\paragraph{Pp-definability of identities.} The blocks are defined for every template (\cref{def:blocks}), but our algorithm computes them only under \propQ{} (\cref{thm:finest}). For infinite structures there is no general method to decide pp-definability, but our templates are interpretable in Presburger arithmetic, which is decidable.

\begin{problem}\label{prob:blocks}
Is it decidable, for every template of the class, whether the identity relation between two integer sorts is pp-definable?
\end{problem}

\paragraph{Short witnesses.} By \cref{cor:gridwitness}, a template with \propQ{} has, for every satisfiable instance, a solution whose integers have binary length $b+O(\log\abs\Phi)$, where $b$ bounds the binary lengths of the entries of the parametrisation $u,B$ computed by the algorithm. The instance $x_1=1$, $x_{i+1}=x_i+x_i$ ($1\le i<n$) shows that length linear in $\abs\Phi$ can be necessary: it forces $x_n=2^{n-1}$.

\begin{problem}\label{prob:linearwitness}
Is there a constant $c=c(\M)$ such that every satisfiable instance $\Phi$ has a solution whose integers have binary length at most $c\abs\Phi$? Does the answer depend on \propQ?
\end{problem}

The bounds of \cref{thm:moment,prop:grid} are dominated by the entries of $u$ and $B$, which come from Hermite normal forms; a positive answer would require parametrisations with entries of linear length, or a different choice of the witness.

\paragraph{Quantified constraints.} For finite templates, the complexity of the quantified constraint satisfaction problem, in which universal quantifiers are allowed in the instances, is governed by surjective polymorphisms \cite{BornerEtAl2009}. For our class, universal quantification over integer sorts leads into Presburger arithmetic with quantifier alternation \cite{Gradel1988,Haase2018}, while universal quantification over finite sorts is a bounded form of alternation.

\begin{problem}\label{prob:qcsp}
Determine the complexity of the quantified problem for templates of our class, at least for sentences in which universal quantifiers range over finite sorts only. Does \propQ{} together with a condition on the finite sorts in the spirit of \cite{BornerEtAl2009} imply tractability?
\end{problem}

\appendix

\section{Effective avoidance and output sizes}\label{app:bounds}

This appendix gives an alternative to the moment curve with shorter outputs, explicit size bounds for the geometric data of \cref{sec:geometry}, and the resulting procedure for geometric queries.

\subsection{Coordinatewise avoidance}

\begin{proposition}[grid avoidance]\label{prop:grid}
In an avoidance problem (\cref{def:avoidance}), suppose that no $\ell_j$ vanishes on all of $U$, and let $P_j(z)=c_j+\sum_{i=1}^dv_{ji}z_i$ be the pullbacks of \cref{lem:pullback}. Define $z_1,\dots,z_d$ successively: $z_i$ is the least $a\in\{0,1,\dots,h\}$ such that, for every $j$, the affine function
\[
(Z_{i+1},\dots,Z_d)\longmapsto P_j(z_1,\dots,z_{i-1},a,Z_{i+1},\dots,Z_d)
\]
is not the zero function. Such an $a$ always exists, and the point $x=u+B\rho+mBz$ lies in $U$ and satisfies $\ell_j(x)\ne0$ for all $j$. The computation uses $O(hnd+dh^2)$ arithmetic operations on integers of polynomial binary length. If $0\le\rho_i<m$, $\abs{u_k}<2^b$ and $\abs{B_{ki}}<2^b$ with $b\ge1$, then every coordinate of $x$ satisfies
\[
\abs{x_k}<2^b\bigl(1+dm(h+1)\bigr)\qquad\text{and}\qquad\len(x_k)\le1+b+\bigl\lceil\log_2\bigl(1+dm(h+1)\bigr)\bigr\rceil .
\]
\end{proposition}

\begin{proof}
Write $Q^{(i)}_j$ for the affine function of $Z_{i+1},\dots,Z_d$ obtained from $P_j$ by substituting $z_1,\dots,z_i$. By \cref{lem:pullback}, $Q^{(0)}_j=P_j$ is not the zero function. Suppose that all $Q^{(i-1)}_j$ are nonzero, and write $Q^{(i-1)}_j=\kappa_j+v_{ji}Z_i+\sum_{k>i}v_{jk}Z_k$. Substituting $Z_i=a$ gives the zero function if and only if $v_{jk}=0$ for all $k>i$ and $\kappa_j+v_{ji}a=0$. If some $v_{jk}$ with $k>i$ is nonzero, no value of $a$ is excluded by $j$; otherwise $\kappa_j+v_{ji}Z_i$ is a nonzero affine function of one variable and vanishes for at most one $a$. So at most $h$ of the $h+1$ candidates are excluded, and $z_i$ exists. After $d$ steps every $Q^{(d)}_j$ is a nonzero constant, equal to $P_j(z)=\ell_j(x)$, and $x\in U$ because $z\in\Z^d$.

The pullbacks need $O(nd)$ operations for $x_0=u+B\rho$, $O(hn)$ for the constants $c_j$ and $O(hnd)$ for the coefficients $v_{ji}$. The flags ``$v_{jk}=0$ for all $k>i$'' are computed for all $i$ and $j$ in $O(hd)$ steps. Each of the $d$ steps tests at most $h+1$ candidates against $h$ functions, with one multiplication and one addition per test, and then updates the $h$ constants $\kappa_j$. All numbers are bounded by $\max_j\abs{c_j}+h\sum_i\max_j\abs{v_{ji}}$, which has polynomial binary length by the bound for the coefficients in \cref{thm:moment}. For the size bound, if $d\ge1$ then
\[
\abs{x_k}\le\abs{u_k}+\sum_i\abs{B_{ki}}\rho_i+m\sum_i\abs{B_{ki}}z_i<2^b\bigl(1+d(m-1)+dmh\bigr)\le2^b\bigl(1+dm(h+1)\bigr),
\]
and if $d=0$ then $x=u$. Since $x_k$ is an integer, $1+\abs{x_k}\le2^b(1+dm(h+1))$, which gives the bound for $\len(x_k)$.
\end{proof}

The existence of a point of the grid $\{0,\dots,h\}^d$ avoiding all forms is the grid version of the Schwartz--Zippel lemma for the product $\prod_jP_j$, which has degree at most $h$ \cite{Schwartz1980,Zippel1979,Alon1999}. The procedure finds such a point deterministically because the polynomial is a product of affine functions, so its nonvanishing can be tested factor by factor.

\begin{corollary}[shorter witnesses]\label{cor:gridwitness}
In \cref{thm:witness} the moment curve may be replaced by \cref{prop:grid}. The resulting solution has integer part in $U_{\bar r}$, and if the entries of $u$ and $B$ are less than $2^b$ in absolute value, all its integers have binary length at most $1+b+\lceil\log_2(1+dm(h+1))\rceil$. All results of \cref{sec:geometry} remain valid when this point is used as $x_0$.
\end{corollary}

\begin{proof}
The proof of \cref{thm:witness} uses only that $x\in U_{\bar r}$ and that all listed forms are nonzero at $x$. In \cref{sec:geometry}, the point $x_0$ enters only through $x_0\in\Omega$; the proof of \cref{lem:threshold} writes it as $u+B\rho+mBz_0$ with $z_0\in\Z^d$, which is possible for every point of $U_{\bar r}$.
\end{proof}

Compared with \cref{thm:moment}, the term $d\lceil\log_2\max(1,hd)\rceil$ disappears from the length bound; \cref{tab:avoidcompare} in \cref{app:computations} shows the difference on a family of inputs on which the moment curve needs its largest parameter.

\begin{remark}[oblivious and adaptive avoidance]\label{rem:oblivious}
The candidates $x(0),\dots,x(hd)$ of \cref{thm:moment} depend on $u$, $B$, $\rho$, $m$, $h$ and $d$, but not on the forms: they form a hitting set of size $hd+1$ for all families of $h$ affine forms that do not vanish identically on $U$. Such sets are the subject of derandomised polynomial identity testing \cite{KlivansSpielman2001,ShpilkaYehudayoff2010}. The grid $\{0,\dots,h\}^d$ is also independent of the forms, but it has $(h+1)^d$ points, and \cref{prop:grid} searches it adaptively along one path. The moment curve has a single univariate scan and a candidate set that can be written down before the forms are known; the grid procedure has shorter outputs. Either can be used in \cref{alg:main}.
\end{remark}

\subsection{Sizes of the geometric data}

\begin{proposition}[output sizes]\label{prop:geomsizes}
In the setting of \cref{sec:geometry}, let $x_0\in\Omega$, and let $H,X,D\ge1$ be integers such that all coefficients and constants of the forms $h_j$ are at most $H$, all coordinates of $x_0$ at most $X$, and all entries of $B$ at most $D$ in absolute value.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The threshold of \cref{lem:threshold} satisfies $T\le1+H(1+nX)$.
\item The basis points $x_i=x_0+TmB_i$ have coordinates of absolute value at most $X+TmD$.
\item In case (ii) of \cref{thm:objective}, the points $x_0\pm(T+k)v$, $k\ge0$, have coordinates of absolute value at most $X+(T+k)mD$; their binary length is polynomial in the input length and $\len(k)$.
\item Let $y\in L_\Q$ be given with a common denominator $\delta\ge1$ and numerators of absolute value at most $Y$. The vector $c\in\Q^d$ with $y=x_0+mBc$ is unique, and every $c_i$ is a quotient of an integer of absolute value at most $d!\,(mD)^{d-1}(Y+\delta X)$ by a nonzero integer of absolute value at most $\delta\,d!\,(mD)^d$. Consequently the number $s$ and the weights of the convex combination in the proof of \cref{thm:convex} have polynomial binary length and can be computed in polynomial time.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\abs{h_j(x_0)}\le H+nHX$, and $T=1+\max_j\abs{h_j(x_0)}$. (ii) and (iii) follow from the triangle inequality, since $v=\pm mB_i$. (iv) The columns of $B$ are linearly independent, so $c$ is unique, and some $d$ rows of $B$, indexed by a set $\mathcal R$, form a nonsingular submatrix $B_{\mathcal R}$, which \cref{lem:ratlin} finds. The equations of these rows read $mB_{\mathcal R}c=(\widehat y_{\mathcal R}-\delta x_{0,\mathcal R})/\delta$, where $\widehat y=\delta y$ is an integer vector. By Cramer's rule, $c_i=\det M_i/(\delta\det(mB_{\mathcal R}))$, where $M_i$ is $mB_{\mathcal R}$ with its $i$-th column replaced by $\widehat y_{\mathcal R}-\delta x_{0,\mathcal R}$. In the permutation expansion of $\det M_i$ every term has one factor from column $i$, bounded by $Y+\delta X$, and $d-1$ factors bounded by $mD$; this gives the bound for the numerator, and similarly $0<\abs{\det(mB_{\mathcal R})}\le d!\,(mD)^d$. The other rows of $y=x_0+mBc$ hold because $y-x_0\in B\Q^d$ and $c$ is unique. The sum $\sum_i\abs{c_i}$ has the common denominator $\delta\abs{\det(mB_{\mathcal R})}$, so $s=T+\lceil\sum_i\abs{c_i}\rceil$ and the weights $\abs{c_i}/s$ and $1-\sum_i\abs{c_i}/s$ have polynomial length.
\end{proof}

\subsection{A procedure for geometric queries}

\begin{algorithm}[geometric queries]\label{alg:geom}
Input: the data $u$, $B$, $m$ and $(\bar r,\eta^*)$ of a round in which \cref{alg:main} accepts, and the forms $h_1,\dots,h_h$ of \cref{thm:witness}; optionally a rational objective $g(x)=c+a^{\mathsf T}x$, a rational affine equation $g'(x)=c'+a'^{\mathsf T}x=0$ and a rational target $y\in\Q^n$, all in binary.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2em]
\item Compute $x_0\in\Omega$ by \cref{thm:moment} or \cref{prop:grid}, and $T$ as in \cref{lem:threshold}.
\item Record the solutions $(x_0,\eta^*)$ and $(x_0+TmB_i,\eta^*)$ for $1\le i\le d$, and the description $u+B\Q^d$ of the affine hull.
\item If $g$ is given: if $a^{\mathsf T}B=0$, record ``constant with value $g(x_0)$''. Otherwise let $i$ be the least index with $a^{\mathsf T}B_i\ne0$, put $v=\operatorname{sign}(a^{\mathsf T}B_i)\,mB_i$, and record the progressions $x_0+(T+k)v$ and $x_0-(T+k)v$, $k\ge0$, with finite part $\eta^*$.
\item If $g'$ is given: if $g'(u)=0$ and $a'^{\mathsf T}B=0$, record ``entailed''. Otherwise record the first point of step~2 at which $g'\ne0$.
\item If $y$ is given: if $y\notin u+B\Q^d$, record ``not in the hull''. Otherwise, if $d=0$, record $x_0$ with weight $1$. If $d\ge1$, solve $mBc=y-x_0$, put $s=T+\lceil\sum_i\abs{c_i}\rceil$, record $x_0+\operatorname{sign}(c_i)\,s\,mB_i$ with weight $\abs{c_i}/s$ for every $i$ with $c_i\ne0$, and $x_0$ with weight $1-\sum_i\abs{c_i}/s$, all with finite part $\eta^*$.
\item Return all recorded data.
\end{enumerate}
\end{algorithm}

\begin{proposition}\label{prop:geomcorrect}
\Cref{alg:geom} is correct and runs in polynomial time. All recorded points are solutions with finite part $\eta^*$. The data of any accepting round may be used; stability of the state is not needed.
\end{proposition}

\begin{proof}
Step 1 is \cref{thm:moment} or \cref{prop:grid}, together with \cref{lem:threshold}; step 2 is \cref{thm:affinebasis}; step 3 is \cref{thm:objective}; step 4 is \cref{thm:equality}, whose proof shows that one of the points of step 2 violates a non-entailed equation. In step 5, membership in $u+B\Q^d$ is decided by \cref{lem:ratlin}, and the recorded points lie in $\Omega$ by \cref{lem:threshold}, since $s\ge T$; the weights reproduce $y$ by the computation in the proof of \cref{thm:convex}. The sizes are bounded by \cref{prop:geomsizes}. Finally, the containments \eqref{eq:sandwich} hold in every accepting round: (I1) holds in all rounds, and $\Omega\subseteq S$ follows from the satisfiability of $F^\gen_L$ by the proof of \cref{thm:witness}. Stability enters only in \cref{thm:stable}, to show that some round accepts.
\end{proof}

\begin{corollary}[fixed finite part]\label{cor:fixedfinite}
Let $S_{\eta^*}=\{x\in\Z^n:(x,\eta^*)\text{ is a solution}\}$. Then $\aff_\Q S_{\eta^*}=L_\Q$ and $\conv_\R S_{\eta^*}=L_\R$, and \cref{thm:objective,thm:equality} hold with $S_{\eta^*}$ in place of $S$.
\end{corollary}

\begin{proof}
$\Omega\subseteq S_{\eta^*}\subseteq S\subseteq L_\Z$, and the proofs of \cref{thm:affinebasis,thm:convex,thm:objective,thm:equality} use only these containments.
\end{proof}

So the single finite assignment found by the algorithm already realises the full affine hull and the full convex hull of the integer parts of all solutions.

\section{Degenerate inputs and conventions}\label{app:boundary}

The proofs of \cref{sec:algorithm,sec:geometry} cover degenerate inputs without change. \Cref{tab:boundary} records the behaviour of the algorithm in these cases and the results that justify it.

\begin{table}[ht]
\centering
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}}
\toprule
case & behaviour & reference\\
\midrule
no integer variables & $L=\{()\}$ and $d=0$; $P_a$ and $G_a$ are both the truth value of $R_a$ at the empty integer tuple and $\eta_a$; the algorithm answers in the first round & \cref{lem:param,def:Ga}\\
$d=0$ in some round & $U_{\bar r}=\{u\}$, $F_L=F^\gen_L$; the round accepts or rejects & \cref{rem:boundary}\\
no atoms besides the arithmetic ones & $F^\gen_L$ is the empty conjunction; the witness is $u+B\rho$ & \cref{thm:stable,rem:curvestart}\\
no listed forms ($h=0$) & $s=0$, $x_0=u+B\rho$, $T=1$, $\Omega=U_{\bar r}$ & \cref{rem:curvestart,lem:threshold}\\
atom without integer arguments & its fibre formula is a Boolean combination of constant atoms; $P_a=G_a$ is its truth value at $\eta_a$ & \cref{def:Ga}\\
nonzero constant form & listed, never vanishes, excludes no candidate & \cref{thm:moment,prop:grid}\\
form vanishing identically on $L$ & its equation is generically true; not listed & \cref{lem:Gaeval}\\
repeated arguments & same coordinate, same finite variable & \cref{rem:boundary}\\
inconsistent arithmetic atoms & $L_\Z=\emptyset$; rejected in step 2 & invariant (I1)\\
composite $m$ & arithmetic in $\Z/m$; only $p_0^{-1}$ is used, and it exists since $p_0>K\ge m$ & \cref{lem:means}\\
$r=0$ & no integer arithmetic & \cref{prop:finiteonly}\\
$t=0$ & certificates have no finite component & \cref{def:certificate}\\
conflicting prescriptions & the expanded instance is unsatisfiable & \cref{cor:pins}\\
large integers & all bounds are in binary length; no unit-cost arithmetic & \cref{prop:bitsizes,thm:moment}\\
\bottomrule
\end{tabular}
\caption{Degenerate inputs.}
\label{tab:boundary}
\end{table}

In the first two rows, $F_L$ and $F^\gen_L$ coincide because for $d=0$ both $P_a(\bar r,\eta_a)$ and $G_a(\bar r,\eta_a)$ say $R_a(\pi_au,\eta_a)$ (\cref{def:Ga}). Hence the algorithm accepts in step 3 or rejects in step 4 of that round, in accordance with the last part of the proof of \cref{thm:decision}.

Implementations may identify variables that are forced to be equal by typed equalities, and then work with fewer coordinates. This does not affect any of the results.

\begin{lemma}[identifying variables]\label{lem:identify}
Partition the integer variables of an instance into classes of variables of the same sort, choose a representative in each class, and let $E\in\Z^{n\times n'}$ be the matrix that copies the value of each representative to all variables of its class. For a system $\mathcal S$ of linear equations in $x$, let $\widetilde{\mathcal S}$ be the system in the representatives obtained by substituting $x=E\widetilde x$. If $\widetilde u+\widetilde B\Z^d$ is the set of integer solutions of $\widetilde{\mathcal S}$, then $u=E\widetilde u$ and $B=E\widetilde B$ parametrise the integer solutions of $\mathcal S$ that are constant on every class, the columns of $B$ are independent if those of $\widetilde B$ are, and solutions, affine and convex combinations, progressions and the answers to equality and objective queries correspond under $x=E\widetilde x$.
\end{lemma}

\begin{proof}
The row of $E$ belonging to a representative is a unit vector, so $Ev=0$ implies $v=0$, and $E$ is injective. A point is constant on every class if and only if it lies in the image of $E$, and $E$ is a bijection from $\Z^{n'}$ onto the integer points of this image, the inverse reading off the representatives; moreover $E\widetilde x$ satisfies $\mathcal S$ if and only if $\widetilde x$ satisfies $\widetilde{\mathcal S}$. Linear maps commute with affine and convex combinations, and a query $c+a^{\mathsf T}x$ becomes $c+(a^{\mathsf T}E)\widetilde x$. Since classes lie within one sort, $E$ maps the coordinates of a block to coordinates of the same block, so the product structure of (I2) is preserved.
\end{proof}

\section{Variants of the compression}\label{app:compression}

The tables $T^\gen_a$ of \cref{lem:Tgen} compress the generic acceptance relation $G_a$ by the local residues $\Theta_a(\bar r)=u_a+B_a\bar r$. Since equations contribute to $G_a$ only through identity tests that do not depend on $\bar r$, a smaller compression uses only the congruences.

\begin{proposition}[compression by congruence rows]\label{prop:rowcompression}
For an atom $a$, collect, for every tuple $\eta'$ of finite arguments and every congruence $\ell(y)\equiv0\pmod e$ occurring in $\varphi_{R_a,\eta'}$ (with $e\mid m$), the linear part of $(m/e)\,\ell(\pi_a(u+Bt))$ as a row of an integer matrix $C_a$ with $d$ columns. Then $G_a(\bar r,\eta_a)$ depends only on $(C_a\bar r\bmod m,\eta_a)$, the table
\[
T^{\mathrm{row}}_a=\{(C_a\bar r,\eta_a):G_a(\bar r,\eta_a)\}
\]
satisfies $G_a(\bar r,\eta_a)\iff T^{\mathrm{row}}_a(C_a\bar r,\eta_a)$, it has arity bounded by a template constant, it is computable in polynomial time, and it is preserved by $F$. Replacing $T^\gen_a$ by $T^{\mathrm{row}}_a$, with the congruences $w_a=C_a\bar r$, describes the same relation $F^\gen_L$.
\end{proposition}

\begin{proof}
By \cref{lem:Gaeval}, $G_a(\bar r,\eta_a)$ is a Boolean combination of the identity truth values of the equations, which do not depend on $\bar r$, and of the truth values of the congruences at $y=\pi_a(u+B\rho)$. A congruence $\ell(y)\equiv0\pmod e$ with $e\mid m$ holds at this point if and only if $(m/e)\ell(\pi_a(u+B\rho))\equiv0\pmod m$, which is a condition on the corresponding entry of $C_a\rho$, plus a constant; and $C_a\rho\equiv C_a\bar r\pmod m$. This proves the first two claims. The number of rows is at most the number of congruence occurrences in all fibre formulas of $R_a$, a template constant. The actual image of $\bar r\mapsto C_a\bar r$ is computed by column generation as in the proof of \cref{lem:compression}, and $G_a$ is evaluated at one preimage of each image point. For preservation, take $p_0$ tuples of $T^{\mathrm{row}}_a$ with preimages $(\bar r^i,\eta^i_a)\in G_a$, apply \cref{thm:genpreserve}, and use $C_a(p_0^{-1}\sum_i\bar r^i)=p_0^{-1}\sum_iC_a\bar r^i$. The last statement holds because both encodings define $G_a$ exactly.
\end{proof}

If no fibre formula of $R_a$ contains a congruence, $C_a$ has no rows and $G_a$ depends on $\eta_a$ alone. In particular, for templates without congruences, such as $\cC$, the problem $F^\gen_L$ involves the finite variables only, and the residues matter only for the relaxation $F_L$.

As in \cref{ex:actualimage}, the restriction to the actual image is necessary for $T^{\mathrm{row}}_a$ as well. In that example the congruences $x\equiv0$ and $y\equiv0\pmod2$ give two equal rows in the single parameter, the actual image is $\{00,11\}$, and the unrestricted table $\{00,01,10\}$ is not preserved by the $3$-mean.

The compression of the exact images $P_a$ cannot be done in the same way. The rows $A_a$ of \cref{lem:compression} come from the residue images of the cells, to which equations contribute (\cref{lem:residueimage}), and local residues do not suffice:

\begin{example}\label{ex:localnotenough}
Consider an instance of $(\Z;+,1,U_0)$ with $U_0=\{0\}$, presented by $x=0$, with the atoms $x'+x'=x$ and $U_0(x)$. Here $m=2$, the space $L=\{x=2x'\}$ has the parameter $t=x'$, and the local residue of the argument of $U_0$ is $\Theta(\bar r)=2\bar r\equiv0\pmod2$ for both residues $\bar r$. But $P(\bar r)$ holds if and only if some $t\equiv\bar r$ satisfies $2t=0$, that is, if and only if $\bar r=0$. So $P$ does not factor through $\Theta$, whereas the row of \cref{lem:residueimage}, here $t\equiv0\pmod2$, gives $A=(1)$ and determines $P$.
\end{example}

\section{Further computations}\label{app:computations}

The computations in this appendix extend those of \cref{sec:computations}; as there, they were written for this purpose in Python with exact integer and rational arithmetic, and they are consistency checks, not parts of the proofs.

\paragraph{Avoidance.} We implemented \cref{prop:grid} and ran it on the fixtures of \cref{sec:computations} (\cref{tab:fixtures}) and on $20000$ random avoidance problems with $n\le4$, $d\le3$, $h\le5$ and $m\le4$. On all inputs the two procedures agreed on whether some form vanishes identically, every returned point avoided all forms, and the largest grid coordinate used was $4$. To compare the output lengths we used the family $u=0$, $B=I_d$, $\rho=0$, $m=2$, $n=d$, with forms
\[
\ell_j(x)=2p_{j,0}+\sum_{i=1}^dp_{j,i}x_i,\qquad p_j(s)=\prod_{k=0}^{d-1}\bigl(s-(jd+k)\bigr)=\sum_{i=0}^dp_{j,i}s^i,\qquad 0\le j<h.
\]
Along the moment curve $\ell_j(x(s))=2p_j(s)$, so every $s<hd$ is a root of some form and \cref{thm:moment} returns $s=hd$. \Cref{tab:avoidcompare} lists the results with the bounds of \cref{thm:moment,prop:grid} for $b=1$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lccccl}
\toprule
fixture & expected & moment $s$ & grid $z$ & lengths & feature\\
\midrule
01 & point & $0$ & $()$ & $3/3$ & dimension zero\\
02 & point & $0$ & $(0,0)$ & $5/5$ & no forms\\
03 & point & $0$ & $(0)$ & $6/6$ & nonzero constant form\\
04 & zero form & -- & -- & -- & form vanishing on the residue class\\
05 & point & $4$ & $(4)$ & $4/4$ & first candidates are roots\\
06 & point & $2$ & $(0,1)$ & $4/2$ & curve must start at $s^1$\\
07 & point & $1$ & $(1)$ & $666/666$ & hundred-digit coefficients\\
08 & point & $2$ & $(1,0)$ & $6/4$ & cancellation\\
09 & zero form & -- & -- & -- & zero form in dimension zero\\
10 & point & $0$ & $()$ & -- & no coordinates\\
\bottomrule
\end{tabular}
\caption{The avoidance fixtures. ``Lengths'' is the largest binary length $\len(x_k)$ of an output coordinate for the moment curve and for the grid.}
\label{tab:fixtures}
\end{table}

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrrrrrrr}
\toprule
$d$ & $h$ & moment $s$ & length & bound & grid $\max z_i$ & length & bound\\
\midrule
2 & 2 & 4 & 7 & 11 & 1 & 3 & 6\\
2 & 8 & 16 & 11 & 15 & 1 & 3 & 8\\
2 & 32 & 64 & 15 & 19 & 1 & 3 & 10\\
3 & 2 & 6 & 10 & 16 & 1 & 3 & 7\\
3 & 8 & 24 & 16 & 22 & 1 & 3 & 8\\
3 & 32 & 96 & 22 & 28 & 1 & 3 & 10\\
4 & 2 & 8 & 15 & 20 & 1 & 3 & 7\\
4 & 8 & 32 & 23 & 28 & 1 & 3 & 9\\
4 & 32 & 128 & 31 & 36 & 1 & 3 & 11\\
6 & 2 & 12 & 24 & 32 & 1 & 3 & 8\\
6 & 8 & 48 & 36 & 44 & 1 & 3 & 9\\
6 & 32 & 192 & 48 & 56 & 1 & 3 & 11\\
8 & 2 & 16 & 35 & 41 & 1 & 3 & 8\\
8 & 8 & 64 & 50 & 57 & 1 & 3 & 10\\
8 & 32 & 256 & 66 & 73 & 1 & 3 & 12\\
\bottomrule
\end{tabular}
\caption{Moment curve versus grid avoidance on the family described in \cref{app:computations}: parameter used, largest binary length of an output coordinate, and the bounds of \cref{thm:moment,prop:grid} with $b=1$, $m=2$.}
\label{tab:avoidcompare}
\end{table}

\paragraph{Geometric outputs.} For $150$ accepted random instances of each of the templates $\cC$ and \cref{ex:parity}, generated as in \cref{sec:computations}, we ran \cref{alg:geom}. All $918$ basis points of step 2 were verified to be solutions. For $1500$ random rational targets $y=x_0+mBc$, with numerators of $c_i$ in $[-40,40]$ and denominators in $[1,12]$, the convex combination of step 5 was checked exactly: the weights are nonnegative with sum $1$, the points are solutions, and the combination equals $y$. For $729$ random integer objectives with $a^{\mathsf T}B\ne0$, the first four points of both progressions of step 3 were solutions with strictly monotone objective values. Of $1200$ equality queries, half of them integer combinations of the stored equations and half random, the criterion of \cref{thm:equality} declared $467$ entailed and $733$ not entailed. Every non-entailed query was violated by a basis point, and for instances with at most four integer variables every entailed query was verified on all solutions with integers in $[-3,3]$ ($34472$ solutions).

\paragraph{Runs.} The implementation reproduces \cref{ex:run2}: it reports unsatisfiability through the relaxation $F_L$ after one refinement, which lowers the dimension from $3$ to $1$, and with the offset $2$ it reports unsatisfiability in the first round without refinement. The exact decision procedure agrees in both cases.

\paragraph{Certificates for $\cC$.} We evaluated the exact generic truth formula for all lists of $p$ tuples of $R$ whose integers lie in a small box, for the operation $\vee$ and both partitions (\cref{tab:certexh}). The independent partition never failed, as \cref{prop:Ccert} predicts, and the failures of the shared partition are explained completely by the following remark.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rcrrrr}
\toprule
$p$ & box & tuples of $R$ & lists & failures $\{\{A\},\{B\}\}$ & failures $\{\{A,B\}\}$\\
\midrule
3 & $[-2,2]$ & 22 & 10648 & 0 & 6\\
5 & $[-1,1]$ & 8 & 32768 & 0 & 30\\
7 & $[-1,1]$ & 8 & 2097152 & 0 & 126\\
\bottomrule
\end{tabular}
\caption{Exhaustive certificate checks for $\cC$ with the operation $\vee$.}
\label{tab:certexh}
\end{table}

\begin{remark}\label{rem:sharedfailures}
For $\cC$, the operation $\vee$ and the single block $\{A,B\}$, a list of $p$ tuples of $R$ violates the generic certificate condition if and only if each tuple is $(0,0,a)$ or $(1,1,b)$ and not all tuples are equal. Indeed, if $\vee(\lambda)\in\{a,b\}$, all labels agree, all inputs are $(0,0)$ or all are $(1,1)$, and every combination is this point. If $\vee(\lambda)=\ast$, the condition fails exactly when $\sum_i\gamma_i(x^i-y^i)$ vanishes identically on the sum-one hyperplane, that is, when all differences $x^i-y^i$ are equal to a common value which is $0$. Then every tuple has $x^i=y^i$, so it is $(0,0,a)$ or $(1,1,b)$, and since $\vee(\lambda)=\ast$ the labels are not all equal. In a box containing $0$ and $1$ there are therefore exactly $2^p-2$ failing lists, in accordance with \cref{tab:certexh}.
\end{remark}

\paragraph{Circulants.} We repeated the determinant check of \cref{lem:circulant} prime by prime (\cref{tab:circ}). For $p=3$ the check includes all vectors with $g_0,g_1\in[-6,6]$, and for $p=5$ all vectors with $g_0,\dots,g_3\in[-1,1]$; the other vectors were random with entries in $[-9,9]$ and the last entry chosen to make the sum $1$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrcr}
\toprule
$p$ & vectors & $\det G(P)\bmod p$ & digits of the largest $\abs{\det G(P)}$ (random part)\\
\midrule
2 & 300 & 1 & 2\\
3 & 469 & 1 & 3\\
5 & 381 & 1 & 7\\
7 & 300 & 1 & 10\\
11 & 60 & 1 & 17\\
13 & 60 & 1 & 21\\
\bottomrule
\end{tabular}
\caption{Circulant determinants for coefficient vectors with sum $1$.}
\label{tab:circ}
\end{table}

\paragraph{A finite image.} For \cref{ex:D3} we enumerated all $3^9$ binary operations on $\Z/3$; exactly two preserve the addition graph, $\{1\}$ and $\{0,1\}$, namely the two projections. For arities $1$ to $6$, among the linear maps $u\mapsto\sum_ia_iu_i$, which by the argument of \cref{ex:D3} are the only candidates, exactly the $k$ projections preserve the three relations.

\end{document}